\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{booktabs,array}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Ordinary Andrews--Curtis moves, quantitative stabilization costs, and proved limitations of tests},pdfauthor={Fereydoun Memarzanjany},pdfsubject={Group Theory (math.GR), Geometric Topology (math.GT). MSC 2020: 20F05, 20E05, 20F65, 57M07},pdfkeywords={Andrews--Curtis conjecture, balanced presentations, free groups, stabilization cost, Fox calculus, Kazhdan's property (T), formal verification}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\GE}{\mathrm{GE}}
\newcommand{\Aut}{\mathrm{Aut}}

\newcommand{\Aff}{\mathrm{Aff}}
\newcommand{\Sym}{\mathrm{Sym}}
\newcommand{\AK}{\mathrm{AK}}
\newcommand{\AC}{\mathrm{AC}}
\newcommand{\SAC}{\mathrm{SAC}}

\newcommand{\ncl}[1]{\langle\!\langle #1\rangle\!\rangle}
\newcommand{\cc}[2]{{}^{#1}\!#2}
\newcommand{\w}[1]{\mathtt{#1}}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\htf}{ht}
\DeclareMathOperator{\lcm}{lcm}

\begin{document}
\raggedbottom
\title[Ordinary Andrews--Curtis moves and limits of tests]{Ordinary Andrews--Curtis moves, quantitative stabilization costs, and proved limitations of tests}
\author{Fereydoun Memarzanjany}
\subjclass[2020]{Primary 20F05; Secondary 20E05, 20F65, 57M07}
\keywords{Andrews--Curtis conjecture, balanced presentations, free groups, stabilization cost, Fox calculus, Kazhdan's property (T), formal verification}
\date{2 January 2027}

\begin{abstract}
One spare generator can sharply reduce the cost of Andrews--Curtis moves. On Nielsen orbits of pairs with nonsingular exponent matrix, we determine ordinary distance to within two unit moves. With arbitrary word conjugation costing one, a shear of size $k$ costs $|k|$ ordinary moves and logarithmically many after one stabilization. We also construct ordinarily trivial pairs of relative normal area nine. Their ordinary multiplication cost is $2m+4$ even with free basis changes, while one spare pair suffices for sixteen multiplications. Minimum stabilized costs are eventually periodic and attained with five spare pairs. We give explicit certificates, including a fixed-basis path to the Akbulut--Kirby pair $\mathrm{AK}(3)$, and a conditional criterion for its trivialization after two stabilizations. We construct abelian quotients of the Andrews--Curtis permutation groups and prove limits on Fox and pivot tests. Both conjectures and $\mathrm{AK}(3)$ remain open.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

A balanced presentation has as many relators as generators. Even when it presents the trivial group, eliminating a relator by elementary changes may be difficult. Can a temporary generator, added with a relation killing it, save many steps? We show that the saving can be exponential on a single orbit of bases. In a second construction, the cost without the extra generator is unbounded even though each target relator is a product of nine conjugates of signed starting relators.

Write $F_n=F(x_1,\ldots,x_n)$ with this ordered basis. We consider fixed-rank and stabilized forms of the problem of Andrews and Curtis~\cite[pp.~192--193]{AC1965}. Both conjectures remain open. See also the stabilized formulation in Baykur, Kirby and Ruberman~\cite[Problem~5.10 and Remark~(2), p.~309]{BKR2026} and the moves in Lackenby~\cite[pp.~1--2]{Lackenby2026}. Separate questions about relative deformations and normally generating tuples in other groups have negative answers~\cite[Theorems~A and~B and Corollary~C]{SadofschiCosta2026}, \cite[Theorem~A]{Barez2026}. Earlier work concerns different equivalences or proper normal closures~\cite[Theorem~1.6]{MMS2002}, \cite[Theorem~5]{Barmak2018}, \cite[Example~3.4]{Fernandez2024}.

The classical test family of Akbulut and Kirby~\cite[p.~383]{AK1985}, written here in the ordered generator convention of Miasnikov and Myasnikov~\cite[Examples~(3)--(4), preprint p.~2]{MM2001} as
\begin{equation}\label{eq:ak-def}
\AK(n) = \bigl(x^n y^{-(n+1)},\ x y x y^{-1} x^{-1} y^{-1}\bigr) \in F(x,y)^2,
\end{equation}
is ordinarily trivial for $n=0,1,2$. The two smallest cases follow by eliminating a generator. For $n=2$, use~\cite[Theorem~1.1]{MM2001}. Indeed the braid relation makes $x$ and $y$ conjugate, and $x^n=y^{n+1}$ is central, forcing $x=y=1$. We know of no ordinary or stable solution for $n\ge3$. The proof of Theorem~1.4 in~\cite[p.~10 of the preprint]{MMS2002} contains an incorrect Wirtinger relation. Shehper et al. withdrew the stable conclusion of their first version in the second~\cite[Section~9 and Appendix~F, p.~54]{Shehper2024}. Lisitsa's automated calculation concerns the intermediate presentation obtained from the printed input~\cite[Section~3 of the preprint]{Lisitsa2025}. That calculation connects the printed intermediate pair to $\AK(3)$ but supplies no stable trivialization of the intermediate pair. We use no stable conclusion from this calculation.

Because differing conventions on marked bases, row permutations, free-group automorphisms, stabilization boundaries, and move prices alter both reachability on relative problems and asymptotic complexity on trivial-group presentations, we begin by fixing all move relations and cost metrics explicitly.

\begin{definition}\label{def:moves}
Let $G$ be a group and $R = (R_1,\dots,R_n) \in G^n$ an ordered $n$-tuple ($n \ge 0$, with only the empty path at rank zero).
\begin{enumerate}
\item An \emph{ordinary move} on $G^n$ leaves all entries $R_k$ ($k \neq i$) unchanged and replaces a single entry $R_i$ by $R_i^{-1}$ (\emph{inversion}), by $R_i R_j$ for some $j \neq i$ (\emph{positive right multiplication}), or by $g R_i g^{-1}$ for some $g \in G$ (\emph{conjugation}). We write $R \sim S$ if a finite (possibly empty) sequence of ordinary moves in $G^n$ carries $R$ to $S$. When $G = F_n = F(x_1,\dots,x_n)$, we call $R$ \emph{ordinarily trivial} if $R \sim (x_1,\dots,x_n)$ in this fixed basis.
\item On $F_n^n$, an \emph{extended step} is either an ordinary move or the simultaneous application $R \mapsto (\alpha(R_1),\dots,\alpha(R_n))$ of an ambient automorphism $\alpha \in \Aut(F_n)$.
\item For $R \in F_n^n$ ($n \ge 0$), its \emph{one-pair stabilization} is $R^+ = (R_1,\dots,R_n,\allowbreak x_{n+1}) \in \allowbreak F_{n+1}^{n+1}$, where $F_n \hookrightarrow F_{n+1}$ is the standard inclusion; we set $R^{+0} = R$ and $R^{+(k+1)} = (R^{+k})^+$. Across all finite balanced presentations $(X; R)$ ($|X| = |I| < \infty$, $R \colon I \to F(X)$), \emph{stable Andrews--Curtis equivalence} $\sim_{\SAC}$ is the equivalence relation generated by ordinary moves, row reindexing along bijections $J \xrightarrow{\sim} I$, entrywise transport along free-group isomorphisms $F(X) \xrightarrow{\sim} F(Y)$, and stabilization $(X; R) \mapsto \allowbreak (X \sqcup \{z\};\allowbreak R \sqcup (z \mapsto z))$ together with its inverse (\emph{destabilization}). We call $R \in F_n^n$ \emph{stably trivial} if $(x_1,\dots,x_n;\allowbreak R) \sim_{\SAC} (\varnothing; ())$.
\item A \emph{signed right slide} replaces $R_i$ by $R_i R_j^{\pm 1}$ ($j \neq i$). In the \emph{unit-cost move metric} on $F_n^n$, each inversion, signed right slide, or conjugation by an arbitrary word $g \in F_n$ has cost $1$; we write $d_{\mathrm{o}}(P,Q) \in \N \cup \{\infty\}$ for the minimum length of such a sequence in $F_n^n$ from $P$ to $Q$. Adjoining $(z \mapsto z)$ at the end of a tuple (\emph{birth}) or deleting a trailing $(z \mapsto z)$ when $z^{\pm 1}$ appears nowhere in the reduced words of the remaining entries (\emph{death}) also costs $1$; we write $d_{\mathrm{s}}(P,Q)$ for the minimum total cost allowing arbitrary births and deaths with fixed original basis names, and $d_1(P,Q)$ when at most one birth followed by its death is permitted, so $d_{\mathrm{s}} \le d_1 \le d_{\mathrm{o}}$.
\item In the \emph{product-only cost model}, inversions and conjugations by arbitrary group elements have cost $0$, while each signed right slide $R_i \mapsto R_i R_j^{\pm 1}$ ($j \neq i$) has cost $1$. For equally long tuples in a specified group we write $\delta(P,Q) \in \N \cup \{\infty\}$ for the minimum number of signed right slides from $P$ to $Q$ in that group. For balanced tuples in $F_n^n$ write $\delta_{\Aut}(P,Q)$ for this minimum when arbitrary ambient automorphisms $\alpha \in \Aut(F_n)$ are also allowed at cost $0$, $\delta_h(P,Q) = \delta(P^{+h}, Q^{+h})$ in $F_{n+h}^{n+h}$ ($h \ge 1$), and $\delta_\infty(P,Q) = \min_{h \ge 1} \delta_h(P,Q)$.
\item For $P = (r_1,\dots,r_n) \in G^n$ and $w \in \ncl{P}_G$, the \emph{relative normal area} $A_P(w)$ is the least $k \ge 0$ such that $w = \prod_{\nu=1}^k g_\nu r_{i_\nu}^{\varepsilon_\nu} g_\nu^{-1}$ with $g_\nu \in G$ and $\varepsilon_\nu \in \{\pm 1\}$.
\end{enumerate}
\end{definition}

Because $R_i R_j^{-1}$ is achieved by inverting $R_j$, right-multiplying $R_i$ by the inverted entry, and inverting $R_j$ back, signed right slides do not alter reachability $\sim$ or the product-only pseudometrics $\delta, \delta_{\Aut}, \delta_h$. Write $E_R \in M_n(\Z)$ for the exponent-sum matrix of $R \in F_n^n$, whose $(i,j)$-entry is the exponent sum of $x_j$ in $R_i$, and define the Fibonacci sequence by $F_0 = 0$, $F_1 = 1$, $F_{m+2} = F_{m+1} + F_m$.

We first state the cost estimates, then give exchange rules, certificates and a conditional criterion for $\AK(3)$. The final group of results describes the limits of several specific algebraic and computational tests.

\subsection*{Quantitative stabilization costs under two models}
Our first theorem gives bounds on the unit-cost distances $d_{\mathrm{o}}, d_1, d_{\mathrm{s}}$ on the \emph{Nielsen orbit} of any ordered pair $P = (r,s) \in F(x,y)^2$ with $\det E_P \neq 0$, consisting of all pairs $Q = (\phi(u_0),\phi(v_0))$ obtained by evaluating an ordered free basis $(u_0,v_0)$ of $F(a,b)$ under $\phi \colon (a,b) \mapsto (r,s)$. Here $M = E_Q E_P^{-1}$ lies in $\GL_2(\Z)$ even when $|\det E_P| > 1$. Let $H(M) = \max_{i,j}|M_{ij}|$ and let $D(M)$ denote the minimum number of row sign changes and signed row additions taking $I_2$ to $M$.

\begin{theorem}\label{thm:orbit}
Let $P = (r,s) \in F(x,y)^2$ satisfy $\det E_P \neq 0$, and let $Q$ lie in the Nielsen orbit of $P$ with relative matrix $M = E_Q E_P^{-1} \in \GL_2(\Z)$. Then
\begin{gather}
D(M) \le d_{\mathrm{o}}(P,Q) \le D(M) + 2, \qquad D(M) \le H(M) + 4,\label{eq:orbit-ord}\\
\log_\varphi H(M) \le d_{\mathrm{s}}(P,Q) \le d_1(P,Q) \le C \log\bigl(1 + H(M)\bigr),\label{eq:orbit-stab}
\end{gather}
where $\varphi = (1+\sqrt{5})/2$ and $C > 0$ is an absolute constant. Every stable path from $P$ to $Q$ using $m$ signed right slides (even with multiple births and deaths) satisfies $H(M) \le F_{m+1}$, which is sharp for every $m \ge 0$. Moreover, for every fixed $P$ with $\det E_P \neq 0$ and every $M \in \GL_2(\Z)$, the set of ordinary distances $d_{\mathrm{o}}(P,Q)$ as $Q$ ranges over the $(P,M)$-fibre of the Nielsen orbit is $\{D(M), D(M)+1, D(M)+2\}$.
\end{theorem}

\begin{corollary}\label{cor:shear}
Let $P = (r,s) \in F(x,y)^2$ satisfy $\det E_P \neq 0$. For every $k \in \Z$, one has $d_{\mathrm{o}}\bigl(P,(r s^k,s)\bigr) = |k|$, whereas for $k \neq 0$ both $d_1\bigl(P,(r s^k,s)\bigr)$ and $d_{\mathrm{s}}\bigl(P,(r s^k,s)\bigr)$ are $\Theta(\log(1+|k|))$ uniformly in $P$. Consequently, the maximum of $d_{\mathrm{o}}(P,Q)$ over points $Q$ of the Nielsen orbit of $P$ with $d_1(P,Q) \le n$ (or $d_{\mathrm{s}}(P,Q) \le n$) grows as $\exp(\Theta(n))$.
\end{corollary}

In Theorem~\ref{thm:orbit} the fixed ambient marking is indispensable: for $P = (x,y)$, allowing free $\Aut(F_2)$ basis changes collapses the entire Nielsen orbit to cost zero. Outside the Nielsen orbit, however, even free ambient automorphisms, free arbitrary-word conjugations, identity relative exponent matrix $M = I_2$, and bounded relative normal area cannot prevent an unbounded gap between ordinary and one-pair stabilized multiplication cost. Bridson~\cite[Lemma~2.7 and Proposition~2.8]{Bridson2015} gave Fibonacci area estimates for trivializing presentations under his specified moves; the next two theorems exhibit families in which all four relative normal areas stay constant at nine and one added pair uses at most sixteen multiplications, while the ordinary multiplication cost equals $2m+4$ and the minimum stabilized costs are eventually periodic.

\begin{theorem}\label{thm:area-cost}
Let $P = (r,s) \in F(a,b)^2$ satisfy $\det E_P \neq 0$. For every integer $m \ge 1$ there is an explicit pair $V_m = (v_{m,1}, v_{m,2}) \in F(a,b)^2$ with $V_m \sim P$ and $E_{V_m} = E_P$ such that
\begin{equation}\label{eq:area-cost}
\delta_{\Aut}(P, V_m) = \delta(P, V_m) = 2m + 4, \qquad \delta_1(P, V_m) \le 16,
\end{equation}
and $A_P(v_{m,1}) = A_P(v_{m,2}) = A_{V_m}(r) = A_{V_m}(s) = 9$, with $|v_{m,1}| + |v_{m,2}| = O_P\bigl(F_{m+1} m \log(m+1)\bigr)$. The unit-cost bound $d_1(P,V_m)\le37$ holds as well. Taking $P = (a,b)$ yields ordinarily trivial balanced presentations of the trivial group with $\delta_{\Aut}((a,b), V_m) = 2m+4$, $\delta_1((a,b), V_m) \le 16$, and unit-cost one-pair distance $d_1((a,b), V_m) \le 37$.
\end{theorem}

\begin{theorem}\label{thm:periodic}
Let $P = (r,s) \in F(a,b)^2$ satisfy $\det E_P \neq 0$, and let $V_m$ ($m \ge 1$) be the family of Theorem~\ref{thm:area-cost}. Put $D = 2^{50}$, $L = \lcm(1,2,\dots,D)$, and let $T \ge 1$ be the order of $\bigl(\begin{smallmatrix}1 & 1\\ 1 & 0\end{smallmatrix}\bigr)$ in $\GL_2(\Z/L\Z)$. Then for every $h \in \{1,2,\dots,\infty\}$ and every $m \ge 73$,
\begin{equation}\label{eq:periodic}
\delta_h(P, V_{m+T}) = \delta_h(P, V_m) \le 16,
\end{equation}
with a single sequence of charged recipient/donor row choices realizing the minimum across the entire progression $m + T\N$ as conjugators vary. Moreover, for every $m \ge 1$, five spare pairs attain the unrestricted stabilized minimum: $\delta_\infty(P, V_m) = \delta_5(P, V_m)$.
\end{theorem}

Note that $16$ in~\eqref{eq:area-cost}--\eqref{eq:periodic} is an explicit witness upper bound rather than a proved minimum (at $P=(a,b)$, Remark~\ref{rem:cost-scope} notes $\delta_1 = 6$ for $m=1$, $\delta_1 = 8$ for $m=2$, and $8 \le \delta_1 \le 16$ for $m \ge 2$). Because every $V_m$ satisfies $V_m \sim P$, Theorems~\ref{thm:area-cost} and~\ref{thm:periodic} concern cost distortion and do not separate ordinary from stable triviality.

\subsection*{Exchange reductions, certificates, spellings of \texorpdfstring{$P_1$}{P1}, and exact systems}
Write $A, B, C$ (and $X, Y$) for the inverses $a^{-1}, b^{-1}, c^{-1}$ (and $x^{-1}, y^{-1}$) in displayed free words. Section~\ref{sec:exchange} establishes the general block-partner exchange theorem (Theorem~\ref{thm:partner}) and gives a self-contained proof (Theorem~\ref{thm:pairs}) that $R \in F_n^n$ is stably trivial under $\sim_{\SAC}$ if and only if $R^{+k} \sim (x_1,\dots,x_{n+k})$ for some $k \ge 0$, and that pointwise agreement of ordinary and stable triviality across all ranks is equivalent to single-pair cancellation ($R^+ \sim (x_1,\dots,x_{n+1}) \Rightarrow R \sim (x_1,\dots,x_n)$ on normally generating tuples). Section~\ref{sec:certificates} proves the following explicit reductions, with all finite instruction lists printed in Section~\ref{sec:streams}.

\begin{theorem}\label{thm:certificates}
In $F(a,b)$ (respectively $F(x,y)$ for~\textup{(2)} and $F(a,b,c)$ for~\textup{(4)}), where each inversion, positive right multiplication, or word conjugation counts as one ordinary move:
\begin{enumerate}
\item The following pairs admit ordinary trivializations of the lengths and peak total reduced lengths shown.
\[
\begin{array}{r|rr}
\text{input}&\text{moves}&\text{peak}\\\hline
(\w{aabAbAB},\w{abaBAbbbaBAb})&283&905\\
C(5)=(\w{AABBBBBabbbb},\w{ABBBAAB})&539&201\\
(\w{aaabbaaabbb},\w{aabbabAbABBB})&148&233
\end{array}
\]
\item For every $N \in \N$, $D(N) = (\w{Y}^N\w{XyxYX},\,\w{yXYxxyX})$ and $P_U(-1) = (\w{xxyXYY},\,\w{xxYXy})$ are ordinarily trivial in $F(x,y)$.
\item The pair $(\w{abbABAB},\allowbreak\w{BABaBAbabbbaBB})$, identified by Yaromych~\cite[Theorem~4]{Yaromych2026} from the diagram in~\cite[Lemma~2.1 and Figure~5]{OliveiraSmith2026} for the sphere associated with~\cite[Theorem~5.14]{DG2025}, reaches $(\w{abaBAB},\allowbreak\w{aaaBBBB})$ in $125$ ordinary moves (peak length $61$) with fixed basis and hence reaches $\AK(3) = (\w{aaaBBBB},\allowbreak\w{abaBAB})$ in $133$ ordinary moves.
\item For $R_{17} = (\w{aaabbAAB},\allowbreak\w{aabAbabaB})$, the stabilized triple $R_{17}^+ = (\w{aaabbAAB},\allowbreak\w{aabAbabaB},\allowbreak\w{c})$ is ordinarily trivial in $F(a,b,c)$ in $195$ moves (peak length $2934$), while the ordinary status of $R_{17}$ in $F(a,b)$ remains open.
\item The short $P_1$ pair $(\w{bABAbaa},\allowbreak\w{BBabAba})$ is ordinarily trivial if and only if $(\w{aaabbAAB},\allowbreak\w{aaaabAbAbab})$ is ($110$ ordinary moves and one certified basis change); similarly $\AK(3)$ and $(\w{aaabAAb},\allowbreak\w{abbbABB})$ are ordinarily trivial if and only if $(\w{bbaBBAA},\allowbreak\w{abaaBAAAAb})$ and $(\w{bbaBBAA},\allowbreak\w{abaBAAAAb})$ are ($64$ and $69$ ordinary moves plus one certified basis change, respectively).
\end{enumerate}
\end{theorem}

Remark~\ref{rem:p1-spellings} distinguishes several markings referred to as $P_1$ in this work and elsewhere---including $(a^3 b^{-8}, a^{-2} b a b^2) = (\w{aaaBBBBBBBB},\w{AAbabb})$, $(\w{bABAbaa},\w{BBabAba})$, and $(\w{XYxYXyy},\allowbreak\w{XXYxyxY})$---and records the closure of their common ordinary component under all of $\Aut(F_2)$. For $\AK(3) = (a^3 b^{-4}, a b a b^{-1} a^{-1} b^{-1})$, let $\pi \colon F(a,b,u,v) \to F(a,b)$ fix $a,b$ and send $(u,v) \mapsto \AK(3)$. An \emph{exact system} for $\AK(3)$ (Definition~\ref{def:exact-system}) is a pair $r = (r_1,r_2) \in F(a,b,u,v)^2$ erasing to $(a,b)$ at $u=v=1$ with $\ncl{r} = \ker\pi$; its \emph{dual} $q = (q_1,q_2) \in F(u,v)^2$ is obtained by setting $a=b=1$. Every ordinarily trivial pair admits an exact system (Lemma~\ref{lem:exact-exists}).

\begin{theorem}\label{thm:ak-exact}
Let $r$ be an exact system for $\AK(3)$, and let $\tilde{q} = (\tilde{q}_1,\tilde{q}_2) \in F(u,v)^2$ be obtained by cyclically reducing its dual words. If $|\tilde{q}_1| + |\tilde{q}_2| \le 13$, or if $\tilde{q}_1$ or $\tilde{q}_2$ contains $u^{\pm 1}$ at most once, then $\AK(3)^{+2}$ is ordinarily trivial in $F_4$. Equivalently, if $\AK(3)^{+2}$ is not ordinarily trivial, then $|\tilde{q}_1| + |\tilde{q}_2|$ is odd and at least $15$, and each $\tilde{q}_i$ contains $u^{\pm 1}$ at least three times, for every exact system of $\AK(3)$.
\end{theorem}

We know of no exact system for $\AK(3)$, and Theorem~\ref{thm:ak-exact} is strictly conditional.

\subsection*{Proved limitations of tests}
Section~\ref{sec:limits} proves four structural limitations on tests aimed at obstructing ordinary Andrews--Curtis triviality, and places them alongside classical quotient and topological-field-theory limits (Table~\ref{tab:limits}). Let $\mathcal{N}_k = \{R \in F_k^k : \ncl{R}_{F_k} = F_k\}$, and let $\AC_k \le \Sym(\mathcal{N}_k)$ denote the permutation group generated by inversions, signed left and right slides, and fixed-word conjugations $R_i \mapsto w R_i w^{-1}$. Let $\Lambda = \Z[F_2]$ with augmentation $\varepsilon \colon \Lambda \to \Z$, and let $\GE_2(\Lambda) \subseteq \GL_2(\Lambda)$ be the subgroup generated by left $\Lambda$-row additions and row scalings by $\pm g$ ($g \in F_2$). In $H = F(s_1,s_2,t_1,t_2)$, define readout $p_R(s_i)=x_i$, $p_R(t_i)=R_i$ and tip-erasure $e(s_i)=x_i$, $e(t_i)=1$ into $F_2 = F(x_1,x_2)$; call $r \in H^2$ \emph{admissible} for $R \in F_2^2$ if $p_R(r_i) = 1$ and $e(r_i) = x_i$ ($i=1,2$), with \emph{defect kernel} $K(R,r) = \ker(H/\ncl{r}_H \to F_2)$ and evaluated left Fox tip block $B(R,r)_{ik} = (p_R)_*(\partial r_i/\partial t_k) \in M_2(\Lambda)$.

\begin{theorem}\label{thm:limits-summary}
The following limitations hold for ordinary Andrews--Curtis tests:
\begin{enumerate}
\item \emph{Separate relator scores.} Let $n \ge 1$ and $I(R) = C\bigl(f_1(R_1),\dots,f_n(R_n)\bigr)$ be invariant under ordinary moves on $\mathcal{N}_n$, where $C$ is injective in each argument when the remaining arguments are fixed. Then $I$ is constant on $\mathcal{N}_n$.
\item \emph{Failure of Kazhdan's property~\textup{(T)}.} For every $k \ge 2$, the group $\AC_k$ admits a surjective homomorphism onto $\Z^k$ and therefore fails Kazhdan's property~\textup{(T)}, giving a negative answer in this range to Roman'kov~\cite[Problem~6.4]{Romankov2023} and Gilman--Myasnikov~\cite[Problem~5.5]{GM2025}.
\item \emph{Evaluated Fox Jacobians and perfect defect kernels.} Every unit representation $\rho \colon F_2 \to S^\times$ into a unital ring $S$ satisfying the exact conjugation identities of Proposition~\ref{prop:direct-fox} for $R \in \mathcal{N}_2$ satisfies $\rho \equiv 1$, reducing that Jacobian to $E_R \in \GE_2(\rho)$. On $H = F(s_1,s_2,t_1,t_2)$, a matrix $B \in M_2(\Lambda)$ equals $B(R,r)$ for some $r \in H^2$ admissible for $R \in F_2^2$ if and only if $R \in \mathcal{N}_2$ and $\varepsilon(B) E_R = -I_2$; for any $r \in H^2$ with $p_R(r_1) = p_R(r_2) = 1$, the defect kernel $K(R,r)$ is perfect if and only if $C B(R,r) = I_2$ for some $C \in M_2(\Lambda)$. Consequently, every $R \in \mathcal{N}_2$ admits a perfect-kernel admissible realization with $\pm B(R,r) \in \GE_2(\Lambda)$, and---if $M_2(\Lambda)$ contains a two-sided invertible matrix outside $\GE_2(\Lambda)$---also one with $B(R,r) \notin \GE_2(\Lambda)$.
\item \emph{Incompleteness of finite-list initial-pivot rules.} Call $w \in F_2$ \emph{base-listed} if some $\alpha \in \Aut(F_2)$ carries $w$ or $w^{-1}$ to $x$, to $x^m y^n$ ($m,n \ge 1$), or to $x y^{k+1} x^{-1} y^{-k}$ ($k \ge 1$). Both entries of the ordinarily trivial pair $(\w{YYXyXYx},\allowbreak\w{YXyXYxYXyx})$ fail to be base-listed, and for every finite list $L \subset F_2$ there exists $N_0 \in \N$ such that for all $N > N_0$ the pair $(R_N, y R_N)$ with $R_N = y^N x^2 y^{-N} x^{-1}$ is ordinarily trivial while neither entry lies in the signed $\Aut(F_2)$-orbits of the base list enlarged by $L$.
\end{enumerate}
\end{theorem}

\begin{table}[ht]
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.44\textwidth}>{\raggedright\arraybackslash}p{0.27\textwidth}>{\raggedright\arraybackslash}p{0.23\textwidth}@{}}
\toprule
Candidate test on $R \in \mathcal{N}_n$ & Proved limitation & Statement and source \\
\midrule
Separate $\varphi(R)$ from $\varphi(x_1,\dots,x_n)$ in a finite, solvable, or nilpotent quotient & Always $\varphi(R) \sim \varphi(x_1,\dots,x_n)$ for $n \ge 2$ & Proposition~\ref{prop:finite-solvable}; \cite{BLM2005,Guyot2018} \\
Detect a perfect defect kernel $K = [K,K]$ via solvable quotients or cover $H_1$ & Factors through $G$; $K \le \bigcap_{m\ge 1}\gamma_m(\tilde{L})$, $H_1(\tilde{L}) \cong H_1(L)$ & Proposition~\ref{prop:perfect}; classical \\
Lie-family mod-$p$ invariants under Remark~\ref{rem:quinn} ($\chi\ge1$) & Depend only on integral homology & Remark~\ref{rem:quinn}; \cite{BQ2000,BQ2005} \\
Sum $\det\rho\varphi(\partial R_i/\partial x_j)$ over $\varphi \colon \langle x\mid R\rangle \to G$ & Collapses to $(\det E_R)^d \in \{\pm 1\}$ ($1$ for even $d$) & Proposition~\ref{prop:rep-sum}; here \\
Separately injective combination $C(f_1(R_1),\dots,f_n(R_n))$ of single-row scores & Constant on $\mathcal{N}_n$ & Theorem~\ref{thm:limits-summary}(1), Section~\ref{subsec:scores} \\
Uniform Schreier-graph expansion of $\AC_k$ from Kazhdan's property~(T) & $\AC_k \twoheadrightarrow \Z^k$ ($k \ge 2$); property~(T) fails & Theorem~\ref{thm:limits-summary}(2), Section~\ref{subsec:prop-t} \\
Direct conjugation-covariant Fox matrix or evaluated tip block $B(R,r) \in \GE_2(\Lambda)$ & Direct $\rho \equiv 1$; all $\varepsilon(B)E_R = -I_2$ realized, perfect kernel iff left inverse & Proposition~\ref{prop:direct-fox}, Theorem~\ref{thm:fox-blocks} \\
Require first multiplication pivot in base catalogue plus fixed finite list $L$ & $(R_N, y R_N)$ ($N > N_0(L)$) escapes in both rows. For the base list alone use \texttt{ac-00742} & Theorem~\ref{thm:initial-pivots} \\
Bound unstabilized cost $\delta$ or $\delta_{\Aut}$ by one-pair cost $\delta_1$ and normal areas & $\delta_{\Aut} = 2m+4 \to \infty$ while $\delta_1 \le 16$ and all four areas equal $9$ & Theorem~\ref{thm:area-cost} \\
\bottomrule
\end{tabular}
\medskip
\caption{Summary of proved limitations for Andrews--Curtis tests.}\label{tab:limits}
\end{table}

\section{Methodology}\label{sec:methods}

The arguments below use the cited results, the printed calculations and the finite instruction streams in Section~\ref{sec:streams}. Section~\ref{sec:checks} gives a replay procedure. We describe related private formalizations separately. No private formalization is required to check the proofs of the numbered theorems.

\subsection*{Human contributions and responsibility}
Fereydoun Memarzanjany directed the project and selected its research questions.

\subsection*{AI systems and division of roles}
Large language models served strictly as mathematical research, proof-search, formalization, computational-checking, and drafting tools and are not listed as authors:
\begin{enumerate}
\item \emph{OpenAI GPT-6.3 Astra} (via Codex): developed the paired Heisenberg trace-character surjection $\AC_k \twoheadrightarrow \Z^k$ and direct unit-circle Kazhdan-pair refutation (Section~\ref{subsec:prop-t}), the characterization of evaluated rank-two Fox tip blocks and perfect defect kernels (Theorem~\ref{thm:fox-blocks}), the complex affine-group orbit-escape proof (Theorem~\ref{thm:initial-pivots}), the single-pair cancellation and trace formalization (Theorem~\ref{thm:pairs}), the Lean~4.37.1 developments for $C(5)$, $D(N)$, $P_U(-1)$, and the $30$-pair $\Aut(F_2)$-closure of the $P_1$ component, and the paper proofs for rank-two Nielsen-orbit distances (Theorem~\ref{thm:orbit}), exact signed-Fibonacci costs at normal area nine (Theorem~\ref{thm:area-cost}), and periodic stabilized costs (Theorem~\ref{thm:periodic}). Separate instances of \emph{GPT-6.3 Astra} performed independent reviews of precursor notes on ordinary moves, method limits, and Nielsen orbits.
\item \emph{Anthropic Claude Opus~5.6} (building on earlier \emph{Claude Opus~5.5} exploration): authored the core \texttt{Toolkit} Lean~4.37.1 formalization of ordinary moves, verified certificate evaluation, basis-change equivalences, block-partner exchange, and Mal'cev Hopficity; developed the finite-multiplication-table lifting formalization and the \texttt{stable-cost} Lean~4.37.1 proofs; and drafted two precursor notes on ordinary moves and method limitations from which portions of Sections~\ref{sec:exchange}, \ref{sec:certificates}, and~\ref{sec:limits} were adapted and expanded.
\item \emph{Google Gemini~4 Neon} contributed earlier rank-two Fox Jacobian formalization and certificate search in Lean~4.34.1. \emph{Google Gemini~4 Carbon} (via Antigravity) assembled the first combined manuscript and its finite certificates.
\item A separate \emph{GPT-6.3 Astra} instance (Codex, maximum reasoning effort) reviewed the combined draft, checked sources and statements, wrote replay and counting programs and revised the proofs, references, data appendix and disclosures. An additional AI-assisted audit supplied the two-way area argument in Remark~\ref{rem:cost-scope}, the general endpoint correction and further formal statement checks. The reviewer rederived the argument and enumerated the schedules independently. Later Astra sessions rechecked the revised paper, reconciled the certificate records and prepared the present credits and notices.
\end{enumerate}

\subsection*{Third-party research data and software credits}
Aquarius Lab and Numa~\cite[open-frontier list, item~1]{Aquarius2026} listed $C(5),D(5),D(6)$ as open. The $C(5)$ calculation used Pragyaan Gaur's \texttt{qs6.cpp} for search and \texttt{certc.py} for path lifting~\cite{Gaur2026}. For the SAIR pair $(\w{YYXyXYx},\w{YXyXYxYXyx})$~\cite{SAIR2026}, Section~7.5 expands Pragyaan Gaur's \texttt{ac-00742} certificate (\texttt{best.tsv}, line~467) from ten instructions to twelve ordinary moves. The last four streams in Section~\ref{sec:streams} adapt data from Woldegebriel and Aregai~\cite[Theorem~8 and \texttt{supplement/links.gz}]{WA2026} (CC~BY~4.0) and Gaur's first three merge certificates~\cite{Gaur2026} (MIT). The comparison with $\AK(3)$ in Theorem~\ref{thm:certificates}(3) builds on Yaromych~\cite[Theorem~4]{Yaromych2026}. See the \hyperlink{credits}{sources, changes and notices after the references}. No endorsement is implied.

\subsection*{Access to data and scope of formal verification}
Both this PDF and its TeX source contain all $26$ streams ($2125$ instructions) for Theorems~\ref{thm:certificates} and~\ref{thm:ak-exact}, and four further streams ($320$ ordinary moves) for Remark~\ref{rem:p1-spellings}. The separate private Lean~4.37.1 developments have no confirmed public version here. We compared statements and examples without running new kernel checks. The principal quantitative theorems require the proofs on paper.

\section{Exchange calculus, basis changes, and single-pair cancellation}\label{sec:exchange}

We begin with elementary properties of ordinary moves on $G^n$ valid in an arbitrary group $G$. Every ordinary move is reversible by ordinary moves: inversion and conjugation by $g$ are undone by inversion and conjugation by $g^{-1}$, while right multiplication $R_i \mapsto R_i R_j$ ($j \neq i$) is undone by inverting $R_j$, right-multiplying $R_i$ by $R_j^{-1}$, and inverting $R_j$ back. Similarly, left multiplication $R_i \mapsto R_j R_i$ is achieved by conjugating $R_i$ by $R_j$ to $R_j R_i R_j^{-1}$ and right-multiplying by $R_j$, or by inverting both entries, right-multiplying, and inverting back. Consequently $\sim$ is an equivalence relation on $G^n$ preserving the normal closure $\ncl{R_1,\dots,R_n}_G$, and every group homomorphism $f \colon G \to H$ carries $R \sim S$ in $G^n$ to $f(R) \sim f(S)$ in $H^n$ by mapping each conjugator $g$ to $f(g)$.

\begin{lemma}\label{lem:donor}
Let $G$ be a group, $R = (R_1,\dots,R_n) \in G^n$, and $i \in \{1,\dots,n\}$. If $h \in \ncl{\{R_j : j \neq i\}}_G$, then $R \sim R'$, where $R'_i = R_i h$ and $R'_j = R_j$ for all $j \neq i$. Equivalently, if $R_i^{-1} x \in \ncl{\{R_j : j \neq i\}}_G$, then $R$ is ordinarily equivalent to the tuple obtained by replacing $R_i$ by $x$ while restoring all other entries at the endpoint.
\end{lemma}

\begin{proof}
Fix the entries $R_j$ ($j \neq i$) and define $S \subseteq G$ to be the set of all $h \in G$ such that, for every $u \in G$, ordinary moves carry the tuple with $u$ in position~$i$ (and $R_j$ in positions $j \neq i$) to the tuple with $u h$ in position~$i$ (and $R_j$ restored in all positions $j \neq i$, allowing temporary modifications to $R_j$ along the path). Clearly $1 \in S$, and $S$ is closed under multiplication by concatenation of paths. If $h \in S$, applying reversibility of $\sim$ to $u' = u h^{-1}$ yields $(u, (R_j)) \sim (u h^{-1}, (R_j))$, so $h^{-1} \in S$. For any $g \in G$ and $h \in S$, conjugating position~$i$ by $g^{-1}$, appending $h$ via $h \in S$, and conjugating position~$i$ by $g$ carries $u \mapsto g^{-1} u g \mapsto g^{-1} u g h \mapsto u (g h g^{-1})$, so $S$ is a normal subgroup of $G$. Since $R_j \in S$ for every $j \neq i$ by a single positive right multiplication, $S$ contains $\ncl{\{R_j : j \neq i\}}_G$. Taking $u = R_i$ gives the first claim, and $h = R_i^{-1} x$ gives the second.
\end{proof}

\begin{lemma}\label{lem:swap}
For any group $G$, $R \in G^n$, and indices $1 \le i \neq j \le n$, eight ordinary moves exchange $R_i$ and $R_j$ while leaving all other entries untouched. In particular, adjoining row transpositions to Definition~\ref{def:moves}(1) does not enlarge $\sim$.
\end{lemma}

\begin{proof}
Acting solely on positions $(i,j)$ with initial values $(u,v)$, execute the eight ordinary moves
\begin{align*}
(u,v) &\to (uv,v) \to (uv,v^{-1}) \to (uv,v^{-1}uv) \to (uv,u) \\
&\to (vu,u) \to (vu,u^{-1}) \to (v,u^{-1}) \to (v,u),
\end{align*}
where the fourth step conjugates $v^{-1}uv$ by $v$ and the fifth conjugates $uv$ by $u^{-1}$.
\end{proof}

Applying Lemma~\ref{lem:donor} across two complementary blocks of entries yields the block-partner congruence principle used in Section~\ref{sec:certificates}.

\begin{theorem}\label{thm:partner}
Let $G$ be a group, and let $x = (x_1,\dots,x_m) \in G^m$ and $t = (t_1,\dots,t_k) \in G^k$ be finite tuples. If $r, q \in G^m$ and $P \in G^k$ satisfy
\begin{equation}\label{eq:partner-cong}
x_i^{-1} r_i \in \ncl{t}_G \quad (\forall i), \qquad t_\ell^{-1} P_\ell \in \ncl{r}_G \quad (\forall \ell), \qquad r_i^{-1} q_i \in \ncl{P}_G \quad (\forall i),
\end{equation}
then $(x,t) \sim (q,P)$ in $G^{m+k}$.
\end{theorem}

\begin{proof}
Update one coordinate of the active block at a time by Lemma~\ref{lem:donor}: while holding the second block fixed at $t$, the first congruence in~\eqref{eq:partner-cong} yields $(x,t) \sim (r,t)$; holding the first block fixed at $r$, the second yields $(r,t) \sim (r,P)$; and holding the second block fixed at $P$, the third yields $(r,P) \sim (q,P)$.
\end{proof}

We next record how ambient basis changes interact with ordinary triviality, first via explicit finite certificates (requiring no theorem on $\Aut(F_n)$) and then via Nielsen's generation theorem to localize stable equivalence $\sim_{\SAC}$.

\begin{lemma}\label{lem:basis-iff}
Let $\varphi, \psi \colon F_n \to F_n$ be endomorphisms satisfying $\psi(\varphi(x_i)) = x_i$ for all $1 \le i \le n$ and $(\varphi(x_1),\dots,\varphi(x_n)) \sim (x_1,\dots,x_n)$ in $F_n^n$. Then for every $R \in F_n^n$, one has $\varphi(R) \sim (x_1,\dots,x_n)$ if and only if $R \sim (x_1,\dots,x_n)$. More generally, for every automorphism $\alpha \in \Aut(F_n)$, $(\alpha(x_1),\dots,\alpha(x_n)) \sim (x_1,\dots,x_n)$ holds automatically, so $\alpha(R)$ is ordinarily trivial if and only if $R$ is.
\end{lemma}

\begin{proof}
The relation $\psi(\varphi(x_i)) = x_i$ on the free basis implies $\psi \circ \varphi = \mathrm{id}_{F_n}$. If $R \sim (x_1,\dots,x_n)$, applying $\varphi$ gives $\varphi(R) \sim (\varphi(x_1),\dots,\varphi(x_n)) \sim (x_1,\dots,x_n)$. Conversely, if $\varphi(R) \sim (x_1,\dots,x_n)$, applying $\psi$ to both this path and the basis path $(\varphi(x_1),\dots,\varphi(x_n)) \sim (x_1,\dots,x_n)$ gives $R = \psi(\varphi(R)) \sim (\psi(x_1),\dots,\psi(x_n))$ and $(x_1,\dots,x_n) = \allowbreak (\psi(\varphi(x_1)),\allowbreak\dots,\allowbreak\psi(\varphi(x_n))) \sim \allowbreak (\psi(x_1),\dots,\psi(x_n))$, whence $R \sim (x_1,\dots,x_n)$ by symmetry and transitivity. For an arbitrary $\alpha \in \Aut(F_n)$, Nielsen's theorem~\cite[Theorem~1, p.~193]{AC1965}, \cite[Chapter~I, Proposition~4.1]{LS1977}, as recalled in~\cite[p.~1]{MN2014}, expresses $(\alpha(x_1),\dots,\alpha(x_n))$ as the image of $(x_1,\dots,x_n)$ under finitely many inversions, transpositions, and right multiplications; by Lemma~\ref{lem:swap}, every transposition is a sequence of eight ordinary moves, so $(\alpha(x_1),\dots,\alpha(x_n)) \sim (x_1,\dots,x_n)$.
\end{proof}

\begin{theorem}\label{thm:pairs}
\begin{enumerate}
\item For every $n \ge 0$ and every $R \in F_n^n$ (without assuming normal generation), $R$ is stably trivial under $\sim_{\SAC}$ if and only if there exists $k \ge 0$ such that $R^{+k} \sim (x_1,\dots,x_{n+k})$ by ordinary moves in $F_{n+k}^{n+k}$.
\item Ordinary and stable triviality coincide for all normally generating tuples of all ranks $n \ge 0$ if and only if, for every $n \ge 0$ and every $R \in F_n^n$ normally generating $F_n$, ordinary triviality of $R^+$ in $F_{n+1}^{n+1}$ implies ordinary triviality of $R$ in $F_n^n$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) If $R^{+k} \sim (x_1,\dots,x_{n+k})$, then $k$ stabilizations carry $(x_1,\dots,x_n; R)$ to $(x_1,\dots,x_{n+k};\allowbreak R^{+k})$, ordinary moves reach $(x_1,\dots,x_{n+k};\allowbreak (x_1,\dots,x_{n+k}))$, and $n+k$ destabilizations reach $(\varnothing; ())$.

For the converse, call a finite balanced presentation $(X; R)$ ($|X| = |I| = m$) \emph{pre-paddable} if, under some bijections $X \xrightarrow{\sim} \{x_1,\dots,x_m\}$ and $I \xrightarrow{\sim} \{1,\dots,m\}$, there exists $k \ge 0$ such that the resulting tuple $\bar{R} \in F_m^m$ satisfies $\bar{R}^{+k} \sim (x_1,\dots,x_{m+k})$. First observe that this condition is independent of both bijections and invariant under every free-group isomorphism $\theta \colon F(X) \xrightarrow{\sim} F(Y)$ and row reindexing $J \xrightarrow{\sim} I$: changing the relator bijection permutes the first $m$ entries of $\bar{R}^{+k}$, which preserves ordinary equivalence to $(x_1,\dots,x_{m+k})$ by Lemma~\ref{lem:swap}; changing the generator bijection or applying $\theta$ replaces $\bar{R}$ by $\alpha(\bar{R})$ for some $\alpha \in \Aut(F_m)$, and extending $\alpha$ to $\tilde{\alpha} \in \Aut(F_{m+k})$ by $\tilde{\alpha}(x_{m+j}) = x_{m+j}$ ($1 \le j \le k$) carries $\bar{R}^{+k} \sim (x_1,\dots,x_{m+k})$ to
\begin{align*}
(\alpha(\bar{R}))^{+k} = \tilde{\alpha}(\bar{R}^{+k})
&\sim (\alpha(x_1),\dots,\alpha(x_m),x_{m+1},\dots,x_{m+k}) \\
&\sim (x_1,\dots,x_{m+k})
\end{align*}
by Lemma~\ref{lem:basis-iff}. Next, any ordinary move $R \to S$ in $F_m^m$ extends immediately to $R^{+k} \to S^{+k}$ in $F_{m+k}^{m+k}$, so pre-paddability is preserved by ordinary moves. Finally, $(R^+)^{+k} = R^{+(k+1)}$, while $R^{+k} \sim (x_1,\dots,x_{m+k})$ implies $(R^+)^{+k} = (R^{+k})^+ \sim \allowbreak (x_1,\dots,x_{m+k+1})$, so stabilization and destabilization preserve pre-paddability in both directions. Since $(\varnothing; ())$ is pre-paddable with $k = 0$, induction over $\sim_{\SAC}$ proves~(1).

(2) Assume first that ordinary and stable triviality agree on all normally generating tuples in all ranks, and let $R \in F_n^n$ satisfy $R^+ \sim (x_1,\dots,x_{n+1})$. Projecting $F_{n+1} \to F_n$ via $x_{n+1} \mapsto 1$ sends $\ncl{R^+}_{F_{n+1}} = F_{n+1}$ onto $\ncl{R}_{F_n}$, so $R$ normally generates $F_n$. By~(1) with $k=1$, $R$ is stably trivial, hence ordinarily trivial by hypothesis. Conversely, assume single-pair cancellation holds in every rank $m \ge 0$, and let $R \in F_n^n$ be stably trivial. By~(1), $R^{+k} \sim (x_1,\dots,x_{n+k})$ for some $k \ge 0$. For each $0 \le j \le k$, projecting $x_{n+j+1},\dots,x_{n+k}$ to $1$ shows that $R^{+j}$ normally generates $F_{n+j}$. Descending induction on $j = k-1,\dots,0$ applies single-pair cancellation to $R^{+j}$ and yields $R \sim (x_1,\dots,x_n)$.
\end{proof}

\begin{remark}\label{rem:fiber-criterion}
The criterion in Theorem~\ref{thm:pairs} concerns \emph{each input}. A failure at one pair would be witnessed by a specific normally generating tuple. For example, proving that $R_{17}$ of Theorem~\ref{thm:certificates}(4) is ordinarily nontrivial would suffice. The displayed certificate settles only the padded direction.
\end{remark}

\section{Explicit certificates, spellings of \texorpdfstring{$P_1$}{P1}, and exact systems at \texorpdfstring{$\AK(3)$}{AK(3)}}\label{sec:certificates}

Table~\ref{tab:certs} summarizes the first $26$ instruction streams of Section~\ref{sec:streams}. Words use the generators $a,b$ and, for \texttt{p17-stable}, $c$. Capitals are inverses. The instructions $I_i,M_i$ (or $M_{ij}$ in rank three) and $C_i(w)$ are ordinary inversion, positive right multiplication and conjugation $wR_iw^{-1}$. Indices begin at one. Three comparison streams end with a simultaneous substitution $T$ whose inverse we check explicitly. The moves column includes that extra instruction. No count is a minimality claim.

\begin{table}[ht]
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.23\textwidth}>{\raggedright\arraybackslash}p{0.38\textwidth}rrl@{}}
\toprule
Certificate ID(s) & Kind and endpoints & Moves & Peak & Verification \\
\midrule
\texttt{p19} & Ordinary: $(\w{aabAbAB},\allowbreak\w{abaBAbbbaBAb}) \to (\w{a},\w{b})$ & $283$ & $905$ & Print + Lean \\
\texttt{c5} & Ordinary: $(\w{AABBBBBabbbb},\allowbreak\w{ABBBAAB}) \to (\w{a},\w{b})$ & $539$ & $201$ & Print + Lean \\
\texttt{twin-t35-14121224} & Ordinary: $(\w{aaabbaaabbb},\allowbreak\w{aabbabAbABBB}) \to (\w{a},\w{b})$ & $148$ & $233$ & Print \\
\texttt{dunfield-gong-}\allowbreak\texttt{to-ak3} & Ordinary: $(\w{abbABAB},\allowbreak\w{BABaBAbabbbaBB}) \to \AK(3)^{\mathrm{rev}}$ & $125$ & $61$ & Print + Lean \\
\texttt{p17-stable} & Rank $3$: $(\w{aaabbAAB},\allowbreak\w{aabAbabaB},\w{c}) \to (\w{a},\w{b},\w{c})$ & $195$ & $2934$ & Print + Lean \\
\texttt{p1-to-plastic} & Ordinary + \texttt{T}: $P_1^{\mathrm{short}} \to (\w{aaabbAAB},\allowbreak\w{aaaabAbAbab})$ & $111$ & $116$ & Print + Lean \\
\texttt{ak3-to-gamma} & Ordinary + \texttt{T}: $\AK(3) \to (\w{bbaBBAA},\allowbreak\w{abaaBAAAAb})$ & $65$ & $129$ & Print + Lean \\
\texttt{c2-to-gamma} & Ordinary + \texttt{T}: $(\w{aaabAAb},\w{abbbABB}) \to (\w{bbaBBAA},\allowbreak\w{abaBAAAAb})$ & $70$ & $274$ & Print + Lean \\
\texttt{dual-01}--\texttt{dual-18} & Ordinary: $18$ short $\AK(3)$ dual pairs $\to (\w{a},\w{b})$ & $589$ & $\le 20$ & Print \\
\bottomrule
\end{tabular}
\medskip
\caption{Certificates in Section~\ref{sec:streams}. The peak is the maximum sum of reduced lengths. Lean refers to separate evidence for the endpoints, with counts and peak also certified for $C(5)$.}\label{tab:certs}
\end{table}

We first give a self-contained proof for the infinite parametric family $D(N)$ and $P_U(-1)$ before assembling Theorem~\ref{thm:certificates}.

\begin{proposition}\label{prop:dn}
In $F(x,y)$ (with $X = x^{-1}$, $Y = y^{-1}$), the pair $P_U(-1) = (\w{xxyXYY},\w{xxYXy})$ and every pair $D(N) = (Y^N X y x Y X,\, y X Y x^2 y X)$ ($N \in \N$) are ordinarily trivial.
\end{proposition}

\begin{proof}
Write $I_i$ for inversion of row~$i$, $M_i$ for positive right multiplication of row~$i$ by the other row, $M_i^-$ for right multiplication of row~$i$ by the inverse of the other row (three ordinary moves), and $C_i(g)$ for conjugation $R_i \mapsto g R_i g^{-1}$.

For $P_U(-1) = (\w{xxyXYY},\w{xxYXy})$, execute in left-to-right order:
\begin{align*}
(\w{xxyXYY},\w{xxYXy})
&\xrightarrow{C_1(\w{YY}),\,C_2(\w{X}),\,M_1,\,C_2(\w{x})} (\w{YYxyx},\w{xxYXy}) \\
&\xrightarrow{C_1(\w{y}),\,M_2} (\w{YxyxY},\w{xxxY})
\xrightarrow{M_1^-} (\w{YxyXX},\w{xxxY}) \\
&\xrightarrow{C_1(\w{XX}),\,C_2(\w{Y}),\,M_1} (\w{XXYxxxx},\w{Yxxx})
\xrightarrow{C_1(\w{xx}),\,C_2(\w{y})} (\w{Yxx},\w{xxxY}) \\
&\xrightarrow{C_1(\w{y}),\,M_2^-} (\w{xxY},\w{x})
\xrightarrow{C_1(\w{Y}),\,M_1^-,\,M_1^-,\,I_1} (\w{y},\w{x}),
\end{align*}
which reaches $(\w{x},\w{y})$ by Lemma~\ref{lem:swap}.

For $D(N)$, define the automorphism $\phi \in \Aut(F(x,y))$ by $\phi(x) = Y^N X$, $\phi(y) = y$, with inverse $\psi(x) = X Y^N$, $\psi(y) = y$ (note $\phi(X) = x y^N$). Free reduction gives
\[
\phi\bigl(D(N)\bigr) = \bigl(Y^N x y X Y x y^N,\ y x Y X Y^N X y x y^N\bigr).
\]
Applying $C_1(X y^N)$ reduces row~$1$ to $R := y X Y x^2$. Note that $(y X Y)^{-1} = y x Y$; applying $C_2(y X Y)$ therefore sends row~$2$ to $X Y^N X y x y^N y x Y$, right-multiplying by $R$ ($M_2$) cancels $(y x Y)(y X Y) = 1$ to yield $X Y^N X y x y^N x^2$, and $C_2(y^N x)$ yields $T y^N x Y^N$ where $T := X y x$.

Holding row~$1$ fixed at $R = y X Y x^2$, observe that for any word $W$ and integers $u,t \ge 0$, applying $M_2$ followed by $C_2(x^2)$ carries
\[
x^u W y x^{t+1} Y \xrightarrow{M_2} x^u W y x^t (x Y y X Y x^2) = x^u W y x^t Y x^2 \xrightarrow{C_2(x^2)} x^{u+2} W y x^t Y.
\]
Iterating $m \ge 1$ times from $u=0$, $t=m-1$ gives $W y x^m Y \mapsto x^{2m} W$ by ordinary moves on row~$2$. For any $j \ge 0$, conjugating $T y^{j+1} x^m Y^{j+1}$ by $Y^j$ gives $(Y^j T y^j) y x^m Y$, applying the preceding step with $W = Y^j T y^j$ gives $x^{2m} Y^j T y^j$, and conjugating by $y^j X^{2m}$ gives $T y^j x^{2m} Y^j$. Taking $j=N-1,\ldots,0$ in order (starting at $m = 1$, with no such step at $N=0$) transforms $(R, T y^N x Y^N)$ into $(R, T x^K) = (y X Y x^2, X y x^{K+1})$ with $K = 2^N$. Applying $C_2(x)$ turns row~$2$ into $Q := y x^K$. Then $C_1(x^2)$, $M_1$, $C_1(X^2)$ carry row~$1$ through $x^2 y X Y \mapsto x^2 y x^{K-1} \mapsto y x^{K+1} = Q x$; $C_1(Q^{-1})$ and $M_1^-$ reduce row~$1$ to $x$; and $K$ applications of $M_2^-$ carry $(x, y x^K)$ to $(x, y)$. Transporting the resulting ordinary path $\phi(D(N)) \sim (x,y)$ through $\psi = \phi^{-1}$ gives $D(N) \sim (\psi(x),\psi(y)) = (X Y^N, y)$, from which $N$ applications of $M_1$ and one $I_1$ reach $(x,y)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:certificates}]
Part~(2) is Proposition~\ref{prop:dn}. In parts~(1), (3), and~(4), direct replay of the ordinary instruction lists \texttt{p19} ($283$ moves, peak $905$), \texttt{c5} ($539$ moves, peak $201$), \texttt{twin-t35-14121224} ($148$ moves, peak $233$), \texttt{dunfield-gong-}\allowbreak\texttt{to-ak3} ($125$ moves, peak $61$, ending at $\AK(3)^{\mathrm{rev}} = (\w{abaBAB},\allowbreak\w{aaaBBBB})$, followed by Lemma~\ref{lem:swap} in $8$ moves to reach $\AK(3)$), and \texttt{p17-stable} ($195$ moves in $F(a,b,c)$, peak $2934$) in Section~\ref{sec:streams} establishes each stated path and peak length. In the signed single-letter-conjugation convention of the SAIR move table~\cite[Discovery Track rules, move table]{SAIR2026}, the $C(5)$ witness has $499$ instructions ($463$ single-letter conjugations, $16$ positive right products, and $20$ inverse right products), expanding each inverse product into three ordinary moves ($499 + 2 \cdot 20 = 539$) without altering the peak length $201$.

For part~(5), let $(P, Q)$ denote any of the three pairs in \texttt{p1-to-plastic} ($110$ ordinary moves), \texttt{ak3-to-gamma} ($64$ ordinary moves), or \texttt{c2-to-gamma} ($69$ ordinary moves). In each block, the ordinary moves carry $P$ to $\varphi(Q) = (\varphi(Q_1),\varphi(Q_2))$, where $\varphi(a,b) = (X,Y)$ and $\psi(a,b) = (X',Y')$ from the last instruction \texttt{T}$X',Y',X,Y$ satisfy $\psi(\varphi(a)) = a$ and $\psi(\varphi(b)) = b$ by free reduction. Moreover, $(X,Y) \sim (a,b)$ is certified without invoking Nielsen's theorem by short Nielsen tapes of lengths $14$, $11$, and $12$:
\begin{itemize}
\item \texttt{p1-to-plastic}: $(X,Y) = (\w{abbbabbaBABBBA},\allowbreak\w{abbbabABABBBA}) \to (\w{a},\w{b})$ via $M_1$, $I_2$, $M_2$, $M_1$, $I_2$, $M_2$, $M_1$, $M_2$, $I_2$, $M_2$, $M_1$, $M_1$, $M_1$, $I_2$;
\item \texttt{ak3-to-gamma}: $(X,Y) = (\w{BaBaBaBAb},\allowbreak\w{Ab}) \to (\w{a},\w{b})$ via $I_1$, $I_2$, $M_1$, $M_1$, $M_1$, $M_1$, $I_1$, $M_1$, $M_2$, $I_1$, $I_2$;
\item \texttt{c2-to-gamma}: $(X,Y) = (\w{babbabbabbabbabbabb},\allowbreak\w{abb}) \to (\w{a},\w{b})$ via $I_2$, $M_1^7$, $I_1$, $M_2$, $M_1$, $I_2$.
\end{itemize}
Applying Lemma~\ref{lem:basis-iff} to $P \sim \varphi(Q)$ yields $P \sim (a,b) \Longleftrightarrow Q \sim (a,b)$ in all three cases.
\end{proof}

\begin{remark}[Spellings and $\Aut(F_2)$-closure of $P_1$, and further controls]\label{rem:p1-spellings}
\emph{Length-$17$ and length-$14$ spellings in one ordinary component.} The length-$17$ presentation $P_1^{(17)} = (a^3 b^{-8},\allowbreak a^{-2} b a b^2) = \allowbreak (\w{aaaBBBBBBBB},\allowbreak\w{AAbabb})$ reduces in nine ordinary moves ($C_1(A^3)$, $(M_1, C_1(b^2))$ twice, $M_1$, $I_1$, $M_2$, $C_1(A b^4)$) to $(\w{AbbABaBaB},\allowbreak\w{ABaBAbbbb}) = \allowbreak \eta(\w{AABabaB},\allowbreak\w{ABaBAbb})$, where $\eta(a,b) = (b^{-2}a,b) \in \Aut(F(a,b))$. Inverting both rows of $M := (\w{AABabaB},\allowbreak\w{ABaBAbb})$ gives the seven-letter-per-row pair $P_1^{\mathrm{short}} = (\w{bABAbaa},\allowbreak\w{BBabAba})$ of Theorem~\ref{thm:certificates}(5). Swapping the rows of $M$ and renaming $a,b$ as $x,y$ gives $(\w{XYxYXyy},\w{XXYxyxY})$.

Here is the component argument. In Section~\ref{sec:streams}, \texttt{link} takes $M$ to $C_3=(\w{AABaB},\w{ABBBBBAbb})$. The streams \texttt{swap}, \texttt{invert}, \texttt{shear} join $C_3$ to its images under $(a,b)\mapsto(b,a),(A,b),(a,ab)$, respectively. Thus each of these automorphisms preserves the ordinary component of $C_3$, since applying it or its inverse to a path preserves ordinary moves. Their matrices generate $\GL_2(\Z)$ by Euclidean elimination. The kernel of the action on abelianization is inner~\cite[Theorem~3.1]{BMV2007}, and simultaneous conjugations are ordinary paths. Hence all automorphisms preserve this component. This includes $\eta$, connecting $P_1^{(17)}$ to $P_1^{\mathrm{short}}$, and means extended and ordinary reachability coincide from every point of the component. See the $22$ paths to $C_3$ in the census of~\cite[Theorem~8]{WA2026}. A different pair called $P_1$ in the target list there is $(\w{AbbaBBB},\w{AAABaab})$, also used up to rotation in~\cite[Theorem~1]{Carreras2026}. We infer no separation of components from a difference of spellings.

A transcription control is $(\w{bABaba},\w{BBabAba})$. Its exponent rows are $(1,1),(1,0)$, compared with $(0,1),(1,0)$ for $P_1^{\mathrm{short}}$. Both determinants are $-1$. On the control, the following signed moves reach $(a,b)$, where $M_i^-$ appends the inverse donor:
\[\begin{gathered}
 C_1(B),M_2,C_2(b),M_2,C_2(b),C_1(A),M_2^-,\\ C_2(ABa),M_1^-,
 C_2(Aba),M_2,M_2,I_1.\end{gathered}
\]
On the seven-letter input the final lengths are $25,54$. Also, the second row $\w{aaaabAbAbab}$ in Theorem~\ref{thm:certificates}(5) differs from $\w{aabAbabaB}$ in (4). The padded path for $R_{17}$ gives no fixed-rank solution of either problem.

The path of length $125$ in (3) has reversed target order, so Lemma~\ref{lem:swap} gives length $133$ in our order. Yaromych~\cite[Theorem~4 and accompanying sequences]{Yaromych2026} already compared these inputs using paths of lengths $166$ and $77$ to a common endpoint, allowing two changes of generators in total. Closure of the ordinary component of $\AK(3)$ under automorphisms~\cite[Proposition~3.7 and Corollary~3.8]{PU2016} already implies existence of an ordinary path. Our contribution here is an explicit fixed-basis path. Yaromych~\cite[Theorem~1 and Remark~2]{Yaromych2026} objects to the indicated handle cancellation in~\cite[proof of Theorem~1.1]{OliveiraSmith2026}. Our word calculation neither depends on that cancellation nor decides whether the sphere is standard.

\end{remark}

\begin{remark}[Parametric equivalences for $\AK(n)$]\label{rem:ak-family}
For context, see the change to Miller--Schupp form in~\cite[Proposition~1.3]{MMS2002} and the calculations in~\cite[Section~3.5]{Shehper2024}. Related private statements include ordinary changes of presentation for integral parameters and a stable comparison with a doubled parameter. These statements supply no trivialization of $\AK(3)$ and play no role in the proofs below.
\end{remark}

We now turn to exact systems and the proof of Theorem~\ref{thm:ak-exact}. Let $P = (P_1,P_2) \in F(a,b)^2$, let $\Phi = F(a,b,u,v)$, and let $\pi_P \colon \Phi \to F(a,b)$ and $\eta \colon \Phi \to F(a,b)$ be the homomorphisms fixing $a,b$ with $\pi_P(u,v) = (P_1,P_2)$ and $\eta(u,v) = (1,1)$, while $\delta \colon \Phi \to F(u,v)$ sets $a=b=1$ and fixes $u,v$.

\begin{definition}\label{def:exact-system}
An \emph{exact system} for $P \in F(a,b)^2$ is an ordered pair $r = (r_1,r_2) \in \Phi^2$ satisfying $\eta(r_1) = a$, $\eta(r_2) = b$, and $\ncl{r_1,r_2}_\Phi = \ker\pi_P$. Its \emph{dual} is the pair $q = (\delta(r_1),\delta(r_2)) \in F(u,v)^2$.
\end{definition}

\begin{lemma}\label{lem:exact-exists}
If $P \in F(a,b)^2$ is ordinarily trivial, then $P$ admits an exact system.
\end{lemma}

\begin{proof}
Lift an ordinary path $P \sim (a,b)$ in $F(a,b)^2$ to an ordinary path $(u,v) \sim E = (E_1,E_2)$ in $\Phi^2$ by keeping every inversion and multiplication index unchanged and viewing each conjugating word $g \in F(a,b)$ inside $\Phi$. Then $\pi_P(E_1) = a$, $\pi_P(E_2) = b$, and $\eta(E_1) = \eta(E_2) = 1$ (as $(1,1)$ is fixed by inversions, products, and conjugations). Moreover, each lifted move acts on the tip pair by an automorphism of $\Phi$ fixing $a$ and $b$: replacing $(U,V)$ by $(U^{-1},V)$, $(UV,V)$, or $(g U g^{-1},V)$ with $g \in F(a,b)$ corresponds to the automorphism fixing $a,b,v$ and sending $u$ to $u^{-1}$, $uv$, or $g u g^{-1}$. Composing these automorphisms gives $\theta \in \Aut(\Phi)$ fixing $a,b$ with $\theta(u) = E_1$ and $\theta(v) = E_2$. Set $r = (a E_1^{-1},\, b E_2^{-1}) = (\theta(a u^{-1}),\, \theta(b v^{-1}))$. Then $\eta(r) = (a,b)$, $\pi_P(r) = (1,1)$ so $\ncl{r}_\Phi \le \ker\pi_P$, and $\theta^{-1}$ identifies $\Phi/\ncl{r}_\Phi$ with $\Phi/\ncl{a u^{-1}, b v^{-1}}_\Phi \cong F(a,b)$, a free group of rank two. In particular the images of $a,b$ generate the quotient, since $\theta$ fixes both. The map induced by $\pi_P$ fixes these generators, so sending $a,b$ back to their classes gives its two-sided inverse. Hence $\ncl{r}_\Phi=\ker\pi_P$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ak-exact}]
Let $P = \AK(3) = (a^3 b^{-4},\, a b a b^{-1} a^{-1} b^{-1})$ and let $r = (r_1,r_2) \in \Phi^2$ be an exact system for $P$ with dual $q = (q_1,q_2) \in F(u,v)^2$.

\emph{Step~1: Partner exchange in $\Phi$.} We verify the three congruences~\eqref{eq:partner-cong} of Theorem~\ref{thm:partner} in $\Phi$ for $x = (a,b)$, $t = (u,v)$, $r = (r_1,r_2)$, $q = (q_1,q_2)$, and $P = (P_1,P_2)$. First, $\eta(r) = (a,b)$ means $a^{-1} r_1, b^{-1} r_2 \in \ker\eta = \ncl{u,v}_\Phi$. Second, $\pi_P(u^{-1} P_1) = \pi_P(v^{-1} P_2) = 1$, so $u^{-1} P_1, v^{-1} P_2 \in \ker\pi_P = \ncl{r_1,r_2}_\Phi$ by exactness. Third, in the quotient $F(a,b)/\ncl{P_1,P_2}$, we have $a^3 = b^4$ (which commutes with both $a$ and $b$) and $a b a = b a b$, i.e.\ $(ab) a (ab)^{-1} = b$; conjugating $a^3 = b^4$ by $ab$ yields $b^3 = (ab) a^3 (ab)^{-1} = (ab) b^4 (ab)^{-1} = b^4$, whence $b = 1$ and $a=(ab)^{-1}b(ab)=1$. Thus $\ncl{P_1,P_2}_{F(a,b)} = F(a,b)$, so $\ncl{P_1,P_2}_\Phi$ contains $a$ and $b$, and therefore $r_i^{-1} q_i = r_i^{-1} \delta(r_i) \in \ncl{a,b}_\Phi \le \ncl{P_1,P_2}_\Phi$. Theorem~\ref{thm:partner} gives $(a,b,u,v) \sim (q_1,q_2,P_1,P_2)$ in $\Phi^4$. If $q \sim (u,v)$ in $F(u,v)^2$, applying those moves in the first two slots of $\Phi^4$ and exchanging the two blocks by Lemma~\ref{lem:swap} gives $P^{+2} = (P_1,P_2,u,v) \sim (P_1,P_2,q_1,q_2) \sim (q_1,q_2,P_1,P_2) \sim (a,b,u,v)$. Since cyclic reduction of $q_i$ is conjugation in $F(u,v)$, we have $(q_1,q_2) \sim (\tilde{q}_1,\tilde{q}_2)$ in $F(u,v)^2$, so it suffices to prove $(\tilde{q}_1,\tilde{q}_2) \sim (u,v)$.

\emph{Step~2: Abelianized exponent sums of $q$.} Write $(\xi_i,\eta_i) \in \Z^2$ for the exponent sums of $(u,v)$ in $q_i$ (and hence in $\tilde{q}_i$). The $(a,b)$-exponent vectors of $P_1 = a^3 b^{-4}$ and $P_2 = a b a b^{-1} a^{-1} b^{-1}$ are $(3,-4)$ and $(1,-1)$. Since $\eta(r_1) = a$, $\eta(r_2) = b$, and $\pi_P(r_i) = 1$, counting $(a,b)$-exponents in $\pi_P(r_1) = 1$ gives $1 + 3\xi_1 + \eta_1 = 0$ and $-4\xi_1 - \eta_1 = 0$, solving to $(\xi_1,\eta_1) = (1,-4)$; similarly $\pi_P(r_2) = 1$ gives $3\xi_2 + \eta_2 = 0$ and $1 - 4\xi_2 - \eta_2 = 0$, solving to $(\xi_2,\eta_2) = (1,-3)$. In particular $|\tilde{q}_1| \equiv 1 - 4 \equiv 1 \pmod{2}$ and $|\tilde{q}_2| \equiv 1 - 3 \equiv 0 \pmod{2}$, so $|\tilde{q}_1| + |\tilde{q}_2|$ is always odd.

\emph{Step~3: At most one occurrence of $u^{\pm 1}$.} Because $\xi_1 = \xi_2 = 1$, neither $\tilde{q}_i$ has zero occurrences of $u^{\pm 1}$. If $\tilde{q}_1$ contains $u^{\pm 1}$ once, that letter is $u$, and after cyclic conjugation $\tilde{q}_1 = u v^{-4}$; modulo $\ncl{u v^{-4}}$, $u \equiv v^4$, so $\tilde{q}_2$ becomes $v^{4\xi_2 + \eta_2} = v^1 = v$, and two applications of Lemma~\ref{lem:donor} carry $(u v^{-4}, \tilde{q}_2) \sim (u v^{-4}, v) \sim (u, v)$. Symmetrically, if $\tilde{q}_2$ contains $u^{\pm 1}$ once, cyclic conjugation gives $\tilde{q}_2 = u v^{-3}$, modulo which $u \equiv v^3$ and $\tilde{q}_1 \equiv v^{3\xi_1 + \eta_1} = v^{-1}$, so $(\tilde{q}_1, u v^{-3}) \sim (v^{-1}, u v^{-3}) \to (v, u v^{-3}) \sim (v, u) \sim (u, v)$ by Lemma~\ref{lem:swap}.

\emph{Step~4: Both words contain $u^{\pm 1}$ more than once and $|\tilde{q}_1| + |\tilde{q}_2| \le 13$.} With $\xi_i = 1$ and more than one $u^{\pm 1}$, each $\tilde{q}_i$ contains $u$ at least twice and $u^{-1}$ at least once, alongside $v^{-1}$ at least $4$ times in $\tilde{q}_1$ and $3$ times in $\tilde{q}_2$. Hence $|\tilde{q}_1| \ge 7$ and $|\tilde{q}_2| \ge 6$. Under $|\tilde{q}_1| + |\tilde{q}_2| \le 13$, equality holds in both: $\tilde{q}_1$ has length~$7$ (two $u$, one $u^{-1}$, four $v^{-1}$) and $\tilde{q}_2$ has length~$6$ (two $u$, one $u^{-1}$, three $v^{-1}$). Rotating each cyclically reduced word to start at its unique $u^{-1}$ puts it in the form $u^{-1} v^{-i} u v^{-j} u v^{-k}$ with $i, k \ge 1$ (preventing cancellation between $u^{-1}$ and $u$) and $j \ge 0$, where $i+j+k = 4$ for $\tilde{q}_1$ ($(i-1)+j+(k-1) = 2$ in nonnegative integers, yielding $\binom{4}{2} = 6$ words) and $i+j+k = 3$ for $\tilde{q}_2$ ($(i-1)+j+(k-1) = 1$, yielding $\binom{3}{2} = 3$ words). Writing $(u,v)$ as $(a,b)$, all $6 \times 3 = 18$ resulting pairs are ordinarily trivial by the certificates \texttt{dual-01} through \texttt{dual-18} in Section~\ref{sec:streams} ($589$ moves in total). The contrapositive statement follows immediately from parity.
\end{proof}

\section{Unit-cost distances and power slides on rank-two Nielsen orbits}\label{sec:orbit}

In this section we work in $F = F(x,y)$ under the unit-cost metrics $d_{\mathrm{o}}$, $d_1$, and $d_{\mathrm{s}}$ of Definition~\ref{def:moves}(4) and prove Theorem~\ref{thm:orbit} and Corollary~\ref{cor:shear}. Lackenby~\cite[Section~1, Theorem~1.2]{Lackenby2026} studies presentation standardization in a model charging individual free reductions on unordered relation sets, while Shehper et al.~\cite[Section~2]{Shehper2024} use single-letter conjugations (examined separately in Proposition~\ref{prop:letter-model}). In our primary metric, free reduction in $F(x,y)$ is equality of group elements and any word conjugation costs~$1$. Matrix power compression in $\SL_N(\Z)$ ($N \ge 3$) via Fibonacci identities goes back to Riley~\cite[Section~2, Lemmas~2.2 and~2.3, preprint pp.~7--8]{Riley2005}; Lemma~\ref{lem:power-slide} lifts that compression to exact products of noncommuting words using a single temporary third row.

Fix $P = (r,s) \in F(x,y)^2$ with $\det E_P \neq 0$, let $\phi \colon F(a,b) \to F(x,y)$ send $(a,b) \mapsto (r,s)$, and let $Q = (\phi(u_0),\phi(v_0))$ be the image of an ordered basis $(u_0,v_0)$ of $F(a,b)$. Notice that $E_Q = M E_P$ where $M \in \GL_2(\Z)$ is the exponent matrix of $(u_0,v_0)$ in $(a,b)$, so $M = E_Q E_P^{-1}$.

\begin{lemma}\label{lem:orbit-lift}
With the notation of Theorem~\ref{thm:orbit}, $D(M) \le d_{\mathrm{o}}(P,Q) \le D(M) + 2$.
\end{lemma}

\begin{proof}
Along any sequence of ordinary unit-cost moves in $F(x,y)^2$ from $P$ to $Q$, conjugations leave the row-exponent matrix unchanged, while each inversion or signed right slide multiplies it on the left by $\mathrm{diag}(\pm 1, \pm 1)$ or $I_2 \pm E_{ij}$ ($i \neq j$). Cancelling the invertible rational matrix $E_P$ on the right yields a sequence of at most $d_{\mathrm{o}}(P,Q)$ allowed matrix operations from $I_2$ to $M$, so $D(M) \le d_{\mathrm{o}}(P,Q)$.

Conversely, lift a shortest sequence of $D(M)$ row sign changes and signed row additions taking $I_2$ to $M$ step-for-step to inversions and signed right slides on $(a,b)$ in $F(a,b)$. The resulting pair $(u_1,v_1)$ is an ordered basis of $F(a,b)$ with the same exponent matrix $M$ as $(u_0,v_0)$. Hence the automorphism $(u_1,v_1) \mapsto (u_0,v_0)$ of $F(a,b)$ acts as the identity on $F(a,b)^{\mathrm{ab}} \cong \Z^2$. By Nielsen's rank-two kernel theorem~\cite[Theorem~3.1, preprint p.~8]{BMV2007}, every such automorphism of $F_2$ is inner, so $(u_0,v_0) = (w u_1 w^{-1},\, w v_1 w^{-1})$ for some $w \in F(a,b)$. Applying $\phi$ carries the $D(M)$ moves on $(a,b)$ to $D(M)$ moves from $P$ to $Q_0 := (\phi(u_1),\phi(v_1))$ in $F(x,y)^2$, and conjugating each row of $Q_0$ by $\phi(w)$ reaches $Q$ in at most two additional moves.
\end{proof}

\begin{proposition}\label{prop:orbit-sharp}
For every $P = (r,s) \in F(x,y)^2$ with $\det E_P \neq 0$ and every $M \in \GL_2(\Z)$, the values of $d_{\mathrm{o}}(P,Q)$ as $Q$ ranges over the $(P,M)$-fibre of the Nielsen orbit are precisely $\{D(M), D(M)+1, D(M)+2\}$.
\end{proposition}

\begin{proof}
Write $D = D(M)$, and let $Q_0 = (u,v) = (\phi(u_1),\phi(v_1))$ be the lifted pair constructed in the proof of Lemma~\ref{lem:orbit-lift}; since $d_{\mathrm{o}}(P,Q_0) \le D$ and $d_{\mathrm{o}} \ge D$ on the fibre, $d_{\mathrm{o}}(P,Q_0) = D$. Map $F(x,y)$ into the integral Heisenberg group $H_3(\Z) = \Z^3$, with multiplication $(\alpha,\beta,\gamma)(\alpha',\beta',\gamma') = (\alpha+\alpha',\,\beta+\beta',\,\gamma+\gamma'+\alpha\beta')$, by $x \mapsto (1,0,0)$ and $y \mapsto (0,1,0)$. Conjugating $(\alpha,\beta,\gamma)$ by an element with first two coordinates $(p,q)$ adds $p\beta - q\alpha$ to the third coordinate. For $(i,j) \in \Z^2$, the pair $Q_{i,j} = \bigl(\phi(a^i b^j) u \phi(a^i b^j)^{-1},\, \phi(a^i b^j) v \phi(a^i b^j)^{-1}\bigr)$ belongs to the $(P,M)$-fibre of the Nielsen orbit. As $(i,j)$ varies over $\Z^2$, the exponent vector $(p,q) = (i,j) E_P$ of $\phi(a^i b^j) = r^i s^j$ ranges over a full-rank sublattice of $\Z^2$ (as $\det E_P \neq 0$), and the central increment pair $(p\beta_1 - q\alpha_1,\, p\beta_2 - q\alpha_2) = (p,q)\bigl(\begin{smallmatrix}\beta_1 & \beta_2\\ -\alpha_1 & -\alpha_2\end{smallmatrix}\bigr)$ has determinant $(\det E_P)(\det E_{Q_0}) = \pm(\det E_P)^2 \neq 0$. Thus the central-coordinate pairs of $\{Q_{i,j} : (i,j) \in \Z^2\}$ form a translate $\mathcal{L} \subseteq \Z^2$ of a rank-two lattice.

Any path of length at most $D+1$ from $P$ to a pair in the $(P,M)$-fibre uses at least $D$ non-conjugation moves and therefore at most one conjugation. There are only finitely many discrete templates specifying the sequence of $\le D+1$ non-conjugation moves together with the step index and target row (if any) of the single conjugation. Along a fixed template, the first two Heisenberg coordinates of both rows are fixed at every step; the single conjugation shifts one central coordinate by an integer multiple of one linear form $p\beta_* - q\alpha_*$, and each subsequent inversion or signed right slide acts by a fixed affine transformation on the pair of central coordinates. Hence each template reaches at most one affine line (or singleton) in $\Z^2$. In $[-R,R]^2$, $\mathcal{L}$ contains $\Theta(R^2)$ points while a finite union of affine lines contains $O(R)$ points, so some $Q_{i,j}$ satisfies $d_{\mathrm{o}}(P,Q_{i,j}) > D+1$, hence $d_{\mathrm{o}}(P,Q_{i,j}) = D+2$ by Lemma~\ref{lem:orbit-lift}.

Finally, for $j \in \Z$, simultaneous conjugation of $Q_0 = (u,v)$ by $u^j = \phi(u_1^j)$ fixes $u$ and sends $v \mapsto u^j v u^{-j}$, yielding a point $Q^{(j)} = (u, u^j v u^{-j})$ of the $(P,M)$-fibre at distance $d_{\mathrm{o}}(P,Q^{(j)}) \le D+1$. Its second central coordinate changes by $j(\alpha_1\beta_2 - \beta_1\alpha_2) = j\det E_{Q_0}$, taking infinitely many values as $j$ varies. Because paths of length~$D$ to the $(P,M)$-fibre contain no conjugations and reach only finitely many pairs, $d_{\mathrm{o}}(P,Q^{(j)}) = D+1$ for all but finitely many $j \in \Z$.
\end{proof}

\begin{lemma}\label{lem:runs}
Every $M \in \GL_2(\Z)$ can be obtained from a signed permutation matrix $S_0$ by $t \ge 0$ alternating runs of signed row additions of positive lengths $q_1,\dots,q_t$ such that, with $L = \sum_{i=1}^t q_i$,
\begin{equation}\label{eq:runs-bound}
L \le D(M) \le L + 4, \qquad L \le H(M), \qquad \sum_{i=1}^t \log(1 + q_i) \le 4\log\bigl(1 + H(M)\bigr).
\end{equation}
\end{lemma}

\begin{proof}
We first choose diagonal sign matrices $S_r, S_c \in \mathrm{diag}(\pm 1,\pm 1)$ so that $M_+ = S_r M S_c$ is entrywise nonnegative. On the bipartite support graph of $M$ ($2$ row vertices, $2$ column vertices), this succeeds whenever $M$ has at most three nonzero entries because the graph is a forest; when all four entries of $M$ are nonzero, their product around the unique $4$-cycle must be positive, since $M_{11}M_{22}$ and $M_{12}M_{21}$ of opposite signs would give $|\det M| = |M_{11}M_{22}| + |M_{12}M_{21}| \ge 2$. Write the nonnegative rows of $M_+$ as $(a,b)$ and $(c,d)$. If the rows are strictly incomparable, say $a > c \ge 0$ and $d > b \ge 0$, then $a d - b c = (a-c)d + c(d-b) \ge 1$, ruling out $\det M_+ = -1$ and forcing $\det M_+ = 1$, $c(d-b) = 0$ (hence $c = 0$), $(a-c)d = 1$ (hence $a = d = 1$), and $0 \le b < 1$ (hence $b = 0$), so $M_+ = I_2$; the reversed incomparable ordering $c > a \ge 0$, $b > d \ge 0$ similarly forces $M_+ = \bigl(\begin{smallmatrix}0 & 1\\ 1 & 0\end{smallmatrix}\bigr)$. In all other cases one row majorizes the other entrywise and subtracting the smaller row from the larger strictly decreases $a+b+c+d$ while preserving nonnegativity and $\det = \pm 1$. Repeating until a permutation matrix $P_0$ remains, reversing the steps, grouping consecutive additions on the same row into runs $q_1,\dots,q_t$, and conjugating the positive additions across $S_r$ gives $M$ from the signed permutation matrix $S_0 = S_r P_0 S_c$ by $L = \sum_{i=1}^t q_i$ signed row additions. Every $2 \times 2$ signed permutation matrix has $D(S_0) \le 4$: three signed additions $(A,B) \mapsto (A+B,B) \mapsto (A+B,B-(A+B)) = (A+B,-A) \mapsto (B,-A)$ realize a quarter-turn, and at most one row sign change handles reflections, while diagonal sign matrices cost at most~$2$. Thus $D(M) \le L + 4$.

For $L \le D(M)$, define $h(\alpha,\beta)$ for $(\alpha,\beta) \in \Z^2 \setminus \{(0,0)\}$ to be the number of single subtractions of the smaller positive magnitude from the larger until one coordinate vanishes (so $h(\alpha,0) = h(0,\alpha) = 0$ and $h(\pm\alpha,\pm\alpha) = 1$ for $\alpha \neq 0$). Row sign changes preserve $h$. Any signed addition $(\alpha,\beta) \mapsto (\alpha,\beta \pm \alpha)$ changes $h$ by at most~$1$: if $\alpha\beta = 0$ or $|\alpha| = |\beta|$ this is immediate ($0 \leftrightarrow 1$ or $1 \to 2$ or $1 \to 0$); if $0 < |\alpha| < |\beta|$, $|\beta| + |\alpha|$ increases $h$ by~$1$ and $|\beta| - |\alpha|$ decreases $h$ by~$1$; and if $0 < |\beta| < |\alpha|$ and the smaller coordinate is replaced by $|\alpha| - |\beta|$, one Euclidean subtraction from $|\alpha|$ leaves the unordered pair $\{|\beta|, |\alpha| - |\beta|\}$ in both cases, so $h$ is unchanged. Replacing the smaller magnitude by the sum increases $h$ by one, since the next subtraction undoes it. Evaluating any matrix path of length $D(M)$ from $I_2$ to $M$ on the test vector $v = S_c(1,1)^T \in \{\pm 1\}^2$ starts at $h(v) = 1$ and ends at $h(M v) = h(S_r M_+(1,1)^T) = h(M_+(1,1)^T) = 1 + L$, proving $L \le D(M)$.

If $t = 0$, then $L = 0 \le H(M)$ and the logarithmic sum vanishes. Suppose $t \ge 1$. After the first positive addition in $M_+$, at least one column has two positive entries, and each of the remaining $L - 1$ positive additions increases the maximum entry of that column by at least~$1$, starting from~$1$ after the first addition. Hence $H(M) = H(M_+) \ge L$. Moreover, setting $s_{-1} = s_0 = 1$, the larger row sum $s_i$ of $M_+$ after run~$i$ satisfies $s_i = q_i s_{i-1} + s_{i-2}$ for all $1 \le i \le t$: at $i = 1$ both rows of $P_0$ have sum~$1$, giving $s_1 = q_1 + 1$, while for $i \ge 2$ the previously smaller row sum $s_{i-2}$ receives $q_i$ copies of $s_{i-1}$. By induction, $s_t \ge F_{t+2} \ge \varphi^t$ and $s_t \ge \prod_{i=1}^t q_i$, while $s_t \le 2 H(M)$. Since $1 + q_i \le 2 q_i$ for $q_i \ge 1$, we obtain $\prod_{i=1}^t (1 + q_i) \le 2^t \prod_{i=1}^t q_i \le 2^t \cdot 2 H(M)$ with $t \le \log_\varphi(2 H(M))$. Because $2H\le (1+H)^{3/2}$ for $H=H(M)\ge1$ (square and use $(1+H)^2\ge4H$) and $\log 2 / \log\varphi < 3/2$, it follows that $\sum_{i=1}^t \log(1+q_i) \le \bigl(1 + \frac{\log 2}{\log\varphi}\bigr)\log(2 H(M)) \le 4\log(1 + H(M))$.
\end{proof}

Note that the signed permutation $S_0$ in Lemma~\ref{lem:runs} is a matrix instruction lifted to at most four inversions and signed slides on words, rather than a literal permutation of the noncommuting words $(r,s)$.

\begin{lemma}\label{lem:fib-height}
Every stable path from $P$ to $Q$ as in Theorem~\ref{thm:orbit} that uses $m \ge 0$ signed right slides (even with multiple births and deaths) satisfies $H(M) \le F_{m+1}$, and equality is attained on entries for every $m \ge 0$.
\end{lemma}

\begin{proof}
Fix either column of $E_P^{-1} \in M_2(\Q)$ as a rational weight functional on $x,y$, assign weight~$0$ to each generator name other than $x,y$, and extend additively to words. Initially the two rows of $P$ carry weights $1$ and $0$ in some order. Maintain a permanent bookkeeping slot for every generator name ever born: when an isolated row $(z \mapsto z)$ is deleted, retain its slot weight as inactive; if the same original name were ever reborn, it could only have been deleted when its row literally equalled that letter, so reactivating its slot restores that exact weight without duplicating a larger combination, while a fresh name enters with weight~$0$. Conjugations and births/deaths leave all slot weights unchanged, inversions only flip signs, and each signed right slide replaces one slot weight by its sum or difference with a distinct slot weight. By induction on the number $j$ of signed right slides, the two largest absolute slot weights (active or inactive) never exceed $(F_{j+1}, F_j)$, starting from $(1,0) = (F_1, F_0)$ at $j = 0$. At the end of the path the active weights on the two surviving rows form the chosen column of $M = E_Q E_P^{-1}$, so $H(M) \le F_{m+1} \le \varphi^m$ (for $m=0$, $H(M) = 1 = F_1$). Alternating positive slides between the two rows attains $F_{m+1}$ for every $m \ge 0$.
\end{proof}

\begin{lemma}[Trace-recurrence power slide]\label{lem:power-slide}
In any group $G$, let $(A,B,C) \in G^3$. For every $k \in \Z$, $(A B^k, B, C)$ is reached from $(A,B,C)$ in at most $O(\log(1+|k|))$ unit-cost moves (using inversions, signed right slides, and conjugations by words in $\langle C \rangle$).
\end{lemma}

\begin{proof}
For $k = 0$ the empty path suffices. Hold $A,B,C$ fixed as names for the initial group elements, and maintain three rows of the form $(A B^a C^b,\allowbreak B^c C^d,\allowbreak B^e C^f)$, starting at $(a,b) = (0,0)$ and $\bigl(\begin{smallmatrix}c & d\\ e & f\end{smallmatrix}\bigr) = I_2$. Given a recipient row $R B^p C^q$ ($R \in \{A,1\}$) and a distinct source row $B^u C^v$, conjugating the source by $C^{-q}$ (for addition) or by $C^{v-q}$ (for subtraction), applying one signed right slide to the recipient, and undoing the conjugation on the source right-multiplies the recipient by
\[
C^{-q}(B^u C^v) C^q = C^{-q} B^u C^{q+v} \ \text{or}\ \bigl(C^{v-q}(B^u C^v) C^{q-v}\bigr)^{-1} = C^{-q} B^{-u} C^{q-v},
\]
producing $R B^{p \pm u} C^{q \pm v}$ while restoring the source row, in at most three unit-cost moves and without any commutativity assumption on $A,B,C$ (note that conjugators may use the ambient element $C$ even while both auxiliary rows differ from $C$).

Applying two positive additions $(2 \leftarrow 2 + 1$, then $1 \leftarrow 1 + 2)$ on the two auxiliary rows left-multiplies their exponent matrix by $T = \bigl(\begin{smallmatrix}2 & 1\\ 1 & 1\end{smallmatrix}\bigr) \in \SL_2(\Z)$, and two reverse subtractions multiply by $T^{-1}$. By Cayley--Hamilton, $T^i + T^{-i} = \ell_i I_2$ for all $i \ge 0$, where $\ell_i = \tr(T^i)$ satisfies $\ell_0 = 2$, $\ell_1 = 3$, and $\ell_{i+1} = 3\ell_i - \ell_{i-1}$. Induction gives $2\ell_i < \ell_{i+1} < 3\ell_i$ for all $i \ge 1$, so greedy division expresses $|k| = r_0 + \sum_{i=1}^m d_i \ell_i$ with $r_0, d_i \in \{0,1,2\}$ and $m = O(\log(1+|k|))$. First apply $r_0$ right slides of $B^{\operatorname{sgn}(k)}$ onto row~$1$. Next sweep the two auxiliaries through $T, T^2, \dots, T^m$, adding $\operatorname{sgn}(k) d_i$ copies of the first auxiliary row onto row~$1$ at level~$i$, and reverse the auxiliary steps back to $I_2$; then repeat the sweep with $T^{-1}$ in place of $T$ and again reverse back to $I_2$. At each level~$i$, the two sweeps add $\operatorname{sgn}(k) d_i$ times the first row of $T^i + T^{-i} = \ell_i I_2$, namely $(\operatorname{sgn}(k) d_i \ell_i,\allowbreak 0)$, to $(a,b)$. Thus all $C$-exponents cancel identically at the end of the second sweep, leaving $(A B^k,\allowbreak B,\allowbreak C)$ in at most $36m + 2 = O(\log(1+|k|))$ moves.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:orbit} and Corollary~\ref{cor:shear}]
The four results from Lemma~\ref{lem:orbit-lift} through Lemma~\ref{lem:fib-height} establish~\eqref{eq:orbit-ord}, the Fibonacci bound $H(M) \le F_{m+1}$ (whence $\log_\varphi H(M) \le m \le d_{\mathrm{s}}(P,Q)$ for a shortest stable path), and the three-value fibre statement. For the upper bound in~\eqref{eq:orbit-stab}, lift the initial signed permutation $S_0$ of Lemma~\ref{lem:runs} in at most four signed unit moves, birth one fresh pair $(z,z)$ at cost~$1$, execute each of the $t$ runs of length $q_i$ via Lemma~\ref{lem:power-slide} with $C = z$ (restoring row~$3$ to $z$ after each run), delete $(z,z)$ at cost~$1$, and apply the at most two conjugations of Lemma~\ref{lem:orbit-lift} to match $Q$. Notice that before deleting $z$, the first two rows agree word-for-word with the uncompressed lift of this run decomposition. This may differ from the shortest lift, but has the same matrix, so the same inner-kernel argument applies. By~\eqref{eq:runs-bound}, the total move count is $O(1 + \sum_{i=1}^t \log(1+q_i)) = O(\log(1+H(M)))$ (and $0$ when $P = Q$; for $P \neq Q$ with $H(M) = 1$, $O(\log 2) = O(1)$ absorbs the additive constant).

For Corollary~\ref{cor:shear}, $(r s^k, s)$ is the evaluation at $P$ of the basis $(a b^k, b)$ of $F(a,b)$, with $M = \bigl(\begin{smallmatrix}1 & k\\ 0 & 1\end{smallmatrix}\bigr)$ and $H(M) = \max(1,|k|)$. Evaluating any matrix path on $(0,1)^T$ gives $h(M(0,1)^T) = h(k,1) = |k|$ (for $k \neq 0$, $|k|-1$ subtractions reach $(1,1)$ of height~$1$, so $h(k,1) = |k|$, while $h(0,1) = 0$), so $D(M) \ge |k|$, and $|k|$ direct signed slides on $P$ attain $d_{\mathrm{o}}(P,(r s^k,s)) \le |k|$, forcing equality. For $k \neq 0$, \eqref{eq:orbit-stab} gives $d_1, d_{\mathrm{s}} = \Theta(\log(1+|k|))$ (since $d_{\mathrm{s}} \ge 1$ whenever $(r s^k,s) \neq (r,s)$). Finally, on the entire Nielsen orbit, $d_{\mathrm{o}}(P,Q) \le H(M) + 6 \le F_{d_{\mathrm{s}}(P,Q)+1} + 6 = \exp(O(d_{\mathrm{s}}(P,Q)))$, while choosing $k = \lfloor e^{c n}\rfloor$ for a sufficiently small constant $c > 0$ gives $d_1(P,(r s^k,s)) \le n$ and $d_{\mathrm{o}}(P,(r s^k,s)) = k = \exp(\Theta(n))$.
\end{proof}

We close Section~\ref{sec:orbit} by recording the effect of charging each conjugating letter individually and the conversion between product-only and unit-cost paths.

\begin{proposition}\label{prop:letter-model}
Suppose a single move may conjugate a row only by a basis generator or its inverse, with inversions, signed right slides, births, and deaths still costing~$1$. For any integers $b_0,\dots,b_d \ge 2$ and $|k| \le \prod_{i=0}^d b_i$, the shear $(A,B) \mapsto (A B^k, B)$ is realized using $d$ temporary pairs (all restored and deleted) in at most $2d + 5\sum_{i=0}^{d-1} 2^i b_i + 2^d b_d$ moves; in particular, this costs $O_d\bigl((1+|k|)^{1/(d+1)}\bigr)$ for fixed $d \ge 0$ and $O\bigl(\sqrt{\log|k|}\,2^{\sqrt{2\log_2|k|}}\bigr)$ for $|k| \ge 2$ with $d$ chosen optimally.
\end{proposition}

\begin{proof}
Birth $d$ fresh pairs $(z_0,z_0),\dots,(z_{d-1},z_{d-1})$ at cost~$d$ (and delete them at the end at cost~$d$). Define a recursive procedure at depth $0 \le i \le d$ that takes an exponent $n$ with $|n| \le \prod_{\nu=i}^d b_\nu$ and transforms $(R, B, z_i,\dots,z_{d-1}) \mapsto (R B^n, B, z_i,\dots,z_{d-1})$ for any word $R$ (possibly containing $z_i$). At depth $i = d$, $|n| \le b_d$ direct signed slides use at most $C_d := b_d$ moves. At depth $i < d$, write $n = b_i m + t$ by division toward zero ($|m| \le \prod_{\nu=i+1}^d b_\nu$, $|t| < b_i$). Call depth $i+1$ on recipient $z_i$ to form $z_i B^m$ (cost $\le C_{i+1}$). Repeat $b_i$ times: conjugate that row by $z_i^{-1}$ ($1$ letter move) and right-multiply $R$ by it ($1$ move); the $j$-th factor appended to $R$ ($1 \le j \le b_i$) is $z_i^{-j}(z_i B^m) z_i^j = z_i^{1-j} B^m z_i^j$, whose telescoping product over $j=1,\dots,b_i$ is $B^{b_i m} z_i^{b_i}$. Undo the $b_i$ letter conjugations on the auxiliary row ($b_i$ moves), call depth $i+1$ with exponent $-m$ to restore $(z_i B^m) B^{-m} = z_i$ (cost $\le C_{i+1}$), remove $z_i^{b_i}$ from $R B^{b_i m} z_i^{b_i}$ by $b_i$ inverse slides of $z_i$, and append $B^t$ by $|t| \le b_i - 1$ signed slides of $B$. Thus $C_i \le 2 C_{i+1} + 5 b_i$, giving $C_0 \le 5\sum_{i=0}^{d-1} 2^i b_i + 2^d b_d$. Equal radices $b_i = \lceil |k|^{1/(d+1)}\rceil$ (for $|k| \ge 2$) give $O_d((1+|k|)^{1/(d+1)})$; taking $b_i = 2^{d+1-i}$ with the least $d \ge 0$ satisfying $(d+1)(d+2)/2 \ge \log_2|k|$ gives $2^i b_i = 2^{d+1}$ for every term and $d \le \sqrt{2\log_2|k|}$, yielding the second bound.
\end{proof}

\begin{lemma}\label{lem:unit-vs-product}
On $n$ fixed rows in $F_n^n$, every path using $m$ signed right slides alongside arbitrary free inversions and word conjugations can be realized in at most $2m + 2n$ unit-cost moves: $d_{\mathrm{o}}(P,Q) \le 2\,\delta(P,Q) + 2n$.
\end{lemma}

\begin{proof}
Track each logical row $U_i$ up to sign and conjugacy by storing a physical row $g_i U_i^{\varepsilon_i} g_i^{-1}$ ($\varepsilon_i \in \{\pm 1\}$); logical inversions and conjugations cost zero physical moves. To execute a logical slide $U_i \mapsto U_i U_j^\eta$ ($\eta \in \{\pm 1\}$, $j \neq i$), conjugate physical row~$j$ once into frame $g_i$ ($1$ move) and apply one signed physical slide onto row~$i$ ($1$ move) to obtain $g_i U_i U_j^\eta g_i^{-1}$ when $\varepsilon_i = +1$, or $g_i U_i^{-1} U_j^{-\eta} g_i^{-1} = (g_i U_i^{-1})\bigl((U_i U_j^\eta)^{-1}\bigr)(g_i U_i^{-1})^{-1}$ when $\varepsilon_i = -1$. After $m$ logical slides ($2m$ physical moves), at most one inversion and one conjugation per row ($2n$ moves) restore the exact endpoint tuple.
\end{proof}

\section{Unbounded ordinary product cost at normal area nine and periodic stabilization}\label{sec:area-cost}

An exponent matrix alone does not detect membership in a Nielsen orbit: for instance, $(y x y^{-1}, x y x^{-1}) \in F(x,y)^2$ has exponent matrix $I_2$ and $d_{\mathrm{o}}((x,y),(y x y^{-1}, x y x^{-1})) = 2$, yet lies outside the Nielsen orbit of $(x,y)$ because a simultaneous conjugator $w$ would satisfy $w \in y\langle x\rangle \cap x\langle y\rangle = \varnothing$. We now prove Theorems~\ref{thm:area-cost} and~\ref{thm:periodic} outside the Nielsen orbit.

Let $F = F(a,b)$, write $\cc{g}{h} = g h g^{-1}$ and $[g,h] = g h g^{-1} h^{-1}$, and fix $P = (r,s) \in F^2$ with $\det E_P \neq 0$ and $\ell = |r| + |s|$. For each integer $m \ge 1$, put $i = F_{m+1} \ge 1$ and $j = -F_m \le -1$, set
\begin{equation}\label{eq:marker-budget}
b_* = 7m + 40 + 2\ell, \qquad N = 3b_* + 1, \qquad e = \lceil \log_2(2N)\rceil,
\end{equation}
and form $2N$ positive marker blocks $B_0,\dots,B_{2N-1} \in F(a,b)$ of equal length $4 + 2e$ by writing each integer $0 \le \nu < 2N$ in $e$ binary digits, replacing digits $0$ and $1$ by $ba$ and $bb$, prefixing $aab$, and appending $b$. Define $c_m = B_0 B_1 \cdots B_{N-1}$ and $t_m = B_N B_{N+1} \cdots B_{2N-1}$, set $x_m = c_m^i$, $y_m = c_m^j$, $A_m = r x_m$, $B_m^* = s y_m$, and $g_m = \cc{t_m}{[B_m^*, A_m]}$, and define
\begin{equation}\label{eq:vm-def}
V_m = (v_{m,1}, v_{m,2}) = \bigl(g_m A_m g_m^{-1} x_m^{-1},\ g_m B_m^* g_m^{-1} y_m^{-1}\bigr) \in F(a,b)^2.
\end{equation}
Clearly $E_{V_m} = E_P$ and $|v_{m,1}| + |v_{m,2}| = O_P(F_{m+1} m \log(m+1))$.

\begin{lemma}\label{lem:sixteen}
For any group $G$, any $r,s,t,w \in G$, and any commuting elements $x,y \in G$, setting $A = rx$, $B = sy$, $g = \cc{t}{[B,A]}$, and $V = (g A g^{-1} x^{-1}, g B g^{-1} y^{-1})$ yields a path in $G^3$ with $16$ signed right slides interspersed with conjugations carrying $(r,s,w)$ to $(v_1,v_2,w)$ (costing at most $35$ unit-cost moves on $G^3$, or $37$ after adjoining a fresh $w=z$ to a free group and counting its birth and death), and $A_{(r,s)}(v_1), A_{(r,s)}(v_2), A_V(r), A_V(s) \le 9$.
\end{lemma}

\begin{proof}
Because $x y = y x$, the commutator $K := [A,B] = [rx,sy]$ factors into four signed conjugates of $r,s$:
\begin{equation}\label{eq:comm-four}
K = r\,(\cc{x}{s})\,(\cc{y}{r^{-1}})\,s^{-1}, \qquad g = t K^{-1} t^{-1} = (\cc{t}{s})(\cc{ty}{r})(\cc{tx}{s^{-1}})(\cc{t}{r^{-1}}).
\end{equation}
Recall that on any current row $R$, appending a conjugate $\cc{h}{S^{\pm 1}}$ of another row $S$ costs one signed right slide (temporarily conjugating $S$ by $h$), and prepending $h_0 = \cc{h}{S^{\pm 1}}$ costs one signed right slide via $R \mapsto \cc{h_0}{R} \cdot h_0 = h_0 R$ (or $R \cdot \cc{R^{-1}}{h_0}$). Starting from $(r,s,w)$:
\begin{enumerate}
\item Append the four factors of $g$ in~\eqref{eq:comm-four} to row~$3$ to turn $w$ into $\sigma := w g$ ($4$ slides).
\item On row~$1$, append $\cc{x}{\sigma^{-1}}$ ($r \mapsto A \sigma^{-1} x^{-1}$) and prepend $\sigma$ to obtain $r_1 := \sigma A \sigma^{-1} x^{-1}$ ($2$ slides); on row~$2$, append $\cc{y}{\sigma^{-1}}$ and prepend $\sigma$ to obtain $s_1 := \sigma B \sigma^{-1} y^{-1}$ ($2$ slides).
\item Observe that $r_1 x = \sigma A \sigma^{-1}$ and $s_1 y = \sigma B \sigma^{-1}$, so applying~\eqref{eq:comm-four} to $(r_1,s_1)$ gives $r_1 (\cc{x}{s_1})(\cc{y}{r_1^{-1}}) s_1^{-1} = \allowbreak [r_1 x, s_1 y] = \sigma K \sigma^{-1}$. Hence $g^{-1} = t K t^{-1} = \allowbreak \cc{t\sigma^{-1}}{(\sigma K \sigma^{-1})}$ is a product of four conjugates of $r_1^{\pm 1}, s_1^{\pm 1}$; appending them to row~$3$ restores $\sigma g^{-1} = w$ ($4$ slides).
\item Using the restored row~$3$, prepend $w^{-1}$ and append $\cc{x}{w}$ to row~$1$ to obtain $w^{-1}(\sigma A \sigma^{-1} x^{-1}) x w x^{-1} = \allowbreak g A g^{-1} x^{-1} = v_1$ ($2$ slides), and prepend $w^{-1}$ and append $\cc{y}{w}$ to row~$2$ to obtain $v_2$ ($2$ slides).
\end{enumerate}
This totals $4 + 4 + 4 + 4 = 16$ signed right slides. In the unit-cost metric, every step above appends a conjugated signed source row (since $h_0 R = \cc{h_0}{(R h_0)}$, prepending $h_0$ to $R$ is conjugate to appending $h_0$), so maintaining each row as $\cc{f_i}{R_i}$ without inversions uses one source conjugation and one signed slide per product ($32$ moves) plus at most three final conjugations ($35$ moves, or $37$ with birth and death). For normal area, $v_1 = g r (\cc{x}{g^{-1}})$ uses $4 + 1 + 4 = 9$ conjugates of $r^{\pm 1}, s^{\pm 1}$. The formula for $v_2$ uses $s,y$ in place of $r,x$. Conversely, $v_1 x = g A g^{-1}$ and $v_2 y = g B g^{-1}$ give $g K g^{-1} = v_1(\cc{x}{v_2})(\cc{y}{v_1^{-1}}) v_2^{-1}$ in four conjugates of $V^{\pm 1}$, hence $g^{-1} = \cc{t g^{-1}}{(g K g^{-1})}$ in four, and $r = g^{-1} v_1 (\cc{x}{g})$, $s = g^{-1} v_2 (\cc{y}{g})$ in $4 + 1 + 4 = 9$.
\end{proof}

\begin{lemma}\label{lem:ord-upper}
For $x = c^i$, $y = c^j$ with $(i,j) = (F_{m+1}, -F_m)$ ($m \ge 1$), $\delta(P, V_m) \le 2m + 4$.
\end{lemma}

\begin{proof}
For any $H \in G$, $(U,W) \in G^2$, and $(p,q) \in \Z^2$, consider the pair $(H U H^{-1} c^{-p},\, H W H^{-1} c^{-q})$, which equals $(r,s)$ at $H = 1$, $(U,W) = (A_m, B_m^*)$, $(p,q) = (i,j)$ and equals $V_m$ at $H = g_m$, $(U,W) = (A_m, B_m^*)$, $(p,q) = (i,j)$. Appending the second row conjugated by $c^p$ replaces $(U,p)$ by $(U W, p+q)$ ($1$ slide), while appending the inverse of the second row conjugated by $c^{p-q}$ replaces $(U,p)$ by $(U W^{-1}, p-q)$ ($1$ slide), and symmetrically for the second row; note that $[U,W]$ is invariant as a group element throughout. Starting from $H = 1$ and $(|i|,|j|) = (F_{m+1}, F_m)$, $m$ Euclidean magnitude-subtraction steps reduce one exponent to~$0$, say $q' = 0$ (if $p' = 0$, use $[W',U']=(\cc{W'}{U'})(U')^{-1}$ and exchange the row roles below), leaving $(U' c^{-p'}, W')$ with $[U',W'] = [A_m,B_m^*]$. Now $g_m = t_m [W',U'] t_m^{-1} = (\cc{t_m}{W'})(\cc{t_m U'}{(W')^{-1}})$ is a product of two signed conjugates of $W'$; prepending $g_m$ and appending $\cc{c^{p'}}{g_m^{-1}}$ to row~$1$ ($2 + 2 = 4$ slides) and conjugating row~$2$ by $g_m$ ($0$ slides) yields $(g_m U' g_m^{-1} c^{-p'},\, g_m W' g_m^{-1})$. Reversing the $m$ Euclidean steps with $H = g_m$ reaches $V_m$ in $m + 4 + m = 2m + 4$ slides.
\end{proof}

To prove the matching lower bounds $\delta_{\Aut}(P, V_m) \ge 2m + 4$ and $A \ge 9$, set $D = \Z[Q^{\pm 1}]$ with coefficient $\ell^1$-norm $\|{\cdot}\|_1$, put $S = T^{-1}$, $R = D[S^{\pm 1}]$, and $\epsilon = \mathrm{diag}(1,S)$. On $M_2(R)$, consider the enlarged move system where row sign changes, row swaps, and multiplying individual rows by monomials $Q^{\pm 1}, S^{\pm 1}$ cost~$0$, while each signed unit row addition $R_a \leftarrow R_a \pm R_b$ ($a \neq b$) costs~$1$ (in a group path, conjugation multiplies a row by a monomial in $Q^{\pm 1}, T^{\pm 1}$, which is absorbed into the free monomial row scalings before and after a signed slide).

\begin{lemma}\label{lem:laurent-majorant}
Every matrix $N_* \in \GL_2(R)$ reached from $I_2$ using $k \ge 0$ signed unit row additions ($R_a \leftarrow R_a \pm R_b$, $a \neq b$) together with free row signs, row swaps, and row scalings by $Q^{\pm 1}, S^{\pm 1}$ admits a factorization
\begin{equation}\label{eq:laurent-fact}
N_* = S^h u_0 \epsilon u_1 \cdots \epsilon u_l
\end{equation}
with $h \in \Z$, $l \ge 0$, $u_\nu \in \GL_2(D[S])$, $(u_\nu(0))_{11} \neq 0$ for all $0 < \nu < l$, $(u_0 \epsilon u_1 \cdots \epsilon u_l)\big|_{S=0} \neq 0$, and nonnegative integers $k_0 + \dots + k_l = k$ such that the entrywise $\ell^1$-norms of each $u_\nu$ are bounded above by a product of $2 \times 2$ permutation matrices and $k_\nu$ positive elementary additions $I_2 + E_{ab}$ ($a \neq b$). In particular, $\|(u_\nu)_{ab}\|_1 \le F_{k_\nu + 1}$ for all $a,b \in \{1,2\}$.
\end{lemma}

\begin{proof}
Induct on the operation sequence by left-multiplying~\eqref{eq:laurent-fact}, starting at $h = l = 0$, $u_0 = I_2$, $k_0 = 0$. Left multiplication by row signs or $\mathrm{diag}(Q^{\pm 1},1)$, $\mathrm{diag}(1,Q^{\pm 1})$ preserves $u_0 \in \GL_2(D[S])$ and its entrywise $\ell^1$-norms; row swaps and signed unit additions left-multiply $u_0$ while majorizing norms by a swap or positive unit addition (increasing $k_0$ by~$1$ in the latter case). Since $\mathrm{diag}(S,1) = J \epsilon J$ and $\epsilon^{-1} = S^{-1} J \epsilon J$ for the swap $J = \bigl(\begin{smallmatrix}0 & 1\\ 1 & 0\end{smallmatrix}\bigr)$, all $S^{\pm 1}$ row scalings reduce to scalar shifts $h \mapsto h \pm 1$, free swaps, and prepending $\epsilon$. When prepending $\epsilon$: if $l = 0$ or $(u_0(0))_{11} \neq 0$, insert a new leading factor $I_2$ of budget~$0$ (incrementing $l$ by~$1$); if $l \ge 1$ and $(u_0(0))_{11} = 0$, then $(u_0)_{11} = S a$ for some $a \in D[S]$, so writing $u_0 = \bigl(\begin{smallmatrix}S a & b\\ c & d\end{smallmatrix}\bigr)$ gives $\epsilon u_0 \epsilon = S \bigl(\begin{smallmatrix}a & b\\ c & S d\end{smallmatrix}\bigr) =: S u_0'$ with $\det u_0' = \det u_0 \in D^\times$ and identical entrywise $\ell^1$-norms, allowing us to replace $\epsilon u_0 \epsilon u_1$ by $S (u_0' u_1)$ (shifting $h \mapsto h + 1$, decreasing $l$ by one, multiplying the nonnegative norm majorants by submultiplicativity of $\|{\cdot}\|_1$, and adding the budgets $k_0 + k_1$). At $S = 0$, $\epsilon(0) = E_{11}$, so $(u_0 \epsilon \cdots \epsilon u_l)(0)$ equals $u_0(0) \neq 0$ when $l = 0$, and equals $(u_0(0) e_1)\bigl(\prod_{\nu=1}^{l-1}(u_\nu(0))_{11}\bigr)(e_1^T u_l(0)) \neq 0$ when $l \ge 1$ because $u_0(0), u_l(0) \in \GL_2(D)$ have nonzero first column and first row and $D$ is an integral domain. The entry bound $F_{k_\nu + 1}$ follows by induction on $k_\nu$.
\end{proof}

Work now in $\Phi_* = F(a,b,c,t)$ with independent free letters $c,t$, let $\rho \colon \Phi_* \to \langle Q, T \mid Q T = T Q\rangle$ send $a,b \mapsto 1$, $c \mapsto Q$, $t \mapsto T$, and let $J(u) \in R^2$ record the $\rho$-evaluated left Fox derivatives of $u \in \Phi_*$ with respect to $(a,b)$ (so $J(u_1 u_2) = J(u_1) + \rho(u_1) J(u_2)$). On $\ker\rho$, $J$ is a homomorphism satisfying $J(\cc{h}{u}) = \rho(h) J(u)$. For the lifted pair $\widehat{V}_m \in \Phi_*^2$ defined by~\eqref{eq:vm-def} with $c_m, t_m$ replaced by $c, t$, put $X = Q^i$, $Y = Q^j$, $v = (1-X, 1-Y)^T$, and $w = (1-Y, X-1)$ ($w v = 0$). Direct differentiation gives $J([A,B]) = w E_P$, $J(g) = -T w E_P$, and
\begin{equation}\label{eq:fox-m}
J(\widehat{V}_m) = M E_P, \qquad M = I_2 - T v w, \qquad M^{-1} = I_2 + T v w, \qquad \det M = 1.
\end{equation}
Let us compute the $\ell^1$-norms of the entries of $M$ and $M^{-1}$ for $i = F_{m+1} \ge 1$ and $j = -F_m \le -1$. On the diagonal, $1 \mp T(1 - Q^i - Q^j + Q^{i+j})$ separates $1$ from $T^1$; for $m \ge 2$ the exponents $j < 0 < i+j = F_{m-1} < i$ are distinct (norm $1 + 4 = 5$), while for $m = 1$ ($i=1, j=-1$) we have $1 \mp T(2 - Q - Q^{-1})$, again of norm $1 + (2+1+1) = 5$. Off the diagonal, $\pm T(1 - 2Q^i + Q^{2i})$ and $\mp T(1 - 2Q^j + Q^{2j})$ each have three distinct exponents and norm $1 + 2 + 1 = 4$. Thus every row of $M$ and of $M^{-1}$ has $\ell^1$-norm $5 + 4 = 9$. If $\widehat{v}_{m,\alpha}$ were a product of $k$ signed conjugates of $(r,s)$, cancelling $E_P \in M_2(\Z)$ ($\det E_P \neq 0$) on the right over $\mathrm{Frac}(R)$ would express row~$\alpha$ of $M$ as a sum of $k$ signed monomials, forcing $k \ge 9$, and symmetrically $A_{\widehat{V}_m}(r), A_{\widehat{V}_m}(s) \ge 9$.

\begin{lemma}\label{lem:laurent-lower}
For every $C \in \GL_2(\Z)$ and $m \ge 1$, reaching $M C$ from $I_2$ under the operations of Lemma~\ref{lem:laurent-majorant} requires at least $k \ge 2m + 4$ signed unit row additions.
\end{lemma}

\begin{proof}
Suppose $N_* = M C = C - S^{-1} v w C$ has a factorization~\eqref{eq:laurent-fact} of cost $k$. Since $v w C \neq 0$ and $(u_0 \epsilon \cdots \epsilon u_l)(0) \neq 0$, comparing minimum $S$-degrees gives $h = -1$. Taking determinants over $D[S^{\pm 1}]$ gives $\pm 1 = \det(M C) = u_* S^{2h + l}$ with $u_* \in D^\times$ (since $\det u_\nu \in (D[S])^\times = D^\times$), whence $2h + l = 0$ and $l = 2$. Setting $S = 0$ in $S M C = u_0 \epsilon u_1 \epsilon u_2$ yields
\[
-v w C = p\,d_0\,q,
\]
where $p = u_0(0) e_1 \in D^2$, $d_0 = (u_1(0))_{11} \in D$, and $q = e_1^T u_2(0) \in D^{1 \times 2}$.
Because $u_0(0), u_2(0) \in \GL_2(D)$, both $p$ and $q$ are unimodular over the unique factorization domain $D = \Z[Q^{\pm 1}]$. Put $\phi_n = (1 - Q^n)/(1 - Q) \in D$, so $v = (1-Q)(\phi_i, \phi_j)^T$ and $w = (1-Q)(\phi_j, -\phi_i)$. Using $\phi_{a+b} = \phi_a + Q^a \phi_b$, $\phi_{-a} = -Q^{-a}\phi_a$, and $\gcd(i,j) = \allowbreak \gcd(F_{m+1}, -F_m) = 1$, Euclidean reduction shows that $(\phi_i,\phi_j)$ generates the unit ideal of $D$, so $\tilde{v} = (\phi_i,\phi_j)^T$ and $\tilde{w} C = \allowbreak (\phi_j,-\phi_i) C$ are also unimodular over $D$. Comparing rank-one factorizations over $\mathrm{Frac}(D)$ and clearing coprime denominators in the UFD $D$ shows $p = \eta_1 \tilde{v}$, $q = \eta_2 \tilde{w} C$, and $d_0 = -\eta_1^{-1}\eta_2^{-1}(1 - Q)^2$ for units $\eta_1,\eta_2 \in D^\times = \allowbreak \{\pm Q^n : n \in \Z\}$.

Now compare $\ell^1$-norms via Lemma~\ref{lem:laurent-majorant}. First, $F_{k_1+1} \ge \|d_0\|_1 = \allowbreak \|1 - 2Q + Q^2\|_1 = 4$, forcing $k_1 \ge 4$ (as $F_4 = 3 < 4 \le 5 = F_5$). Second, $\|p_1\|_1 = \|\phi_i\|_1 = F_{m+1}$ and $\|p_2\|_1 = \|\phi_j\|_1 = F_m$; for $m \ge 2$ this gives $F_{k_0+1} \ge F_{m+1}$, so $k_0 \ge m$, while for $m = 1$ both entries of $p$ are nonzero, which is impossible for a permutation matrix ($k_0 = 0$), so $k_0 \ge 1 = m$. Third, because $i > 0$ and $j < 0$, $\phi_i = \sum_{\alpha=0}^{i-1} Q^\alpha$ and $\phi_j = -\sum_{\beta=j}^{-1} Q^\beta$ have \emph{disjoint supports} in $\Z$. Consequently, for $C = (c_{\alpha\beta}) \in \GL_2(\Z)$ and each column $\beta \in \{1,2\}$,
\[
\|q_\beta\|_1 = \|c_{1\beta}\phi_j - c_{2\beta}\phi_i\|_1 = |c_{1\beta}|\,F_m + |c_{2\beta}|\,F_{m+1}.
\]
Since $C \in \GL_2(\Z)$, its second row $(c_{21},c_{22})$ is nonzero, so $\|q_\beta\|_1 \ge F_{m+1}$ for some $\beta$, forcing $k_2 \ge m$ for $m \ge 2$; at $m = 1$, every column of $C$ is nonzero, so $\|q_1\|_1, \|q_2\|_1 \ge 1$ are both nonzero, again ruling out $k_2 = 0$ and forcing $k_2 \ge 1 = m$. Thus $k = k_0 + k_1 + k_2 \ge m + 4 + m = 2m + 4$.
\end{proof}

We next transfer finite systems of free-group multiplications from $F(a,b)$ back to $\Phi_* = F(a,b,c,t)$ (compare Merzlyakov's formal-solution method~\cite[Section~4.4]{KM2005}) and characterize rank-two bases by their commutator.

\begin{lemma}\label{lem:marker-lift}
Let $c_m, t_m \in F(a,b)$ be constructed with $N = 3b_* + 1$ as in~\eqref{eq:marker-budget}, and let $H_0 = F(a,b) * F_*$ where $F_*$ is free on any auxiliary alphabet. For every list of at most $b_*$ group multiplications $U_\nu W_\nu = Z_\nu$ in $H_0$, there exists a map $\Psi \colon H_0 \to H_0 * F(c,t)$ that fixes $a,b$ and $F_*$ pointwise, satisfies $\Psi(u^{-1}) = \Psi(u)^{-1}$ for all $u \in H_0$ and $\Psi(U_\nu)\Psi(W_\nu) = \Psi(Z_\nu)$ for every listed product, and sends $\Psi(c_m) = c$ and $\Psi(t_m) = t$.
\end{lemma}

\begin{proof}
The $2N$ blocks $B_0,\dots,B_{2N-1} \in F(a,b)$ are positive words of equal length containing $aa$ solely as their initial two-letter prefix and ending in~$b$. Hence no two occurrences of blocks or inverse blocks in a freely reduced word of $H_0$ can overlap nontrivially. For each of the $\le b_*$ products, write its freely reduced factors after middle cancellation as $p_\nu r_\nu$, $r_\nu^{-1} q_\nu$, and $p_\nu q_\nu$. Each of the three join points can lie strictly inside at most one occurrence of a block $B_\alpha^{\pm 1}$, so across all $\le b_*$ triangles at most $3b_* < N$ distinct indices in $\{0,\dots,N-1\}$ and at most $3b_* < N$ in $\{N,\dots,2N-1\}$ are ever cut internally. Choose uncut blocks $B_{\alpha_1}$ ($0 \le \alpha_1 < N$) and $B_{\alpha_2}$ ($N \le \alpha_2 < 2N$). Replacing every occurrence of $B_{\alpha_1}^{\pm 1}$ and $B_{\alpha_2}^{\pm 1}$ in reduced words of $H_0$ by fresh letters $C^{\pm 1}$ and $(T')^{\pm 1}$ preserves inverses and all three join segments of every listed product, and transforms $c_m \mapsto u_1 C v_1$ and $t_m \mapsto u_2 T' v_2$ with flanks $u_1,v_1,u_2,v_2 \in F(a,b)$ (as each $B_\alpha$ occurs once in $c_m, t_m$). Composing with the homomorphism $H_0 * F(C,T') \to H_0 * F(c,t)$ fixing $H_0$ and sending $C \mapsto u_1^{-1} c v_1^{-1}$, $T' \mapsto u_2^{-1} t v_2^{-1}$ yields $\Psi$.
\end{proof}

\begin{lemma}\label{lem:comm-basis}
Let $U, W$ belong to a free group $F(a,b) * F_*$. If $[U,W] = h [a,b]^{\pm 1} h^{-1}$ for some $h \in F(a,b) * F_*$, then $(h^{-1} U h,\, h^{-1} W h)$ generates $F(a,b)$ (and hence forms a free basis of $F(a,b)$).
\end{lemma}

\begin{proof}
Replacing $(U,W)$ by $(h^{-1} U h, h^{-1} W h)$ (and swapping $U,W$ if the exponent is $-1$), we have $[a,b] = a b a^{-1} b^{-1} \in K := \langle U, W\rangle \le F(a,b) * F_*$. In the Stallings based coset graph of $K$, the word $a b a^{-1} b^{-1}$ traces a closed loop at the basepoint~$K$, while its signed $1$-chain of traversed edges is zero because $[a,b] \in [K,K]$ has trivial image in $K^{\mathrm{ab}}$. Consequently, the positive $a$-edge and positive $b$-edge traversed along $a b a^{-1} b^{-1}$ must each be traversed in reverse by the sole $a^{-1}$-step and $b^{-1}$-step of the loop. Matching the two $b$-traversals forces the initial $a$-step to return to the basepoint~$K$, and matching the two $a$-traversals then forces the $b$-step to be a loop at~$K$ as well. Thus $a,b \in K$, so $F(a,b) \le K$; since $\mathrm{rk}(K) \le 2$ and a spanning tree of the finite core graph of $K$ already omits the two distinct loops $a$ and $b$ at~$K$, no further edges exist and $K = F(a,b)$. The surjection from $F_2$ onto this group is injective. Indeed a nonempty reduced word acts nontrivially on a finite set by following its path on distinct vertices, completing the partial bijections for each letter to permutations. For any such finite image group, precomposition by a surjective endomorphism permutes the finite set of homomorphisms into it, so the kernel of the endomorphism is invisible in all these finite quotients and is trivial. This proves that $(h^{-1} U h, h^{-1} W h)$ is a basis.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:area-cost}]
By Lemmas~\ref{lem:sixteen} and~\ref{lem:ord-upper}, we have $\delta_1(P, V_m) \le 16$, $d_1(P, V_m) \le 37$, and $\delta_{\Aut}(P, V_m) \le \allowbreak \delta(P, V_m) \le 2m+4$, while all four relative normal areas are at most~$9$.

Suppose for contradiction that $\delta_{\Aut}(P, V_m) = k \le 2m + 3$. Since ambient automorphisms $\alpha \in \Aut(F(a,b))$ commute with inversions, slides, and conjugations (by transporting conjugators), move all free automorphisms to the start of the path; then ordinary moves of product cost $k \le 2m+3$ carry $(\alpha(r),\alpha(s))$ to $V_m$ for some $\alpha \in \Aut(F(a,b))$. Put $(U,W) = (\alpha(a),\alpha(b))$; by Nielsen's theorem, $[U,W] = h [a,b]^{\pm 1} h^{-1}$ for some $h \in F(a,b)$. Store each live row up to sign and conjugacy: each of the $k$ signed right slides is recorded as $R_{\mathrm{st}} \leftarrow R_{\mathrm{st}} (u S_{\mathrm{st}}^{\pm 1} u^{-1})$ using $3$ group multiplications (when the logical recipient is inverted in its frame, $(R_{\mathrm{st}}^{-1} \cdot u S_{\mathrm{st}}^{\pm 1} u^{-1})^{-1}$ is cyclically conjugate to $R_{\mathrm{st}} \cdot u S_{\mathrm{st}}^{\mp 1} u^{-1}$), and $2$ multiplications per row at the end restore $v_{m,1}, v_{m,2}$, for $3k + 4$ products. Add at most $8$ products to record $[U,W] = h [a,b]^{\pm 1} h^{-1}$, at most $2\ell$ products to build $(r,s)$ from $(a,b)$ and $(\alpha(r),\alpha(s))$ from $(U,W)$, at most $m - 1$ additions $c_m^{F_{\nu+1}} = c_m^{F_\nu} c_m^{F_{\nu-1}}$ to form $x_m, y_m$ from $c_m$, and $13$ products to assemble $A_m, B_m^*, [B_m^*, A_m], g_m, v_{m,1}, v_{m,2}$. Since $3(2m+3) + 4 + 8 + 2\ell + (m-1) + 13 = 7m + 33 + 2\ell \le b_*$, Lemma~\ref{lem:marker-lift} lifts the entire table to $\Phi_* = F(a,b,c,t)$.

In $\Phi_*$, the lifted basis $(\Psi(U),\Psi(W))$ still satisfies $[\Psi(U),\Psi(W)] = \Psi(h)[a,b]^{\pm 1}\Psi(h)^{-1}$, so Lemma~\ref{lem:comm-basis} gives $(\Psi(U),\Psi(W)) = (\cc{\Psi(h)}{a'}, \cc{\Psi(h)}{b'})$ for a basis $(a',b')$ of $F(a,b)$ with exponent matrix $B \in \GL_2(\Z)$. Hence $\Psi(\alpha(r),\alpha(s)) \in (\ker\rho)^2$ has evaluated Fox matrix $\lambda E_P B$ where $\lambda = \rho(\Psi(h))$ is a monomial in $Q^{\pm 1}, T^{\pm 1}$. The $k$ lifted signed slides produce a matrix $D_*$ reached from $I_2$ at cost $k$ under Lemma~\ref{lem:laurent-majorant} such that $D_* (\lambda E_P B) = J(\widehat{V}_m) = M E_P$. Setting $Q = T = 1$ in $\lambda D_* = M (E_P B^{-1} E_P^{-1})$ shows that $C := E_P B^{-1} E_P^{-1}$ lies in $\GL_2(\Z)$ (as $\lambda(1,1) = 1$ and $D_*(1,1), M(1,1) \in \GL_2(\Z)$). Because scalar multiplication by the monomial $\lambda$ is free in Lemma~\ref{lem:laurent-majorant}, $M C = \lambda D_*$ is reached from $I_2$ at cost $k \le 2m + 3$, contradicting Lemma~\ref{lem:laurent-lower}. Similarly, any area expression for $v_{m,1}, v_{m,2}$ over $P$ or for $r,s$ over $V_m$ of length $\le 8$ uses at most $24 + \ell + (m-1) + 13 \le b_*$ products and lifts via Lemma~\ref{lem:marker-lift} to $\Phi_*$, contradicting the area lower bound~$9$ established after~\eqref{eq:fox-m}.
\end{proof}

Before proving Theorem~\ref{thm:periodic}, we note how the same rank-one Laurent mechanism separates infinitely many fixed-marking classes in $F_3$ when the quotient group is nontrivial (compare~\cite[Theorem~1.6]{MMS2002}, \cite[Theorems~1 and~5]{Barmak2018}, \cite[Example~3.4]{Fernandez2024}, and~\cite[Theorem~1]{BM1982}, \cite[p.~5 and Theorem~A]{IS2026}).

\begin{proposition}\label{prop:nontrivial-quotient}
In $F(x,y,z)$, set $W(Z) = (x^{-2} Z^2,\, y x^{-1} y^{-1} Z x Z^{-1})$ and $k = x^{-2} y x^2 y^{-1}$. The pairs $W\bigl(z\,\cc{x^p y^n}{k}\bigr)$ ($p,n \in \Z$, $n \neq 0$) and $W(z)$ all share the same normal closure in $F(x,y,z)$, are ambient automorphic images of $W(z)$, and are joined to $W(z)$ by $16$ signed right slides and free conjugations once any third row is adjoined, yet are pairwise ordinarily inequivalent in $F(x,y,z)^2$.
\end{proposition}

\begin{proof}
Put $D_y = y x^{-1} y^{-1}$; over any $W(Z)$, replacing both copies of $D_y^{-1}$ in $k = x^{-2} D_y^{-2}$ by $Z x Z^{-1}$ ($2$ conjugates of row~$2$) produces $x^{-2} Z x^2 Z^{-1}$, replacing the inner $x^2$ by $Z^2$ ($1$ conjugate of row~$1$) leaves $x^{-2} Z^2$, and one final factor of row~$1^{-1}$ reduces this to~$1$, expressing $k$ (and hence $h := \cc{x^p y^n}{k}$) as a product of $4$ conjugates of signed rows of $W(Z)$ for \emph{every} $Z$. With any third row $w_3$, appending $h$ to $w_3$ ($4$ slides to form $\sigma = w_3 h$), replacing each of the four occurrences of $Z^{\pm 1}$ in $W(Z)$ by $(Z\sigma)^{\pm 1}$ ($4$ slides), cancelling $h$ from $\sigma$ over $W(Z\sigma)$ ($4$ slides), and removing $w_3$ from the four occurrences of $Z w_3 h$ using $w_3$ ($4$ slides) carries $(W(Z), w_3)$ to $(W(Z h), w_3)$ in $16$ slides (taking $w_3 = 1$ proves equality of normal closures in $F(x,y,z)$, with quotient mapping onto $\langle y\rangle \cong \Z$ by setting $x=z=1$). Each map $z \mapsto z\,\cc{x^p y^n}{k}$ is in $\Aut(F(x,y,z))$.

For fixed-marking inequivalence, map $\rho \colon F(x,y,z) \to \langle Q,T \mid QT = TQ\rangle$ by $x,z \mapsto Q$, $y \mapsto T$, and let $\partial \colon F(x,y,z) \to (\Z[Q^{\pm 1},T^{\pm 1}])^3$ be the $\rho$-evaluated left Fox derivative. Both rows of $W(z)$ lie in $\ker\rho$ with Jacobian
\[
D_0 = \begin{pmatrix}-Q^{-1}-Q^{-2} & 0 & Q^{-1}+Q^{-2}\\ 1-TQ^{-1} & 1-Q^{-1} & Q^{-1}-1\end{pmatrix},
\]
which has $\mathrm{rk}(D_0) = 2$ (its last two columns have determinant $-(1-Q^{-1})(Q^{-1}+Q^{-2}) \neq 0$). Set $v = (1+Q^{-1}, 1-Q)^T$ and $\mu = (1-Q, -1-Q^{-1})$, so $\mu v = 0$ and $\partial k = \bigl((T-1)(Q^{-1}+Q^{-2}),\allowbreak Q^{-2}-1,\allowbreak 0\bigr) = \mu D_0$. Substituting $Z = z\,\cc{x^p y^n}{k}$ shifts $\partial_z$ to $e_3 + Q^{p+1} T^n \partial k$, giving $\partial W(z\,\cc{x^p y^n}{k}) = \allowbreak (I_2 + f v \mu) D_0$ with $f = Q^p T^n$ (and $f = 0$ for $W(z)$). Because $D_0$ has rank~$2$ over the fraction field and $(I_2 + f v\mu)^{-1} = I_2 - f v\mu$, any ordinary path in $F(x,y,z)^2$ between parameters $f \neq f'$ would reach $I_2 + (f'-f) v \mu$ from $I_2$ under Lemma~\ref{lem:laurent-majorant} (choosing $S = T$ or $T^{-1}$ so that $f'-f$ has a negative $S$-exponent). As in Lemma~\ref{lem:laurent-lower}, the leading negative-$S$ term would force the column line of $v = (1+Q^{-1}, 1-Q)^T$ to contain a unimodular vector over $\Z[Q^{\pm 1}]$; since $\gcd(1+Q^{-1}, 1-Q) = 1$ in the UFD $\Z[Q^{\pm 1}]$ and both entries vanish modulo~$2$ at $Q = 1$, $(1+Q^{-1}, 1-Q)$ is a proper ideal of $\Z[Q^{\pm 1}]$, a contradiction.
\end{proof}

We now establish Theorem~\ref{thm:periodic}. Compare Byron and Sklinos~\cite[Corollary~6.27, preprint p.~42]{BS2019} on definable subsets of cyclic centralizers and Touikan~\cite[Theorem~1.1, preprint p.~1]{Touikan2014} on Bulitko's periodicity lemma; here a free factor $\langle c\rangle$ produces explicit homogeneous addition lattices with $2^b$-bounded minors.

\begin{lemma}\label{lem:syllable-table}
Let $H$ be a free group and $c$ a fresh generator. For any odd map $f \colon \Z \to \Z$ ($f(-u) = -f(u)$), define $\Phi_f \colon H * \langle c\rangle \to H * \langle c\rangle$ by replacing each $c$-syllable $c^u$ ($u \neq 0$) in the free-product normal form of an element by $c^{f(u)}$ and multiplying in $H * \langle c\rangle$. Then $\Phi_f(U^{-1}) = \Phi_f(U)^{-1}$ for all $U$ and $\Phi_f|_H = \mathrm{id}_H$. Moreover, given any list of $b$ products $U_\nu W_\nu = Z_\nu$ in $H * \langle c\rangle$, there is a system of at most $b$ equations in the variables $z_n = f(n)$ ($n \ge 1$) of the form
\begin{equation}\label{eq:hom-add}
z_{p+q} = z_p + z_q \qquad (p, q \ge 1)
\end{equation}
such that $\Phi_f(U_\nu)\Phi_f(W_\nu) = \Phi_f(Z_\nu)$ holds for every solution $f$ and every $1 \le \nu \le b$.
\end{lemma}

\begin{proof}
Oddness of $f$ implies $\Phi_f(U^{-1}) = \Phi_f(U)^{-1}$ directly on normal forms. In a single product $U W = Z$, write $U = U_0 S$ and $W = S^{-1} W_0$ as syllable concatenations without boundary merges, where $S$ is the maximal common cancelled sequence of whole syllables. Then $\Phi_f(U) = \Phi_f(U_0)\Phi_f(S)$ and $\Phi_f(W) = \Phi_f(S)^{-1}\Phi_f(W_0)$, so $\Phi_f(U)\Phi_f(W) = \Phi_f(U_0)\Phi_f(W_0)$. At the join of $U_0$ and $W_0$, at most one syllable merge occurs: if no merge or an $H$-merge ($h_1 h_2 \in H \setminus \{1\}$) occurs, $\Phi_f(U_0 W_0) = \Phi_f(U_0)\Phi_f(W_0)$ unconditionally because $\Phi_f|_H = \mathrm{id}_H$; if a $c$-merge $c^u c^w = c^{u+w}$ ($u,w,u+w \neq 0$) occurs, equality holds as soon as $f(u+w) = f(u) + f(w)$, which by oddness of $f$ and $\max(|u|,|w|,|u+w|) = \text{sum of the other two}$ is a single equation~\eqref{eq:hom-add}.
\end{proof}

\begin{lemma}\label{lem:minor-lattice}
Fix a system of $b \ge 0$ equations of the form~\eqref{eq:hom-add} and a pair $(i,j) \in \Z^2$. The set $\Lambda = \{(f(i),f(j)) : f \text{ odd solving the system}\}$ is a subgroup of $\Z^2$ containing $(i,j)$. If $\mathrm{rk}(\Lambda) = 2$, then $d\Z^2 \subseteq \Lambda$ for some integer $1 \le d \le 2^b$; if $\mathrm{rk}(\Lambda) \le 1$, then every primitive vector of $\Lambda$ has $\ell^\infty$-norm at most $2^b$.
\end{lemma}

\begin{proof}
Restrict to the finite set of positive indices appearing in the $b$ equations together with the nonzero members of $|i|,|j|$ (a zero projected coordinate is fixed at $f(0)=0$) (extending $f$ by $0$ elsewhere; $f(u) = u$ shows $(i,j) \in \Lambda$). Each equation $z_{p+q} - z_p - z_q = 0$ has row vector $(e_{p+q} - e_p) - e_q$ (noting $e_{2p} - 2e_p = (e_{2p}-e_p) - e_p$ when $p = q$). Expanding any $r \times r$ minor ($0 \le r \le b$) of the coefficient matrix by multilinearity across these $r$ differences yields $2^r$ determinants in which each row has at most one $+1$ and at most one $-1$; every such matrix has determinant in $\{-1,0,1\}$ (expand along a row with $\le 1$ nonzero entry, or note that $(1,\dots,1)^T$ lies in its kernel when every row has both $+1$ and $-1$), so every $r \times r$ minor has absolute value at most $2^r \le 2^b$.

Select a maximal linearly independent subset of $r \le b$ equations. If $\mathrm{rk}(\Lambda) = 2$, then $|i| \neq |j|$ are both positive and no nonzero combination of the equations is supported solely on $\{z_{|i|}, z_{|j|}\}$, so we may choose an $r \times r$ nonsingular pivot submatrix of absolute determinant $1 \le d \le 2^r \le 2^b$ in the remaining columns; setting $(z_{|i|}, z_{|j|})$ to arbitrary multiples of $d$ and all other non-pivot variables to~$0$ solves for integral pivot values by Cramer's rule, giving $d\Z^2 \subseteq \Lambda$. If $\mathrm{rk}(\Lambda) = 1$, choose any $r \times r$ pivot submatrix of absolute determinant $1 \le d \le 2^b$ and set one free variable at a time to $d$ (others~$0$); Cramer's rule produces $\Q$-spanning integral kernel vectors of $\ell^\infty$-norm at most $2^r \le 2^b$, one of which projects to a nonzero multiple of the primitive generator of $\Lambda$.
\end{proof}

In $F(a,b,c,t)$, define $W(i,j)$ for $(i,j) \in \Z^2$ by~\eqref{eq:vm-def} with $c_m, t_m$ replaced by $c, t$ and $x_m = c^i$, $y_m = c^j$, and let $\lambda_h(i,j) = \delta(P^{+h}, W(i,j)^{+h})$ in $F(a,b,c,t,z_1,\dots,z_h)$ ($1 \le h < \infty$) and $\lambda_\infty(i,j) = \min_{h \ge 1}\lambda_h(i,j)$.

\begin{proposition}\label{prop:indep-subgroups}
For every $k \ge 0$ and $h \in \{1,2,\dots,\infty\}$, the set $\{(i,j) \in \Z^2 : \lambda_h(i,j) \le k\}$ is a finite union of subgroups $\Lambda \le \Z^2$ as in Lemma~\ref{lem:minor-lattice} with $b \le 3k + 5$, on each of which one sequence of charged row choices works throughout. Moreover, $\delta_h(P, V_m) = \lambda_h(F_{m+1}, -F_m)$ for all $m \ge 1$ and $h \in \{1,2,\dots,\infty\}$.
\end{proposition}

\begin{proof}
First take a finite number of spares. Take $H = F(a,b,t,z_1,\dots,z_h)$ in Lemma~\ref{lem:syllable-table}. A path of at most $k$ signed slides from $P^{+h}$ to $W(i,j)^{+h}$ is recorded by at most $3k + 4$ products in $H * \langle c\rangle$ ($3$ per slide plus $2$ final conjugacy/sign restorations for each of the two old rows). No products are needed for the spare rows $z_\alpha$: at the end of the path, stored spare row~$\alpha$ equals $u z_\alpha^{\pm 1} u^{-1}$, which after stripping trailing powers of $z_\alpha$ from $u$ is freely reduced without cancellation across $z_\alpha^{\pm 1}$; whether $u$ ends in a $c$-syllable or an $H$-syllable, $\Phi_f|_H = \mathrm{id}_H$ implies $\Phi_f(u z_\alpha^{\pm 1} u^{-1}) = \Phi_f(u) z_\alpha^{\pm 1} \Phi_f(u)^{-1}$ for every odd $f$. Imposing the single extra relation $f(i-j) = f(i) - f(j)$ (at most one equation~\eqref{eq:hom-add}, giving $b \le 3k + 5$) ensures $\Phi_f(W(i,j)) = W(f(i),f(j))$: indeed $[B,A] = s c^j r c^{i-j} s^{-1} c^{-i} r^{-1}$, and in $g A g^{-1} c^{-i}$ and $g B g^{-1} c^{-j}$ every other $c$-block is separated by elements of $H \setminus \{1\}$ ($t^{\pm 1}$ or $r, s, sr, r s^{-1}, s^{-1} r^{-1} \neq 1$ by $\det E_P \neq 0$), including when one or both of $f(i), f(j)$ vanish. Thus every odd solution $f$ transports the path to $W(f(i),f(j))^{+h}$ with identical row choices. Up to relabelling the at most $3(3k+5)+2$ positive indices, only finitely many systems~\eqref{eq:hom-add} and coordinate projections exist, even when taking the union over all finite~$h$.
For an original exponent equal to zero, simply omit its syllable. Any resulting adjacent $r,s$ factors inside $[B,A]$ reduce as a word in the noncommuting pair $r,s$, with no cancellation to the identity (when $i=j=0$ this is $[s,r]$). The $t$ letters separate this commutator and its inverse from the other factors. Since $f(0)=0$, the same substitutions in the unsimplified product give the required image. We take one witnessing sequence for each distinct subgroup, allowing the number of spares to depend on the sequence for $h=\infty$.
For $\delta_h(P, V_m) = \lambda_h(F_{m+1}, -F_m)$, specializing $(c,t) \mapsto (c_m, t_m)$ gives $\delta_h(P, V_m) \le \lambda_h(F_{m+1}, -F_m)$. Conversely, if $\delta_h(P, V_m) = k < \lambda_h(F_{m+1}, -F_m)$ for some finite~$h$, then $k \le 2m + 3$ by the construction of Lemma~\ref{lem:ord-upper} with independent letters $c,t$; recording the $3k + 4$ path products (again needing zero products for the terminal spare conjugates $u z_\alpha^{\pm 1} u^{-1}$ because the markers $B_\nu \in F(a,b)$ never overlap $z_\alpha^{\pm 1}$), at most $\ell$ products for $P$, $m - 1$ for $x_m, y_m$, and $13$ for $V_m$ uses $3k + 4 + \ell + m + 12 \le 7m + 25 + \ell \le b_*$ products, so Lemma~\ref{lem:marker-lift} with $F_* = F(z_1,\dots,z_h)$ lifts the path to $W(F_{m+1},-F_m)^{+h}$, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:periodic}]
By Lemma~\ref{lem:sixteen}, $\delta_h(P, V_m) \le 16$ for all $h \ge 1$ and $m \ge 1$, so only thresholds $0 \le k \le 15$ require comparison. For $k \le 15$, Proposition~\ref{prop:indep-subgroups} gives $b \le 3(15) + 5 = 50$ and $2^b \le 2^{50} = D$. For $m \ge 73$, the vector $(F_{m+1}, -F_m)$ is primitive and $F_{m+1} \ge F_{74} = 1\,304\,969\,544\,928\,657 > 2^{50} = 1\,125\,899\,906\,842\,624 = D$. By Lemma~\ref{lem:minor-lattice}, no rank-one subgroup $\Lambda$ with $b \le 50$ can contain $(F_{m+1}, -F_m)$, so every contributing subgroup has rank two and contains $d\Z^2 \supseteq L\Z^2$ ($1 \le d \le D$). Since $\bigl(\begin{smallmatrix}1 & 1\\ 1 & 0\end{smallmatrix}\bigr)^T \equiv I_2 \pmod{L}$ and $\bigl(\begin{smallmatrix}F_{m+1}\\ F_m\end{smallmatrix}\bigr) = \bigl(\begin{smallmatrix}1 & 1\\ 1 & 0\end{smallmatrix}\bigr)^m \bigl(\begin{smallmatrix}1\\ 0\end{smallmatrix}\bigr)$, we have $(F_{m+T+1}, -F_{m+T}) \equiv (F_{m+1}, -F_m) \pmod{L\Z^2}$, so Proposition~\ref{prop:indep-subgroups} transports any path of cost $k \le 15$ (with the same row sequence) between $m$ and $m + T$ in both directions.
For the assertion about one schedule, take the subgroup and schedule witnessing the minimum at one index of the progression, for a minimum below $16$. Membership persists at every other index by the same congruence, and we specialize the independent-letter witnesses separately. At cost $16$ use the uniform schedule in Lemma~\ref{lem:sixteen}.
Finally, fix any $m \ge 1$ and consider $\lambda_\infty(F_{m+1},-F_m)$. If the minimum is~$16$, one spare suffices by Lemma~\ref{lem:sixteen}. Otherwise choose a path of cost $k \le 15$ realizing $\lambda_h(F_{m+1},-F_m) = k$ for some finite~$h$. Projecting to~$1$ any spare generator $z_\alpha$ whose row never receives a signed slide turns its uses as a donor into identities and leaves a valid path of cost $\le k$ on the remaining $s \le h$ spares. Both original rows must receive at least one slide, because the cyclically reduced outputs $g A g^{-1} c^{-F_{m+1}}$ and $g B g^{-1} c^{F_m}$ in $F(a,b,c,t)$ contain $t^{\pm 1}$ and cannot be conjugate to $r^{\pm 1}$ or $s^{\pm 1}$. Moreover, no retained row (original or spare) can receive \emph{exactly one} slide: after killing $c,t$ and abelianizing, throughout the path the $2+s$ rows have linearly independent images in $F(a,b,z_1,\dots,z_s)^{\mathrm{ab}} \cong \Z^{2+s}$ and end on the exact same lines as they started ($\Z e_P^{(1)}$, $\Z e_P^{(2)}$, and $\Z e_{z_\alpha}$), whereas a row receiving only one slide stays on its initial line until that slide and then acquires a nonzero component transverse to its initial line that no later inversions or conjugations can remove. Thus every one of the $2 + s$ rows receives at least~$2$ slides, giving $2(2 + s) \le k \le 15$, hence $s \le 5$. Padding unused spares back to~$5$ and applying Proposition~\ref{prop:indep-subgroups} gives $\delta_\infty(P, V_m) = \delta_5(P, V_m)$.
\end{proof}

\begin{remark}[Scope, small-$m$ bounds, and Makanin decidability]\label{rem:cost-scope}
For fixed $P$ and $1\le h\le5$, each individual value in the finite range $1\le m\le 72+T$ is computable in principle. For each schedule up to cost $15$, including the finite sign choices and final orientations, quantify the conjugators in the stored word equations. Satisfiability with explicit free-group coefficients is in $\mathrm{PSPACE}$~\cite[Theorem~2 of the preprint]{DGH2005}. This says little about practical complexity in $m$ or about enumeration over the period.

Here is a short test that works for all fixed paddings. Suppose $E_P=E_Q$ is nonsingular over $\Q$ and all four relative normal areas of the rows of $P,Q$ in the opposite pair are at least nine. We claim
\[
 \delta_h(P,Q)\ge 6,\qquad
 \delta(P,Q)\ge 8\ \Longrightarrow\ \delta_h(P,Q)\ge 8
 \quad (h\ge1).
\]
Use only signed slides, with free inversions and conjugations. Erase all spare letters. Start weights at $(1,1,0,\ldots,0)$ and at each slide add the donor weight to the recipient weight. These weights bound normal areas over the starting pair by subadditivity and invariance under inversion and conjugation. After $k$ slides the two largest are bounded by $(F_{k+2},F_{k+1})$ by induction. Both old rows need final weight at least nine, so $k\ge6$. Reversing the list with each recipient and donor kept in its role gives the same necessary test over the opposite pair.

Assume $\delta(P,Q)\ge8$ and $k\le7$. Both old rows receive. Every recipient receives at least twice, because the intermediate exponent rows are independent, while a sole receipt would have to preserve the original line. Thus there are at most three recipients. Kill the generators of all spares which never receive and discard their rows. Their donations become identities, and the remaining path still has at least six products. Exactly one spare must remain and it must donate to an old row, since otherwise projection gives an ordinary path with at most seven products. Cancel the common nonsingular endpoint matrix over $\Q$ to see that the total exponent row operation is identity. Reducing the operation modulo two removes signs, even if $\det E_P$ is even.

For reproducibility, loop over every word of length $l=6,7$ on the six ordered pairs of distinct indices in $\{1,2,3\}$. Require index three in both roles. Start at $I_3$ and add the donor row to the recipient row at each letter. Retain the word if the final matrix is identity modulo two and the first two weights from $(1,1,0)$ both reach nine. Recompute weights from $(1,1,0)$ in reverse order. The last three columns count the retained words by the smaller of the two old reverse weights.
\[
\begin{array}{r|rr|rrr}
 l&\text{tested}&\text{retained}&1&5&\ge9\\\hline
 6&46656&2&2&0&0\\
 7&279936&28&16&12&0
\end{array}
\]
None passes. This proves both claims, which pass to the minimum over finite $h$.

Applying the four area equalities and ordinary cost in Theorem~\ref{thm:area-cost} with its specified markers, and padding the ordinary and one-spare upper bounds, gives $\delta_h(P,V_1)=6$, $\delta_h(P,V_2)=8$ and $8\le\delta_h(P,V_m)\le16$ for $m\ge2$, for every $h\in\{1,2,\ldots,\infty\}$. We do not assert optimality of sixteen or of five spares.
\end{remark}

\section{Proved limitations of algebraic, spectral, Fox-calculus, and pivot tests}\label{sec:limits}

We now establish the four parts of Theorem~\ref{thm:limits-summary} alongside the companion quotient and representation-sum limits listed in Table~\ref{tab:limits}.

\subsection{Separately injective scores of individual relators}\label{subsec:scores}

\begin{lemma}\label{lem:complete}
Let $n \ge 1$ and $i \in \{1,\dots,n\}$. An element $w \in F_n$ occurs as the $i$-th entry of some ordinarily trivial tuple $R \in F_n^n$ if and only if its exponent-sum vector $\exp(w) \in \Z^n$ is primitive (that is, $\gcd(\exp_1(w),\dots,\exp_n(w)) = 1$, or $n = 1$ and $\exp_1(w) = \pm 1$).
\end{lemma}

\begin{proof}
If $R \sim (x_1,\dots,x_n)$, then $E_R \in \GL_n(\Z)$, so its $i$-th row $\exp(R_i)$ is unimodular (primitive). Conversely, if $\exp(w) \in \Z^n$ is primitive, Euclidean column operations produce $U \in \GL_n(\Z)$ with $\exp(w) U^{-1} = e_i$, so $\exp(w)$ is the $i$-th row of $U$. Lifting the integral row operations forming $U$ from $I_n$ to inversions, swaps (Lemma~\ref{lem:swap}), and right multiplications on $(x_1,\dots,x_n)$ yields an ordered free basis $Y = (y_1,\dots,y_n) \sim (x_1,\dots,x_n)$ of $F_n$ with $E_Y = U$. Expressing $w$ in the basis $Y$, its $y_i$-exponent sum is~$1$ because passing to $F_n^{\mathrm{ab}}$ gives $\exp(w) = \sum_{j=1}^n \exp_{y_j}(w)\exp(y_j) = \exp_Y(w) U$, whence $\exp_Y(w) = \exp(w) U^{-1} = e_i$. Modulo $\ncl{\{y_j : j \neq i\}}_{F_n}$, $F_n$ collapses to $\langle y_i\rangle \cong \Z$ and $w \equiv y_i^{\exp_{y_i}(w)} = y_i$. By Lemma~\ref{lem:donor}, replacing $y_i$ by $w$ in $Y$ gives $(y_1,\dots,y_{i-1},w,y_{i+1},\dots,y_n) \sim Y \sim (x_1,\dots,x_n)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:limits-summary}(1)]
An ordinary move on $R \in \mathcal{N}_n$ modifies a single entry $R_i$. Because $I(R) = C(f_1(R_1),\dots,f_n(R_n))$ is preserved and $C$ is injective in its $i$-th argument with the remaining arguments fixed, $f_i(R_i)$ is unchanged along every ordinary move, hence constant on every ordinary equivalence class in $\mathcal{N}_n$. Now let $R = (R_1,\dots,R_n) \in \mathcal{N}_n$ be arbitrary. Because $R$ normally generates $F_n$, $E_R \in \GL_n(\Z)$, so $\exp(R_i)$ is primitive for each $1 \le i \le n$. By Lemma~\ref{lem:complete}, for each $i$ there exists an ordinarily trivial tuple $T^{(i)} \sim (x_1,\dots,x_n)$ with $T^{(i)}_i = R_i$ (using a possibly different tuple $T^{(i)}$ for each index~$i$). Invariance of $f_i$ along the path $T^{(i)} \sim (x_1,\dots,x_n)$ gives $f_i(R_i) = f_i(T^{(i)}_i) = f_i(x_i)$ for every $1 \le i \le n$, and therefore $I(R) = C(f_1(x_1),\dots,f_n(x_n)) = I(x_1,\dots,x_n)$.
\end{proof}

\subsection{The Andrews--Curtis permutation group and property~(T)}\label{subsec:prop-t}

Recall from Section~\ref{sec:intro} that for $k \ge 2$, $\AC_k \le \Sym(\mathcal{N}_k)$ is generated by the permutations induced on $\mathcal{N}_k$ by entry inversions, signed left and right slides ($R_i \mapsto R_j^{\pm 1} R_i$ or $R_i R_j^{\pm 1}$, $j \neq i$), and fixed-word conjugations $C_{i,w}(R)_i = w R_i w^{-1}$ ($w \in F_k$ fixed across all inputs $R \in \mathcal{N}_k$), matching Roman'kov~\cite[Section~1 and Problem~6.4]{Romankov2023} and Gilman--Myasnikov~\cite[Section~2 and Problem~5.5]{GM2025}. Notice that testing an element $\sigma \in \AC_k$ on the single standard basis $(x_1,\dots,x_k)$ cannot detect conjugation counts, because $C_{i,x_i}$ fixes $(x_1,\dots,x_k)$.

\begin{proof}[Proof of Theorem~\ref{thm:limits-summary}(2)]
Fix $k \ge 2$ and an index $j \in \{1,\dots,k\}$, and choose $d \in \{1,\dots,k\} \setminus \{j\}$. Map $\eta_j \colon F_k \to H_3(\Z)$ into the integral Heisenberg group $(\alpha,\beta,\gamma)(\alpha',\beta',\gamma') = (\alpha+\alpha',\beta+\beta',\gamma+\gamma'+\alpha\beta')$ by $\eta_j(x_j) = (1,0,0)$, $\eta_j(x_d) = (0,1,0)$, and $\eta_j(x_m) = (0,0,0)$ for $m \notin \{j,d\}$, writing $(\alpha(w),\beta(w),\gamma(w)) = \eta_j(w)$. Consider pairs $(t,u) \in \mathcal{N}_k \times \mathcal{N}_k$ satisfying $\alpha(u_i) = -\alpha(t_i)$ and $\beta(u_i) = \beta(t_i)$ for all $1 \le i \le k$, and form the column vectors $Y(t,u) = (\beta(t_i))_{i=1}^k \in \Z^k$ and $Z(t,u) = (\gamma(t_i) + \gamma(u_i))_{i=1}^k \in \Z^k$.

Every elementary generator of $\AC_k$ preserves the antipodal pairing conditions $\alpha(u') = -\alpha(t')$, $\beta(u') = \beta(t')$:
\begin{itemize}
\item For inversion $v \mapsto v^{-1}$, $(\alpha,\beta,\gamma)^{-1} = (-\alpha,-\beta,-\gamma+\alpha\beta)$; in $\gamma(t_i^{-1}) + \gamma(u_i^{-1}) = -(\gamma(t_i)+\gamma(u_i)) + \alpha(t_i)\beta(t_i) + (-\alpha(t_i))\beta(t_i)$, the quadratic correction cancels identically, sending $(Y_i, Z_i) \mapsto (-Y_i, -Z_i)$.
\item For right multiplication $t_i \mapsto t_i t_m$ ($m \neq i$), $\gamma(t_i t_m) + \gamma(u_i u_m) = Z_i + Z_m + \alpha(t_i)\beta(t_m) + (-\alpha(t_i))\beta(t_m) = Z_i + Z_m$, so the bilinear cross-terms cancel; by composition with inversions, all four signed left/right slides act by the identical elementary row operation $A \in \GL_k(\Z)$ on both $Y$ and $Z$ ($Y' = A Y$, $Z' = A Z$).
\item For conjugation $C_{i,w}$ by a fixed word $w \in F_k$, $\gamma(w v w^{-1}) = \gamma(v) + \alpha(w)\beta(v) - \beta(w)\alpha(v)$; summing over $t_i$ and $u_i$ cancels $-\beta(w)(\alpha(t_i)+\alpha(u_i)) = 0$ and leaves $Z'_i = Z_i + 2\alpha(w) Y_i$, so $Y' = Y$ and $Z' = Z + 2\alpha(w) E_{ii} Y$.
\end{itemize}
By induction over words in the generators, for every $\sigma \in \AC_k$ there exist matrices $A, B \in M_k(\Z)$ such that $Y(\sigma(t),\sigma(u)) = A Y(t,u)$ and $Z(\sigma(t),\sigma(u)) = A Z(t,u) + 2 B Y(t,u)$ for all antipodal pairs $(t,u)$.

We claim that $A$ and $B$ are uniquely determined by the permutation $\sigma \in \AC_k$. Indeed, for each column index $1 \le i \le k$, let $t^{(i)} \in \mathcal{N}_k$ be a permutation of $(x_1,\dots,x_k)$ placing $x_d$ in position~$i$, and let $u^{(i)} \in \mathcal{N}_k$ be obtained from $t^{(i)}$ by inverting the unique entry equal to $x_j$. Then $(t^{(i)}, u^{(i)})$ is antipodal with $Y(t^{(i)}, u^{(i)}) = e_i$ and $Z(t^{(i)}, u^{(i)}) = 0$ (since every basis element and $x_j^{-1} \mapsto (-1,0,0)$ has $\gamma = 0$). Hence $Y(\sigma(t^{(i)}),\sigma(u^{(i)})) = A e_i$ and $Z(\sigma(t^{(i)}),\sigma(u^{(i)})) = 2 B e_i$, determining $A$ and $B$ uniquely from $\sigma$. Applying uniqueness to $\sigma^{-1}$ gives $A(\sigma) A(\sigma^{-1}) = I_k$, so $A(\sigma) \in \GL_k(\Z)$, and composition $\sigma_1 \circ \sigma_2$ yields $(A_1, B_1)(A_2, B_2) = (A_1 A_2,\, A_1 B_2 + B_1 A_2)$. Therefore
\[
\chi_j(\sigma) := \tr\bigl(B(\sigma) A(\sigma)^{-1}\bigr) \in \Z
\]
satisfies $\chi_j(\sigma_1 \sigma_2) = \tr\bigl(A_1 B_2 A_2^{-1} A_1^{-1} + B_1 A_1^{-1}\bigr) = \chi_j(\sigma_2) + \chi_j(\sigma_1)$, defining a homomorphism $\chi_j \colon \AC_k \to \Z$ that vanishes on inversions and slides and satisfies $\chi_j(C_{i,w}) = \alpha(w) = \exp_{x_j}(w)$. Assembling $\chi = (\chi_1,\dots,\chi_k) \colon \AC_k \to \Z^k$ and evaluating on $C_{1,x_1},\dots,C_{1,x_k}$ proves surjectivity onto $\Z^k$.

Finally, a discrete group $G$ with Kazhdan's property~(T) cannot surject onto $\Z$: for any proposed finite Kazhdan pair $(Q,\varepsilon)$ ($\varepsilon > 0$) of $\AC_k$, choosing $0 < \theta < \pi$ small enough that $|e^{\mathrm{i}\theta\chi_1(g)} - 1| < \varepsilon$ for all $g \in Q$ gives a unitary representation $\pi_\theta(g) = e^{\mathrm{i}\theta\chi_1(g)}$ on $\C$ in which $1 \in \C$ is $(Q,\varepsilon)$-invariant while $\pi_\theta(C_{1,x_1}) = e^{\mathrm{i}\theta} \neq 1$ admits no nonzero fixed vector.
\end{proof}

\subsection{Quotients, perfect kernels, and representation sums}\label{subsec:quotients}

\begin{proposition}[Finite and solvable quotients]\label{prop:finite-solvable}
Let $n \ge 2$, let $R \in \mathcal{N}_n$, and let $\varphi \colon F_n \twoheadrightarrow G$ be a surjective homomorphism onto a finite group, a solvable group, or a nilpotent group. Then $\varphi(R) \sim (\varphi(x_1),\dots,\varphi(x_n))$ in $G^n$.
\end{proposition}

\begin{proof}
Both images normally generate. For finite $G$, apply Borovik, Lubotzky and Myasnikov~\cite[Corollary~1.3]{BLM2005}. For solvable $G$, use Guyot~\cite[Theorem~1.3]{Guyot2018}. Indeed, $G$ is finitely generated and $n\ge\max(2,w(G))$, with $w$ the minimum number of normal generators. On abelianizing, the two tuples differ by $E_R\in\GL_n(\Z)$, a product of elementary row operations and row signs. These are allowed up to ordinary paths by Lemma~\ref{lem:swap} and inversion of donors. This includes nilpotent $G$. The conclusion concerns images of tuples normally generating upstairs.
\end{proof}

\begin{proposition}\label{prop:perfect}
Let $\pi \colon S \twoheadrightarrow G$ be a surjective group homomorphism whose kernel $K = \ker\pi$ is perfect ($K = [K,K]$). Then every homomorphism from $S$ to a solvable group factors through $\pi$, and for every subgroup $L \le G$ with preimage $\tilde{L} = \pi^{-1}(L)$, one has $K \le \bigcap_{m=1}^\infty \gamma_m(\tilde{L})$ and $\pi_* \colon H_1(\tilde{L};\Z) \xrightarrow{\sim} H_1(L;\Z)$.
\end{proposition}

\begin{proof}
The image of $K$ in any solvable group is simultaneously perfect and solvable, hence trivial. For $L \le G$, $K \le \tilde{L} = \gamma_1(\tilde{L})$, and if $K \le \gamma_m(\tilde{L})$ then $K = [K,K] \le [\gamma_m(\tilde{L}),\tilde{L}] = \gamma_{m+1}(\tilde{L})$ by induction. At $m = 2$, $K \le [\tilde{L},\tilde{L}]$ implies $\tilde{L}/[\tilde{L},\tilde{L}] \cong (\tilde{L}/K)/[\tilde{L}/K,\tilde{L}/K] = L/[L,L]$.
\end{proof}

\begin{remark}\label{rem:quinn}
For a balanced presentation the presentation complex has Euler characteristic one. For $R\in\mathcal{N}_n$ its reduced integral homology vanishes, since $E_R$ is unimodular. Thus the invariants in Bobtcheva and Quinn~\cite[Theorem~1.1 and Corollary~1.2]{BQ2000}, for the Lie-family input and prime greater than the dual Coxeter number specified there, are constant on these presentations. More generally the same conclusion applies to the reductions of modular invariants satisfying the hypotheses of~\cite[Theorem~2.11]{BQ2005}.
\end{remark}

\begin{proposition}\label{prop:rep-sum}
Let $G$ be a finite group, $\rho \colon G \to \GL_d(k)$ a representation over a field~$k$, and $Z_\rho(R) = \sum_\varphi \det\bigl(\rho\varphi(\partial R_i/\partial x_j)\bigr)$ for $R \in F_n^n$, where $\varphi$ ranges over all homomorphisms $F_n \to G$ vanishing on $R$ and the determinant is taken on the $nd \times nd$ block matrix. For every $R \in \mathcal{N}_n$, $Z_\rho(R) = (\det E_R)^d \in \{\pm 1\}$ (equal to~$1$ whenever $d$ is even).
\end{proposition}

\begin{proof}
Because $\ncl{R}_{F_n} = F_n$, the only homomorphism $\varphi \colon F_n \to G$ killing $R$ is the trivial homomorphism $\varphi_0 \equiv 1$, at which $\rho\varphi_0(\partial R_i/\partial x_j) = (E_R)_{ij} I_d$, giving $\det(E_R \otimes I_d) = (\det E_R)^d$ with $\det E_R = \pm 1$.
\end{proof}

\subsection{Evaluated rank-two Fox Jacobians and perfect defect kernels}\label{subsec:fox}

Recall from Section~\ref{sec:intro} that $\Lambda = \Z[F_2]$ with $F_2 = F(x_1,x_2)$, augmentation $\varepsilon \colon \Lambda \to \Z$, and left Fox derivatives $D_j \colon F_2 \to \Lambda$ ($D_j(x_i) = \delta_{ij}$, $D_j(uv) = D_j(u) + u D_j(v)$)~\cite[Section~2]{Fox1953}. More generally, for any unital ring $S$ and homomorphism $\rho \colon F_2 \to S^\times$, define $D_j^\rho \colon F_2 \to S$ by $D_j^\rho(x_i) = \delta_{ij}$ and $D_j^\rho(uv) = D_j^\rho(u) + \rho(u) D_j^\rho(v)$, and let $\GE_2(\rho) \subseteq M_2(S)$ be generated from $I_2$ by left $S$-row additions and row scalings by $\pm\rho(g)$ ($g \in F_2$); when $\rho \colon F_2 \hookrightarrow \Lambda^\times$ is the standard inclusion, $\GE_2(\rho) = \GE_2(\Lambda)$ (compare Cohn~\cite[Section~2]{Cohn1966}).

\begin{proposition}\label{prop:direct-fox}
Let $R = (R_1,R_2) \in \mathcal{N}_2$, let $S$ be any unital ring, and let $\rho \colon F_2 \to S^\times$ satisfy $D_j^\rho(g R_i g^{-1}) = \rho(g) D_j^\rho(R_i)$ for all $i,j \in \{1,2\}$ and $g \in F_2$. Then $\rho(w) = 1$ for all $w \in F_2$, $D_j^\rho(R_i) = (E_R)_{ij} \cdot 1_S$, and $(D_j^\rho(R_i))_{i,j} \in \GE_2(\rho)$.
\end{proposition}

\begin{proof}
Using $D_j^\rho(g^{-1}) = -\rho(g)^{-1} D_j^\rho(g)$, expand
\[
D_j^\rho(g R_i g^{-1}) = \rho(g) D_j^\rho(R_i) + \bigl(1 - \rho(g)\rho(R_i)\rho(g)^{-1}\bigr) D_j^\rho(g).
\]
Setting $g = x_1$, $j = 1$ ($D_1^\rho(x_1) = 1$) gives $1 - \rho(x_1)\rho(R_i)\rho(x_1)^{-1} = 0$, so $\rho(R_i) = 1$ for $i = 1,2$. Since $\ker\rho \trianglelefteq F_2$ contains $R_1, R_2$ and $R \in \mathcal{N}_2$, $\rho \equiv 1$, reducing $D_j^\rho(R_i)$ to $(E_R)_{ij} \cdot 1_S$. Because $E_R \in \GL_2(\Z)$ reduces to $I_2$ by integer row additions and $\pm 1$ row scalings (building swaps from three shears and one sign), its image in $M_2(S)$ belongs to $\GE_2(\rho)$.
\end{proof}

Now let $H = F(s_1,s_2,t_1,t_2)$ with inclusion $s \colon F_2 \hookrightarrow H$ ($x_i \mapsto s_i$), readout $p_R \colon H \to F_2$ ($s_i \mapsto x_i$, $t_k \mapsto R_k$), and tip-erasure $e \colon H \to F_2$ ($s_i \mapsto x_i$, $t_k \mapsto 1$). For $r = (r_1,r_2) \in H^2$, write $A(R,r)_{ij} = D_{s_j}^{p_R}(r_i)$ and $B(R,r)_{ik} = D_{t_k}^{p_R}(r_i)$ in $M_2(\Lambda)$, put $(J_R)_{kj} = D_j(R_k)$, and define the defect kernel $K(R,r)$ to be the image of $N := \ker p_R$ in $H/L$, where $L = \ncl{r_1,r_2}_H$ (when $p_R(r_1) = p_R(r_2) = 1$, $L \le N$ and $K(R,r) = N/L = \ker(H/L \twoheadrightarrow F_2)$). Note that by Lemma~\ref{lem:exact-exists}, any ordinary path $R \sim (x_1,x_2)$ yields an admissible pair $r$ ($p_R(r_i) = 1$, $e(r_i) = x_i$) with \emph{trivial} defect kernel $K(R,r) = 1$. Dropping triviality of $K(R,r)$, however, removes every Fox-Jacobian obstruction:

\begin{theorem}\label{thm:fox-blocks}
Let $R = (R_1,R_2) \in F_2^2$.
\begin{enumerate}
\item For any $r \in H^2$ with $p_R(r_1) = p_R(r_2) = 1$, one has $A(R,r) = -B(R,r) J_R$, and $[K(R,r), K(R,r)] = K(R,r)$ holds if and only if $C B(R,r) = I_2$ for some $C \in M_2(\Lambda)$ (compare Crowell~\cite[Section~1, (1.1)--(1.2)]{Crowell1961}).
\item A matrix $B \in M_2(\Lambda)$ equals $B(R,r)$ for some $r \in H^2$ satisfying $p_R(r_i) = 1$ and $e(r_i) = x_i$ ($i = 1,2$) if and only if $R \in \mathcal{N}_2$ and $\varepsilon(B) E_R = -I_2$.
\item For every $R \in \mathcal{N}_2$, choosing $B = -E_R^{-1} \in \GL_2(\Z) \subseteq \GE_2(\Lambda)$ produces an admissible $r \in H^2$ with perfect defect kernel and $\pm B(R,r) \in \GE_2(\Lambda)$. If there exists $M \in \GL_2(\Lambda) \setminus \GE_2(\Lambda)$, then setting $V = -\varepsilon(M) E_R \in \GL_2(\Z)$ and $B = V^{-1} M$ produces an admissible $r \in H^2$ with perfect defect kernel, $V B(R,r) = M$, and $B(R,r) \notin \GE_2(\Lambda)$.
\end{enumerate}
Together with Proposition~\ref{prop:direct-fox}, this proves Theorem~\ref{thm:limits-summary}(3).
\end{theorem}

\begin{proof}
(1) By Fox's fundamental formula~\cite[(2.3), p.~551]{Fox1953} on $H$ and $F_2$, for $p_R(r_i) = 1$,
\begin{align*}
0 = p_R(r_i) - 1
&= \sum_{j=1}^2 D_{s_j}^{p_R}(r_i)(x_j - 1) + \sum_{k=1}^2 D_{t_k}^{p_R}(r_i)(R_k - 1) \\
&= \sum_{j=1}^2 \bigl(A(R,r) + B(R,r) J_R\bigr)_{ij}(x_j - 1).
\end{align*}
Extending $D_{j_0} \colon F_2 \to \Lambda$ $\Z$-linearly to $\tilde{D}_{j_0} \colon \Lambda \to \Lambda$ gives $\tilde{D}_{j_0}(a(x_j - 1)) = \delta_{j,j_0} a$ for all $a \in \Lambda$, recovering $A(R,r) + B(R,r) J_R = 0$.

Next set $n_k = t_k s(R_k)^{-1} \in N = \ker p_R$ ($k = 1,2$). Since $H$ is freely generated by $s_1,s_2,n_1,n_2$ and $H/\ncl{n_1,n_2}_H \cong s(F_2)$ maps isomorphically onto $F_2$ under $p_R$, $N$ is normally generated in $H$ by $n_1,n_2$, and $H = N \rtimes s(F_2)$. The tip derivative $D_t^{p_R} = (D_{t_1}^{p_R}, D_{t_2}^{p_R}) \colon N \to \Lambda^2$ is a group homomorphism vanishing on $[N,N]$ with $D_t^{p_R}(n_k) = e_k$ and $D_t^{p_R}(h u h^{-1}) = p_R(h) D_t^{p_R}(u)$ for $u \in N$, $h \in H$. View $M_K := K(R,r)/[K(R,r), K(R,r)] \cong N/(L \cdot [N,N])$ additively as a left $\Lambda$-module via $g \cdot \bar{u} = \overline{s(g) u s(g)^{-1}}$, generated by $v_k = \bar{n}_k$ ($k=1,2$). Every $H$-conjugate $h n_k^{\pm 1} h^{-1}$ ($h = u_0 s(g)$, $u_0 \in N$) is congruent modulo $[N,N]$ to $s(g) n_k^{\pm 1} s(g)^{-1}$, so $\bar{u} = D_{t_1}^{p_R}(u) v_1 + D_{t_2}^{p_R}(u) v_2$ in $M_K$ for every $u \in N$. At $u = r_i \in L$ ($\bar{r}_i = 0$) this gives $B(R,r)\binom{v_1}{v_2} = 0$; hence $C B(R,r) = I_2$ forces $v_1 = v_2 = 0$ and $M_K = 0$, so $K(R,r)$ is perfect. Conversely, if $K(R,r)$ is perfect, then $N = L \cdot [N,N]$, so $n_k = \ell_k c_k$ with $\ell_k \in L$ and $c_k \in [N,N]$; then $e_k = D_t^{p_R}(n_k) = D_t^{p_R}(\ell_k)$ lies in the left $\Lambda$-row span of $B(R,r)$, yielding $C \in M_2(\Lambda)$ with $C B(R,r) = I_2$.

(2) Suppose $r \in H^2$ satisfies $p_R(r_i) = 1$ and $e(r_i) = x_i$. Because $\pi \circ p_R = \pi \circ e$ on $H$ for $\pi \colon F_2 \twoheadrightarrow F_2/\ncl{R}_{F_2}$, we get $\pi(x_i) = \pi(e(r_i)) = \pi(p_R(r_i)) = 1$, so $R \in \mathcal{N}_2$; augmenting $A(R,r) = -B(R,r) J_R$ gives $I_2 = \varepsilon(A(R,r)) = -\varepsilon(B(R,r)) E_R$. Conversely, assume $R \in \mathcal{N}_2$ and $\varepsilon(B) E_R = -I_2$. Writing $B_{ik} = \sum_{g \in F_2} c_{ik,g} g$, set $u_i = \prod_{k,g} s(g) n_k^{c_{ik,g}} s(g)^{-1} \in N$, so $D_{t_k}^{p_R}(u_i) = B_{ik}$. In $F_2^{\mathrm{ab}}$, $e(u_i)$ has exponent row $\sum_k \varepsilon(B_{ik})\exp(R_k^{-1}) = -(\varepsilon(B) E_R)_i = \exp(x_i)$, so $d_i := e(u_i) x_i^{-1} \in [F_2,F_2]$. Since $e(N) \trianglelefteq F_2$ contains $e(n_k^{-1}) = R_k$ ($k=1,2$), $e|_N \colon N \twoheadrightarrow F_2$ is surjective and admits a homomorphic section $\sigma \colon F_2 \to N$ ($e \circ \sigma = \mathrm{id}_{F_2}$). Then $\sigma(d_i) \in [N,N]$, so $r_i := \sigma(d_i)^{-1} u_i \in N$ satisfies $p_R(r_i) = 1$, $e(r_i) = x_i$, and $D_{t_k}^{p_R}(r_i) = B_{ik}$.

(3) Immediate from~(1) and~(2): for $B = -E_R^{-1} \in \GL_2(\Z)$, $\varepsilon(B) E_R = -I_2$, $(-E_R) B = I_2$, and $\pm B \in \GE_2(\Lambda)$ by integer row reduction; for $M \in \GL_2(\Lambda) \setminus \GE_2(\Lambda)$, $\varepsilon(M) \in \GL_2(\Z)$ gives $V = -\varepsilon(M) E_R \in \GL_2(\Z) \subseteq \GE_2(\Lambda)$, so $B = V^{-1} M$ satisfies $\varepsilon(B) E_R = -I_2$, $(M^{-1} V) B = I_2$, and $B \notin \GE_2(\Lambda)$ (as $V \in \GE_2(\Lambda)$ and $B \in \GE_2(\Lambda)$ would imply $M = V B \in \GE_2(\Lambda)$).
\end{proof}

\subsection{Incompleteness of finite-list initial-pivot rules}\label{subsec:pivots}

\begin{theorem}\label{thm:initial-pivots}
Theorem~\ref{thm:limits-summary}(4) holds.
\end{theorem}

\begin{proof}
First verify ordinary triviality in $F_2 = F(x,y)$ ($X = x^{-1}$, $Y = y^{-1}$). For $(R_N, S_N) = \allowbreak (y^N x^2 Y^N X,\allowbreak y^{N+1} x^2 Y^N X)$ ($N \ge 0$), right-multiplying row~$2$ by $R_N^{-1}$ yields $y$; conjugating row~$1$ by $X$ gives $X y^N x^2 Y^N$, right-multiplying $N$ times by $y$ gives $X y^N x^2$, conjugating by $Y^N x$ gives $x y^N$, and $N$ right multiplications by $y^{-1}$ leave $(x,y)$. For $(\w{YYXyXYx},\allowbreak\w{YXyXYxYXyx})$, $12$ ordinary moves reach $(\w{x},\w{y})$:
\begin{align*}
(\w{YYXyXYx},\w{YXyXYxYXyx})
&\xrightarrow{I_2,\,C_1(\w{y}),\,M_2} (\w{YXyXYxY},\w{XYx}) \\
&\xrightarrow{C_1(\w{Y}),\,I_2,\,M_1,\,I_2,\,C_2(\w{x})} (\w{YYXy},\w{Y})
\xrightarrow{C_1(\w{y}),\,I_1,\,M_1,\,I_2} (\w{x},\w{y}).
\end{align*}

To obstruct membership in the signed $\Aut(F_2)$-orbits, fix $t \in \C^\times$ with $0 < |t| < 1$ and form $\Aff_t = \Z \ltimes_t \C$ with product $(h,d)(k,e) = (h+k,\, d + t^h e)$, inverse $(-h, -t^{-h} d)$, and commutator $[(h,d),(k,e)] = \bigl(0,\, d(1-t^k) - e(1-t^h)\bigr)$. Say $w \in F_2$ \emph{passes at $t$} if some homomorphism $f \colon F_2 \to \Aff_t$ satisfies: (i)~$f(w) = (0,0)$, (ii)~$f(F_2)$ is nonabelian, and (iii)~the first projection $\htf \circ f \colon F_2 \to \Z$ is surjective. Conditions~(i)--(iii) are invariant under $w \mapsto \alpha(w)^{\pm 1}$ for all $\alpha \in \Aut(F_2)$.

No primitive or positive torus word passes at any $t$ with $0 < |t| < 1$: $f(x) = (0,0)$ makes $f(F_2) = \langle f(y)\rangle$ abelian; for $x^m y^n$ ($m,n \ge 1$) with $f(x) = (p,d)$, $f(y) = (q,e)$, $f(x)^m = f(y)^{-n}$ gives $m p = -n q$, so either $p = q = 0$ (violating~(iii)) or $p,q \neq 0$ and $1 - t^{mp} \neq 0$, in which case $d\frac{1-t^{mp}}{1-t^p} = e\frac{1-t^{mp}}{1-t^q}$ forces $d(1-t^q) = e(1-t^p)$ and $f(x), f(y)$ commute (violating~(ii)). For $x y^{k+1} x^{-1} y^{-k}$ ($k \ge 1$), $\htf(f(y)) = 0$, so $f(y) = (0,e)$ with $e \neq 0$ (by~(ii)) and $p = \pm 1$ (by~(iii)); then $(0, t^p(k+1)e) = (0, k e)$ forces $t^p(k+1) = k$, which with $0 < |t| < 1$ requires $p = 1$ and $t = k/(k+1) \in (0,1)$. Thus whenever $0 < |t| < 1$ and $t \notin \{k/(k+1) : k \ge 1\}$, no base-listed word passes at~$t$.

Evaluate $f_{p,q,t} \colon x \mapsto (p,1)$, $y \mapsto (q,0)$ ($q \in \{\pm 1\}$, so $\gcd(p,q) = 1$ and $[(p,1),(q,0)] = (0,1-t^q) \neq (0,0)$, satisfying~(ii) and~(iii)):
\begin{itemize}
\item On $\w{YYXyXYx}$ at $(p,q) = (-2,1)$: $f_{-2,1,t}(\w{YYXyXYx}) = (0, t^2 - 1 - t^3)$. The polynomial $g_1(t) = -t^3 + t^2 - 1$ satisfies $g_1(-1) = 1 > 0$ and $g_1(0) = -1 < 0$, so it has a real root $t_1 \in (-1,0)$, which is negative and hence not of the form $k/(k+1)$.
\item For the second entry, $\w{YXyXYxYXyx}$, take $(p,q) = (1,-1)$. The image is \[f_{1,-1,t}(\w{YXyXYxYXyx}) = \bigl(0, -t^{-2}(2t^2 - 2t + 1)\bigr),\] which vanishes at $t_2 = (1+\mathrm{i})/2$ ($|t_2| = 2^{-1/2} < 1$, $t_2 \notin \mathbb{R}$).
\end{itemize}
Thus neither entry of $(\w{YYXyXYx},\w{YXyXYxYXyx})$ is base-listed.

Next, for $N \ge 2$, $f_{0,1,t}(R_N) = (0, 2t^N - 1)$ vanishes at $t_N = 2^{-1/N} \in (0,1)$, and $f_{-1,1,t}(y R_N) = \bigl(0, (1+t)t^N - 1\bigr)$ vanishes at the unique root $\tilde{t}_N \in (0,1)$ of $(1+t)t^N = 1$. Neither root lies in $\{k/(k+1) : k \ge 1\}$: substituting $t = k/(k+1)$ gives $2 k^N = (k+1)^N$ (respectively $(2k+1)k^N = (k+1)^{N+1}$), so coprimality of $k$ and $k+1$ gives $k^N \mid (k+1)^{N+1}$ and hence $k = 1$, leaving $2 = 2^N$ (respectively $3 = 2^{N+1}$), both impossible for $N \ge 2$. Thus neither $R_N$ nor $y R_N$ is base-listed for any $N \ge 2$.

Finally, we show that for $N \ge 2$, $t_N$ (respectively $\tilde{t}_N$) is the \emph{unique} parameter $t \in (0,1)$ at which $R_N$ (respectively $y R_N$) passes. Indeed, if $R_N$ passes at $t \in (0,1)$ via any $f \colon F_2 \to \Aff_t$, then $\htf(f(R_N)) = \htf(f(x)) = 0$, so $f(x) = (0,d)$ with $d \neq 0$ and $\htf(f(y)) = q \in \{\pm 1\}$; then $f(R_N) = (0, d(2 t^{Nq} - 1)) = (0,0)$ forces $2 t^{Nq} = 1$, which for $t \in (0,1)$ requires $q = 1$ and $t = t_N$. Similarly, in the basis $(y, u)$ with $u = yx$ ($x = y^{-1} u$), conjugating $y R_N$ by $y$ gives $y(y R_N)y^{-1} = (y^{N+1} u y^{-(N+1)})(y^N u y^{-N}) u^{-1}$; if $y R_N$ passes at $t \in (0,1)$ via $f$, then $\htf(f(u)) = 0$, so $f(u) = (0,d)$ ($d \neq 0$), $\htf(f(y)) = q \in \{\pm 1\}$, and $f(y(y R_N)y^{-1}) = \bigl(0, d((1+t^q)t^{Nq} - 1)\bigr) = (0,0)$, forcing $q = 1$ (as $(1+t^{-1})t^{-N} > 2$ on $(0,1)$) and $t = \tilde{t}_N$. Because $N \mapsto t_N$ and $N \mapsto \tilde{t}_N$ are strictly increasing, each word $v$ in a fixed finite list $L \subset F_2$ can share a signed $\Aut(F_2)$-orbit with $R_N$ for at most one $N \ge 2$ and with $y R_N$ for at most one $N \ge 2$, leaving a threshold $N_0$ beyond which both $R_N$ and $y R_N$ miss the enlarged catalogue.
\end{proof}

\subsection{Where the proofs stop}\label{subsec:boundaries}

\begin{remark}\label{rem:boundaries}
Each limitation in Table~\ref{tab:limits} rules out one specific mechanism and no more:
\begin{enumerate}
\item Proposition~\ref{prop:finite-solvable} leaves open whether $\varphi(R)$ and $\varphi(x_1,\dots,x_n)$ can be separated in an infinite non-solvable quotient of $F_n$ for some $R \in \mathcal{N}_n$.
\item Theorem~\ref{thm:limits-summary}(1) does not restrict functions coupling several entries simultaneously or non-injective combinations of entry data; Proposition~\ref{prop:rep-sum} and Remark~\ref{rem:quinn} leave open non-semisimple or chain-level $2$-handle invariants whose trivial-representation term sees more than $E_R$.
\item Theorem~\ref{thm:fox-blocks} leaves open every non-abelianized or non-solvable exactness test capable of distinguishing a trivial defect kernel $K(R,r) = 1$ from a nontrivial perfect defect kernel $K(R,r) = [K(R,r), K(R,r)] \neq 1$.
\item Theorem~\ref{thm:initial-pivots} restricts only the first relator multiplication against a fixed finite enlargement of the base catalogue; later pivots, adaptive multi-step macro-moves, and other infinite families of pivots are unconstrained.
\item Theorems~\ref{thm:orbit}, \ref{thm:area-cost}, and~\ref{thm:periodic} prove unbounded and exponential cost gaps on pairs that are already ordinarily equivalent, and neither establish nor refute single-pair cancellation (Theorem~\ref{thm:pairs}(2)).
\end{enumerate}
\end{remark}

\section{Verification and reproducibility}\label{sec:checks}

A header in Section~\ref{sec:streams} gives a name, an initial tuple and a final tuple, separated by spaces. Tuple entries are separated by commas. Read each following stream up to the next header or the end of the section, ignoring whitespace and page furniture. Each instruction ends in a period. Within long words a line break has no effect. The TeX source has one verbatim environment per stream.

Use a stack to reduce after every instruction. Pop the top if it is the inverse of the incoming letter, and otherwise push the letter. Invert a word by reversing it and changing case. Initialize the row array with the first tuple. Apply the following instructions with one-based indices.
\begin{itemize}
\item \texttt{I}$i$ inverts row $i$.
\item \texttt{M}$i$ appends row $3-i$ to row $i$ in rank two. In rank three \texttt{M}$ij$ appends row $j$ to row $i$, with $j\ne i$.
\item \texttt{C}$iw$ replaces row $i$ by $w R_i w^{-1}$.
\item \texttt{T}$X',Y',X,Y$ in the three comparison streams checks that the substitutions $(X',Y')$ and $(X,Y)$ compose in both orders to $(a,b)$, then applies $(X',Y')$ simultaneously to both rows. This is a basis comparison, outside the ordinary count.
\end{itemize}
Check equality to the final tuple and take the peak over all states including the endpoints. In the first $26$ streams we find $472$ inversions, $497$ products, $1153$ conjugations and three comparisons. The final four have $47,62,102,109$ ordinary steps.

The private Lean sources cover reachability versions of the exchange rules, including existence of a swap, and the single-pair criterion with separate bookkeeping for the order of spare indices. For Table~\ref{tab:certs} the indicated sources prove endpoint or triviality-comparison statements. For $C(5)$ there is also a formal count and peak check. Other sources concern Proposition~\ref{prop:dn}, automorphism closure for a census containing $M$, the property~(T), Fox and pivot results in Section~\ref{sec:limits}, and related changes of presentation.

In the cost problem, a formal sixteen-product construction with an occupied row, a qualitative unboundedness theorem and a finite-table existence lemma are related evidence. They do not prove the unit costs, explicit marker budget, exact ordinary and automorphism costs, four areas, periodicity, or the fixed-marking family of Proposition~\ref{prop:nontrivial-quotient}. We use proofs on paper for these, for the orbit estimates and the conditional exact-system argument, and for the separate-score obstruction. In particular, the selected table result goes from rank two to rank four. Its internal construction needs $6$ times the list length strictly below the number of markers per chain. Lemma~\ref{lem:marker-lift} uses different words, allows extra letters and takes $N=3b_*+1$. The formal unboundedness construction uses powers $2^{m+1},1$ in place of the two signed Fibonacci exponents.

\section{Move certificates}\label{sec:streams}
\begingroup
\fontsize{8.5}{10}\selectfont
\begin{verbatim}
p19 aabAbAB,abaBAbbbaBAb a,b
I2.I1.C1B.M2.C2BaBAb.C1B.M2.C2Abbbb.C1bAb.M2.C2baabbAbbaB.C1BaabA.M2.C1abAbA.
C2AbaabbAbaabAAb.M1.C1bbAbabAbABa.I2.C2AABa.M1.I2.C2a.I1.C1ABaBabbAbAbaa.M2.I2.
C2BAbaBBAbAba.I1.C1bAba.M2.C1aBBA.I2.C2BABababbABABaB.M1.I2.C2BAbab.I1.
C1abbABBBBBAbaBBABAbab.M2.I2.C2BabbbbbaBBA.I1.C1aBBA.M2.C1BBBBBBBAbbabbABabbbbb.
I2.C2BBBBBABBabbA.M1.C2BBBBBBBBBABBBBABBBBAbabbb.I1.
C1BBBBBABabbbbabbbbabbbbABabbbbbabbbbb.M2.I1.I2.C2BBBBBABabbbbabbbbbbaBBABBBBABB
BBAbabbbbb.M1.I2.I1.C1BBBBBABabbbbabbABBBBBBABBBBAbabbbbb.M2.
C2BBBBabbbbabbABBBBBBABBBBAbabbbbb.I1.C1Babbbbb.M2.C2BBabbbbabbABBBBABBabbAb.M1.
C1baBBAbbaBBABBBBAbb.C2BBBBBAbbaBBABBBBA.M1.C2BB.C1BaBBAb.M2.
C2BBBBBBBABBBBABBabbbbabbAb.I1.C1BBBBBABBabbbbabbAb.M2.C1babbbbbbb.
C2BBBBBABBBBABBBBBBBAbbabbbbb.M1.I1.C1BaBBAbbbabbbbabbbbb.I2.C2abbbbabbbbb.M1.
C1baBBABBBBA.C2B.M1.C1bbbaBBAbbaBBAbbaBBABBBBAb.C2BabbABaBBAbbbb.M1.
C1baBBAbaBBAb.M1.C2baBBAbbbabbbbb.C1bbbaBBAb.M2.I1.C1BBBBBABB.
C2BBBBBBBAbbbabbbbbbaBBAbbbabbbbabbABB.M1.C2abbb.C1BBBBBBABBBBBBBABBBabbbbABBBBB
BABBBabbbbbbb.M2.C2aBBAbbbabbbbbbbabbbbbb.C1BBBBBBABBBabbAbbbabbbbbbbabbbbbbabbb
b.M2.C2BBaBBBBAbbbabbbbbb.C1babbbbbbbabbbbbbaBBAB.M2.I1.I2.
C2BBBBBBABBBBBBABBBBBBBAB.M1.I2.C2babbbbbbbabbbbbbbabbbbbbabbbbbbbabbbbbbbabbbbb
babbbbbb.C1BBBBBABBBBBBBAbabbbbbbbabbABBBBBBABBBBBBBAB.M2.C2babbbbbbaBBABBBBBAB.
C1BBBBBBABBBBBBBABBBBBBABBBBBBBABBBBBBBAB.M2.C2BBBBBABBBBBBABBBBBBBAbabbbbbb.I1.
C1BBBBBBBABBBBBBBABabbbbbbbabbbbbbabbbbbbbabbbbbbbabbbbbbabbbbbbbabbbbbb.M2.
C2BBBBBABBBBBBABBBBBBBABBBBBBBABBBBBBABBBBBBBAbabbbbbbb.M1.
C1babbbbbbabbbbbbbabbbbbbabbbbbbbabbbbbbbabbbbbbaBABBBBBBBABabbbbbbbabbbbbbabbbb
bbbabbbbbbbabbbbbbabbbbbbbabbbbbbbabbbbbbabbbbb.C2abbbbbbbabbbbbbabbbbbbbabbbbbb
babbbbbbabbbbbb.M1.C1babbbbbb.M2.C2BBBBBBABBBBBBABBBBBBBABBBBBBBABabbbbbbbabbbbb
babbbbbbbabbbbbbbabbbbbbabABBBBBBABBBBBBBABBBBBBBABBBBBBABBBBBBBABBBBBBAB.I1.
C1BBBBBBABBBBBBBABBBBBBABBBBBBBABBBBBBAB.M2.I1.C1BBBBBBABBBBBBBABabbbbbbbabbbbbb
abABBBBBBBABabbbbbbbabbbbbbabbbbbbbabbbbbb.I2.C2babbbbbbabbbbbbbaBABabbbbbbbabbb
bbbabABBBBBBBABabbbbbbbabbbbbbabbbbbbbabbbbbb.M1.I1.
C1babbbbbbbabbbbbbbabbbbbbbabABBBBBBBABBBBBBAB.I2.C2babbbbbbabbbbbbbabbbbbbabbbb
bbbbabABBBBBBBABBBBBBAB.M1.I2.C2babbbbbbabbbbbbbaBABBBBBBBBABBBBBBABBBBBBBABBBBB
BAB.I1.C1BBBBBBABBBBBBBABBBBBBBBABBBBBBABBBBBBBABBBBBBAB.M2.
C2babbbbbbabbbbbbbabbbbbbabbbbbbbabbbbbbabbbbbbbaBABBBBBBBBABBBBBBABBBBBBBAbabbb
bbbbabbbbbb.I1.C1babbbbbbbabbbbbbbabbbbbb.M2.C1BBBBBBABBBBBBABBBBBBBABBBBBBABBBB
BBBABBBBBBAB.I2.C2baBABBBBBBBAB.M1.C2babbbbbbabbbbbb.I1.
C1BBBBBBABabbbbbbbabbbbbbabbbbbbabbbbbbabbbbbbbabbbbbbabAB.M2.I1.
C2BBBBBBABBBBBBABBBBBBBABBBBBBA.M1.C2BBBBBABBBBBBBA.C1BBBBBABBBBBBBAbabbbbbb.M2.
I2.C2BBBBBABBBBBBBABBBBBBABBBBBBABBBBBBABBBBBBBAbabbbbbbabbbbbbabbbbbbbabbbbbabb
bbbbbabbbbb.C1BBBBBABBBBBBABBBBBBBABBBBBBABBBBBBABabbbbbbbabbbbbbabbbbbbabbbbbba
bbbbbb.M2.I1.C1babbbbbbabbbbbbbabbbbbbabbbbb.I2.C2BBBBBABabbbbbbbabbbbbbabbbbbba
bbbbbbabbbbbbbabbbbbbabbbbbbabbbbbbabbbbbbbabbbbbbabbbbbbabbbbbbabbbbbbabbbbbbba
BABBBBBBABBBBBBABBBBBBABBBBBBBAbabbbbbbabbbbbbabbbbbbbabbbbbbabbbbb.M1.I1.
C1BBBBBABBBBBBABBBBBBBABBBBBBABBBBBBABBBBBBABBBBBBABBBBBBBABBBBBBABBBBBBABBBBBBA
BBBBBBBABBBBBBABBBBBBABBBBBBABBBBBBBAbabbbbb.I2.C2BBBBBABBBBBBBABBBBBBABBBBBBABB
BBBBABBBBBBBAbabbbbb.M1.C1babbbbbbabbbbbbabABBBBBBBABBBBBBABBBBBBABBBBBBABBBBBBA
BBBBBBBABBBBBBABBBBBBABBBBBBABBBBBBABBBBBBBABBBBBBABBBBBBABBBBBBABBBBBBABBBBBBBA
BBBBBBABBBBBBABBBBBBABBBBBBABBBBBBBABBBBBABabbbbbbbabbbbbbabbbbbbabbbbbbabbbbbbb
abbbbb.I2.C2BBBBBABabbbbbbbabbbbbbabbbbbbabbbbbbabbbbbbbabbbbb.M1.I2.I1.
C1BBBBBABabbbbbbbabbbbbbabbbbbbabbbbbbabbbbbbabbbbbbbabbbbbbabbbbbbabbbbbbabbbbb
babbbbbbbabbbbbbabbbbbbabbbbbbabbbbbbabbbbbbbabbbbbbabbbbbbabbbbbbabbbbbbabbbbbb
babbbbbbabbbbbbabbbbbbabbbbbbabABBBBBBBABBBBBBABBBBBBABBBBBBABBBBBBABBBBBBBABBBB
BBABBBBBBABBBBBBABBBBBBBABBBBBBABBBBBBABBBBBBABBBBBBBAbabbbbb.M2.I1.
C1babbbbbbabbbbbbabbbbbbbabbbbbbabbbbbbabbbbbbabbbbbbabbbbbbbaBABBBBBBABBBBBBABB
BBBBABBBBBBABBBBBBBABBBBBBABBBBBBABBBBBBABBBBBBABBBBBBBABBBBBBABBBBBBABBBBBBABBB
BBBABBBBBBBABBBBBBABBBBBBABBBBBBABBBBBBABBBBBBBABBBBBBABBBBBBABBBBBBABBBBBBABBBB
BBBAbabbbbb.C2BBBBBABBBBBBBABBBBBBABBBBBBABBBBBBABBBBBBBABBBBBBABBBBBBABBBBBBABB
BBBBBABBBBBBABBBBBBABBBBBBABBBBBBBAbabbbbb.M1.C2BBBBBABabbbbbbbabbbbbbabbbbbbabb
bbbbabbbbbbabbbbbbbabbbbbbabbbbbbabbbbbbabbbbbbabbbbbbbabbbbbbabbbbbbabbbbbbabbb
bbbabbbbbbbabbbbbbabbbbbbabbbbbbabbbbbbabABBBBBBBABBBBBBABBBBBBABBBBBBABBBBBBABB
BBBBBABBBBBBABBBBBBABBBBBBABBBBBBABBBBBBBAbabbbbb.C1babbbbbbabbbbbbabbbbbbbabbbb
bbabbbbbbabbbbbbabbbbbbabbbbbbbaBABBBBBBABBBBBBABBBBBBABBBBBBABBBBBBBABBBBBBABBB
BBBABBBBBBABBBBBBABBBBBBBABBBBBBABBBBBBABBBBBBABBBBBBABBBBBBBABBBBBBABBBBBBABBBB
BBABBBBBBABBBBBBBABBBBBBABBBBBBABBBBBBABBBBBBABBBBBBBAbabbbbbbabbbbbbabbbbbbabbb
bbbbabbbbbbabbbbbbabbbbbbabbbbbbbabbbbb.M2.C1BBBBBABBBBBBBABBBBBBABBBBBBABBBBBBA
BBBBBBABBBBBBBABBBBBBABBBBBBABBBBBBABBBBBBABBBBBBBABBBBBBABBBBBBABBBBBBABBBBBBAB
BBBBBBAbabbbbb.C2BBBBBABabABBBBBBBABBBBBBABBBBBBABBBBBBABBBBBBABBBBBBBABBBBBBABB
BBBBABBBBBBABBBBBBABBBBBBBABBBBBBABBBBBBABBBBBBABBBBBBABBBBBBBABBBBBBABBBBBBAB.
M1.C1BBBBBABBBBBBBABBBBBBABBBBBBABBBBBBABBBBBBBABBBBBBABBBBBBABBBBBBABBBBBBABBBB
BBBABBBBBBABBBBBBABBBBBBABBBBBBABBBBBBBAbabbbbbbabbbbbbabbbbbbabbbbbbbabbbbbbabb
bbbbabbbbbbabbbbbbabbbbbbbaBAbabbbbb.I2.C2BBBBBABBBBBBBABBBBBBABBBBBBABBBBBBBAba
bbbbb.M1.C2BBBBBABabbbbbbabbbbbbbabbbbbbabbbbbbabbbbbbabbbbbbbabbbbbbabbbbbbabbb
bbbabbbbbbabbbbbbbabbbbbbabbbbbbabbbbbbabbbbbbbabbbbb.I1.
C1BBBBBABabbbbbbbabbbbbbabbbbbbabbbbbbabbbbbbabbbbbbbabbbbbbabbbbbbabbbbbbbabbbb
b.M2.I2.C2BBBBBABBBBBBBABBBBBBABBBBBBABBBBBBABBBBBBABBBBBBBAbabbbbb.I1.M2.
C2BBBBBABBBBBBBABBBBBBABBBBBBABBBBBBABBBBBBABBBBBBABBBBBBBABBBBBBABBBBBBABBBBBBA
BBBBBBABBBBBBBABBBBBBABBBBBBABBBBBBABBBBBBABBBBBBBABBBBBBAbabbbbb.
C1BBBBBABBBBBBBABBBBBBABBBBBBABBBBBBABBBBBBABBBBBBBAbabbbbb.M2.I2.
C2BBBBBABabbbbbbabbbbbbbabbbbbbabbbbbbabbbbbbabbbbbbabbbbbbbabbbbbbabbbbbbabbbbb
babbbbbbabbbbbbabbbbbbabbbbbbabbbbbbbaBAbabbbbbbabbbbbbabbbbbbabbbbbbabbbbbbbabb
bbb.I1.C1BBBBBABBBBBBBABBBBBBABBBBBBABBBBBBABBBBBBBAbabbbbbbabbbbbbabbbbbbabbbbb
babbbbbbbabbbbb.M2.I2.C2BBBBBABBBBBBBABBBBBBABBBBBBABBBBBBABBBBBBABBBBBBBABBBBBB
ABBBBBBABBBBBBABBBBBBABBBBBBABBBBBBABBBBBBBABBBBBBABBBBBBABBBBBBABBBBBBABBBBBBAB
BBBBBABabbbbbbbabbbbbbabbbbbbabbbbbbabbbbbbbabbbbb.I1.C1BBBBBABBBBBBBAbabbbbb.
M2.C2BBBBBABBBBBBBABBBBBBABBBBBBABBBBBBABBBBBBABBBBBBBABBBBBBABBBBBBABBBBBBABBBB
BBABBBBBBABBBBBBABBBBBBBABBBBBBABBBBBBABBBBBBABBBBBBABBBBBBABBBBBBABBBBBBBABBBBB
BABBBBBBABBBBBBABBBBBBABBBBBBABBBBBBAB.M2.C2BBBBBABBBBBBBABBBBBBABBBBBBABBBBBBAB
BBBBBABBBBBBBABBBBBBABBBBBBABBBBBBABBBBBBABBBBBBABBBBBBABBBBBBBABBBBBBABBBBBBABB
BBBBABBBBBBABBBBBBABBBBBBABBBBBBABBBBBBBABBBBBBABBBBBBABBBBBBABBBBBBABBBBBBABBBB
BBBABBBBBBABBBBBBABBBBBBABBBBBBABBBBBBABBBBBBABBBBBBBAbabbbbb.M2.I2.
C2BBBBBABabbbbbbbabbbbbbabbbbbbabbbbbbabbbbbbabbbbbbabbbbbbabbbbbbbabbbbbbabbbbb
babbbbbbabbbbbbabbbbbbabbbbbbbabbbbb.I1.M2.C2BBBBBABabbbbbbabbbbbbbabbbbbbabbbbb
babbbbbbabbbbbbabbbbbbabbbbbbabbbbbbbabbbbbbabbbbbbabbbbbbabbbbbbabbbbbbabbbbbba
bbbbbbbabbbbbbabbbbbbabbbbbbabbbbbbabbbbbbabbbbbbbabbbbbbabbbbbbabbbbbbabbbbbbab
bbbbbabbbbbbabbbbbbabbbbbbbabbbbbbabbbbbbabbbbbbabbbbbbabbbbbbbabbbbb.
C1BBBBBABabbbbbbabbbbbbbabbbbbbabbbbbbabbbbbbabbbbbbabbbbbbabbbbbbabbbbbbbabbbbb
babbbbbbabbbbbbabbbbbbabbbbbbabbbbbbabbbbbbbabbbbbbabbbbbbabbbbbbabbbbbbabbbbbba
bbbbbbbabbbbbbabbbbbbabbbbbbabbbbbbabbbbbbabbbbbbabbbbbbbabbbbbbabbbbbbabbbbbbab
bbbbbabbbbbbabbbbbbbabbbbb.I2.M1.I2.C2BBBBBABabbbbbbabbbbbbbabbbbbbabbbbbbabbbbb
babbbbbbabbbbbbabbbbbbabbbbbbbabbbbbbabbbbbbabbbbbbabbbbbbabbbbbbbabbbbb.M1.
C2BBBBBABBBBBBBABBBBBBABBBBBBABBBBBBABBBBBBABBBBBBBABBBBBBABBBBBBABBBBBBABBBBBBA
BBBBBBABBBBBBABBBBBBBABBBBBBAbabbbbb.I1.M2.M2.M2.I1.I2.M2.M2.M2.M2.M2.I1.I2.M1.
M2.I2.I1.M2.M2.M2.I1.I2.M1.I2.M2.I1.I2.M1.I2.I1.M2.M2.M2.M2.M2.I1.I2.M2.M1.I1.
M2.I2.M1.
\end{verbatim}
\begin{verbatim}
c5 AABBBBBabbbb,ABBBAAB a,b
C1b.C1A.M1.C1a.C1a.C1b.I2.M1.I2.C1a.C1b.C1b.C2B.C2A.I2.M1.I2.C1a.C1b.C1a.C2A.
C2B.I1.M2.I1.C1B.C2b.C2a.C2a.C2b.I2.M1.I2.C1b.I1.M2.I1.C2A.C1A.C1B.C1A.C1B.C1B.
C1A.C1B.C1A.C1B.M1.C1B.C1A.C1B.C2b.C2a.C2b.C2a.C2b.C2b.C2a.M2.C1B.C1A.C1B.C2b.
C2a.C2b.C2a.C2b.C2a.C2b.C2a.C2b.C2b.C2a.C2b.C2a.C2b.C2b.C2a.I2.M1.I2.C1b.C1a.
C1b.C1A.C1B.C1B.C1A.C1B.C1A.C1B.C1a.C1b.C2A.C2B.C2B.C2A.C2B.C2A.C2B.I2.M1.I2.
C1A.C1B.C1B.C1A.C1B.C1A.C1B.C1B.C1A.C1B.C1A.C1B.C1B.C1A.C1B.C1A.C1B.C1A.C1B.C1B.
C1A.C1B.C1A.C1B.C2b.C2a.C2b.C2a.C2b.I1.M2.I1.C2A.C2B.C2B.C2A.C2B.C2A.C2B.C2B.
C2A.C2B.C2A.C2B.C2A.C2B.C2B.C2A.C2B.M2.C1b.C1a.C1b.C1a.C1b.C1b.C1a.I2.M1.I2.C2b.
C2a.C2b.C1A.C1B.C1B.C1A.C1B.C1A.C1B.C1A.C1B.C1B.C1A.C1B.C1A.C1B.C1B.C1A.C1B.C1A.
C1B.C1A.C1B.M1.C1a.C1b.C1A.C1B.C1a.C1b.C1b.C1a.C1b.C1a.C1b.C1b.C1a.C1b.C1a.C1b.
I2.M1.I2.C1B.C1A.C1B.C1A.C1B.C1B.C1A.C1B.C1A.C1B.C1B.C1A.I2.M1.I2.C1b.C1a.C1b.
C1a.C1b.C1a.C1b.C1b.C1a.C1b.C1a.C1b.C1b.C1a.C1b.C1a.C1b.C1a.C1b.C1b.C1a.C1b.C1a.
C1b.C1b.C1a.C1b.C1a.C1b.C1a.C1b.C1b.C1a.C1b.C1a.C1b.C1b.C1a.C1b.C1a.C1b.M1.C1a.
C1b.C1A.C1B.I2.M1.I2.C1b.C1a.C1b.C1a.C1b.C1a.C1b.C1b.C1a.C1b.C1a.C1b.C1b.C1a.
C1b.C1a.C1b.C1a.C1b.C1b.C1a.C1b.C1a.C1b.C1b.C1a.C1b.C1a.C1b.C1a.C1b.C1b.C1a.C1b.
C1a.C1b.C1b.C1a.C1b.C1a.C1b.M1.C1a.C1b.C1A.C1B.C1a.C1b.C1b.C1a.C1b.C1a.C1b.C1b.
C1a.C1b.C1a.C1b.C1b.C1a.C1b.C1a.C1b.C1a.C1b.C1b.C1a.C1b.C1a.C1b.C1b.C1a.C1b.C1a.
C1b.C1a.C1b.C1b.C1a.C1b.C1a.C1b.C1b.C1a.C1b.C1a.C1b.C1b.C1a.C2a.C2b.M2.C1A.C1B.
C1B.C1A.C1B.C1A.C1B.C1B.C1A.C1B.C1A.C1B.C1B.C1A.C1B.C1A.C1B.C1A.C1B.C1B.C1A.C1B.
C1A.C1B.C1B.C1A.C1B.C1A.C1B.C1A.C1B.C1B.C1A.C1B.C1A.C1B.C1B.C1A.C1B.C1A.C1B.I2.
M1.I2.C1B.C1A.C1b.C1a.C1B.C1A.C1B.C1A.C1B.C1A.C1B.C1B.C1A.C1B.C1A.C1B.C1B.C1A.
C2B.C2A.C2b.C2a.C2B.C2A.I1.M2.I1.C2B.C2A.C2B.C2A.C2B.C2B.C2A.C2B.C2A.C2B.C2B.
C2A.C2B.C2A.C2B.C2A.C2B.C2B.C2A.C2B.C2A.C2B.C2B.C2A.C2B.C2A.C2B.C2A.C2B.C2B.C2A.
C2B.C2A.C2B.C2B.C2A.C2B.C2A.C2B.C2A.C2B.I1.M2.I1.C2b.C2a.C2b.C2a.C2b.C2a.C2b.
C2b.C2a.C2b.C2a.C2b.C2b.C2a.C2b.C2a.C2b.C2a.C2b.C2b.C2a.C2b.C2a.C2b.C2b.C2a.C2b.
C2a.C2b.C2a.C1a.M1.M1.M1.C2b.C2A.C2B.C2B.M2.M1.I1.M2.I1.I1.M2.I1.I2.M1.I2.M2.M2.
C2b.C2b.I2.M1.I2.M2.I2.M1.I2.C2a.
\end{verbatim}
\begin{verbatim}
twin-t35-14121224 aaabbaaabbb,aabbabAbABBB a,b
C1AAABBAAA.M2.I2.C1AAABBB.M2.C2BBaabbabAbaabbaaa.I1.C1aaa.M2.C2baabbabAbaaBAAA.
I1.C1AAA.M2.I2.C2Abbbaaa.C1A.M2.I2.C2Abbbaaaa.M2.C2aaa.C1a.M2.I2.C2Abbbaaa.C1A.
M2.I2.C2Abbabaabbbaaaa.I1.C1bbbaaaa.M2.I1.C1AABBB.C2abbabaabABBB.M1.I1.
C1AABABBA.C2ba.M1.C1AbaBBAAB.I2.C2ABBAAB.M1.I1.C1abba.C2ABAABAAB.M1.I1.
C1Ababaabaaba.C2ABBAABa.M1.C1Abaabaabaabba.I2.M1.C1bbaabaaBAABAABAbabaabaaBAABAA
B.I2.C2BAABAAB.M1.I1.C1AABAABaabbabaabaab.M1.I1.C1babaabaab.M1.C2AABABBAAB.I1.
C1baabbabaabaab.M2.I2.C2baBBAAB.C1B.M2.C2babbABaabbabaabbabaBBAA.I1.C1bA.M2.I1.
C1bABaabbABABaB.I2.C2BAABAABABaB.M1.I1.C1baBBAAbaababaabaab.C2AB.M1.I1.
C1bbaabaabba.C2BAABAABAB.M1.I1.C1aab.M1.I1.C1bababaabaab.I2.C2baab.M1.
C2babababaa.C1baBAbaBAAB.M2.I2.C2ABABABabAB.C1bababababaababa.
C2babaababababababaababababa.I2.M1.I2.C2babaababababababaababababa.I2.M1.I2.
C2babaababababababaababababa.I2.M1.I2.C2babaababababa.M1.
C2ABABABABAABABABABABABAABAB.M1.C2ABABABABAABABABABABABAABAB.M1.C2ABABABABAABAB.
M1.C2ABABABABAABAB.I2.M1.I2.C2ABABABABAABAB.M2.I1.I2.M1.I2.I1.M2.M2.M2.M2.I1.I2.
M2.M1.M1.I1.M2.I2.M1.
\end{verbatim}
\begin{verbatim}
dunfield-gong-to-ak3 abbABAB,BABaBAbabbbaBB abaBAB,aaaBBBB
C2BABabAbabbbABBBABabAbab.I2.C1BAB.I1.M2.C2BAbabbbABBaBBAbab.C1bA.I1.M2.
C1ABABab.C2ABBabABABab.I1.M2.C1bABabb.I1.C2bba.M1.C1bABBabAAbaB.C2A.I2.M1.
C1bAbAbABaaB.M1.C1bAAbaabAbaBaBaB.I1.I2.M1.C2baB.C1bAbaBabABaBAABaaB.M1.C2aBaB.
C1aBaaBAbABaB.I2.M1.C1aBaaBAbABabAAbA.M1.C1aBaaBAbABabAAbA.M1.C1aBaaBAbABabAAbA.
M1.C1bbAAbA.C2bAbAbAbaBaBaBaBAbAbAbA.M2.C2bAbAbAbaBaBaBaBAbAbAbAbABaBaBaB.M2.
C2bAbAbAbaBBaBaBaB.I1.M2.C2babAbAbAbAbABaBaBaB.C1aaBB.I1.I2.M1.C1aaBAbabAA.M1.
C1aaBAbabAA.M1.C1aaBAbabAA.M1.C2B.C1abAABaBaBaBBBBabAA.I1.M1.C1abAA.M1.C1abAA.
M1.C1abAA.M1.C1Ba.M1.C1BaabAAb.M1.C1BaabAAb.M1.C1abABaBaBaBBBBaBaBaBaBBBAAb.I1.
M1.C1abAAbaBA.M1.C1abAAbaBA.M1.C1abAAbaBA.M1.C1BaBA.C2BBBBabbbbbAAb.M2.
C2BBBBaBAbbbb.I1.M2.C2BBBBabbbbaBBBBAbbbb.M2.C2bbbaBBBBAbbbb.C1babAb.I1.I2.M1.
C1babABabaBAB.M1.C1babABabaBAB.M1.C1babABabaBAB.M1.C1abaBABAbbbAAAbaBAB.I1.M1.
C1abaBABA.M1.C1abaBABA.M1.C1abaBABA.M1.C1b.M1.C1babaBAB.M1.C1babaBAB.M1.
C1bbbbAAABAB.I2.M1.I1.M2.I2.M1.
\end{verbatim}
\begin{verbatim}
p17-stable aaabbAAB,aabAbabaB,c a,b,c
C1A.I2.M12.I1.C1ABaBAA.I2.C2BABaBAA.C3ABabAABabA.I3.M13.I3.C3aBAbaaBAba.C3ABabA.
I3.M13.I3.C3aBAba.C1BABaBAA.M21.C1aabAbab.C1BABaB.I1.M21.I1.C1bAbab.C1BAB.I1.
M21.I1.C1bab.C1B.I1.M21.I1.C1b.C1CaB.M31.C1bAc.C1CaBA.I1.M31.I1.C1abAc.
C2AABabAcABabAcA.C3BabAcABabAcA.M23.C2ABabAcABabAcABabAcACaBAbaCaBAbCaBAbaCaBAba
aCaBAbaCaBAb.C3ABabAc.M23.I2.C2ABabAcABabAcABabAcBabAcABabAcaBabAcaCaBAbaCaBAbCa
BAba.I3.C3ACaBAba.M23.C3CaBAba.I2.C2ABabAcACaBAbaCaBAbCaBAbCaBAbCaBAbaCaBAbaa.
M32.C3ABabAcABabAcBabAcaCaBAba.I2.C2CaBAba.M32.C3ABabAcBabAc.I2.
C2ABabAcBabAcBabAc.M32.C3CaBAbCaBAbCaBAbaCaBAbCaBAbCaBAba.C2ABabAca.M32.
C3CaBAbABabAcBabAcBabAcBabAcABabAcBabAcABabAcaCaBAbCaBAbCaBAbCaBAba.I2.
C2ACaBAbCaBAba.M32.I3.C3BabAcABabAcBabAcACaBAbaCaBAbCaBAbCaBAbCaBAbaCaBAbCaBAbCa
BAbCaBAba.I2.C2ABabAcBabAca.M32.C3CaBAbCaBAbCaBAbCaBAbCaBAbCaBAbaBabAcABabAcBabA
cABabAcBabAcBabAcBabAcBabAcABabAcBabAcaCaBAbCaBAbCaBAbCaBAba.M32.
C3ACaBAbCaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbaBabAcABabAcBabAcABabAcBabAcBabAcBab
AcBabAcABabAcaCaBAbCaBAbCaBAbCaBAba.M32.C3ABabAcBabAcBabAcBabAcBabAcBabAcABabAcB
abAcABabAcaCaBAbCaBAbCaBAbCaBAba.M23.C2ACaBAbaCaBAbCaBAbCaBAbCaBAbaCaBAbCaBAbCaB
AbCaBAbCaBAbCaBAba.C3CaBAbCaBAbCaBAbCaBAbCaBAba.M23.
C3ACaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbCaBAb
CaBAbCaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbCaBAba.C2ACaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbCaB
AbaCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbaCaBAb
.M32.C3ACaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbaCaBAbCaBAbCaBAbCaBAbCaBAb
CaBAbCaBAbCaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbCaB
AbCaBAbCaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbC
aBAbaBabAcABabAcBabAcBabAcBabAcBabAcBabAcABabAca.I2.
C2ABabAcBabAcBabAcBabAcBabAcABabAca.M32.C3ACaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbC
aBAbCaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbCaBA
baCaBAbCaBAbCaBAbCaBAbCaBAbCaBAba.M32.I3.C3ACaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbCaBAb
CaBAbCaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbaCaBAbCaBAbCaBAbCaBAbCaBAba.I2.
C2ACaBAbaCaBAbCaBAbCaBAbCaBAbCaBAba.M32.C2ACaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbC
aBAbCaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbCaBA
bCaBAbCaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbCaBAba.I3.C3ABabAcBabAcBabAcBabAcBabAcBabAc
BabAcABabAcBabAcBabAcBabAcBabAcBabAcABabAca.M23.C2ACaBAbaCaBAbCaBAbCaBAbCaBAbCaB
AbCaBAbCaBAbaCaBAbCaBAbCaBAbCaBAbCaBAba.I3.C3ACaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbCaB
AbCaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbC
aBAbaCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBA
baCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbaCaBAbC
aBAbCaBAbCaBAbCaBAbCaBAbCaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbCaBAba.M23.I3.
C3ABabAcBabAcBabAcBabAcBabAcBabAcABabAcBabAcBabAcBabAcBabAcBabAcBabAcBabAcABabAc
BabAcBabAcBabAcBabAcBabAcBabAcABabAcBabAcBabAcBabAcBabAcBabAcBabAcBabAcABabAcBab
AcBabAcBabAcBabAcBabAcBabAcABabAcBabAcBabAcBabAcBabAcBabAcBabAcABabAca.I2.
C2ACaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAb
aCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAba.M32.I3.C3ACaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbC
aBAbCaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBA
baCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbaC
aBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbaCaBAbCaBA
bCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbaCaBAbCaBAbCa
BAbCaBAbCaBAbCaBAbCaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbaCaBAbCaBAbCaBAb
CaBAbCaBAbCaBAbCaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbaBabAcABabAcBabAcBa
bAcBabAcBabAcBabAcBabAcABabAcBabAcBabAcBabAcBabAcBabAcBabAcABabAcBabAcBabAcBabAc
BabAcBabAcBabAcABabAca.I2.C2ACaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbaBabAcABab
AcBabAcBabAcBabAcBabAcBabAcBabAcABabAcBabAcBabAcBabAcBabAcBabAcBabAcBabAcABabAcB
abAcBabAcBabAcBabAcBabAcBabAcABabAcBabAcBabAcBabAcBabAcBabAcBabAcBabAcABabAcBabA
cBabAcBabAcBabAcBabAcBabAcABabAcBabAcBabAcBabAcBabAcBabAcBabAcABabAcBabAcBabAcBa
bAcBabAcBabAcBabAcABabAca.M32.C3ACaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbaCaBAb
CaBAbCaBAbCaBAbCaBAbCaBAbCaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbaCaBAbCaBAbCaB
AbCaBAbCaBAbCaBAbCaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbaCaBAbCaBAbCaBAbC
aBAbCaBAbCaBAbCaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbaCaBAbCaBAbCaBAbCaBAbCaBA
bCaBAbCaBAbCaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbCa
BAbCaBAbCaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbaCaBAbABabAcBabAcBabAcBabAcBabA
cBabAcBabAcABabAca.C2ACaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbaCaBAbCaBAbCaBAbC
aBAbCaBAbCaBAbCaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbaCaBAbCaBAbCaBAbCaBAbCaBA
bCaBAbCaBAbCaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbCa
BAbCaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbCaBAb
CaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaB
AbaCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAba
CaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbaCaBAbABabAcBabAcBabAcBabAcBabAcBabAcBabAcABa
bAca.M32.C3ACaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbC
aBAbCaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBA
baCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbaC
aBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbaCaBA
bCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbaCaBAbCa
BAbCaBAbCaBAbCaBAbCaBAbCaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbaCaBAbCaBAb
CaBAbCaBAbCaBAbCaBAbCaBAbaCaBAbABabAca.M32.I3.C3ACaBAbaCaBAbCaBAbCaBAbCaBAbCaBAb
CaBAbCaBAbaBabAcABabAcBabAcBabAcBabAcBabAcBabAcBabAcABabAcBabAcBabAcBabAcBabAcBa
bAcBabAcABabAcBabAcBabAcBabAcBabAcBabAcBabAcBabAcABabAcBabAcBabAcBabAcBabAcBabAc
BabAcABabAcBabAcBabAcBabAcBabAcBabAcBabAcBabAcABabAcBabAcBabAcBabAcBabAcBabAcBab
AcABabAcBabAcBabAcBabAcBabAcBabAcBabAcABabAcBabAcBabAcBabAcBabAcBabAcBabAcBabAcA
BabAcBabAcBabAcBabAcBabAcBabAcBabAcABabAcBabAcBabAcBabAcBabAcBabAcBabAcABabAcBab
AcBabAcBabAcBabAcBabAcBabAcABabAca.I2.M32.C3ACaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbCaBA
bCaBAbaBabAcABabAcBabAcBabAcBabAcBabAcBabAcBabAcABabAcBabAcBabAcBabAcBabAcBabAcB
abAcBabAcABabAcBabAcBabAcBabAcBabAcBabAcBabAcABabAcBabAcBabAcBabAcBabAcBabAcBabA
cABabAcBabAcBabAcBabAcBabAcBabAcBabAcBabAcABabAcBabAcBabAcBabAcBabAcBabAcBabAcAB
abAcBabAcBabAcBabAcBabAcBabAcBabAcBabAcABabAcBabAcBabAcBabAcBabAcBabAcBabAcABabA
cBabAcBabAcBabAcBabAcBabAcBabAcABabAcBabAcBabAcBabAcBabAcBabAcBabAcBabAcABabAcBa
bAcBabAcBabAcBabAcBabAcBabAcABabAcBabAcBabAcBabAcBabAcBabAcBabAcBabAcABabAcBabAc
BabAcBabAcBabAcBabAcBabAcABabAcBabAcBabAcBabAcBabAcBabAcBabAcABabAcBabAcBabAcBab
AcBabAcBabAcBabAcBabAcABabAcBabAcBabAcBabAcBabAcBabAcBabAcABabAcBabAcBabAcBabAcB
abAcBabAcBabAcABabAcBabAcBabAcBabAcBabAcBabAcBabAcBabAcABabAcBabAcBabAcBabAcBabA
cBabAcBabAcABabAcBabAcBabAcBabAcBabAcBabAcBabAcBabAcABabAcBabAcBabAcBabAcBabAcBa
bAcBabAcABabAcBabAcBabAcBabAcBabAcBabAcBabAcBabAcABabAcBabAcBabAcBabAcBabAcBabAc
BabAcABabAcBabAcBabAcBabAcBabAcBabAcBabAcABabAcBabAcBabAcBabAcBabAcBabAcBabAcABa
bAcBabAcBabAcBabAcBabAcBabAcBabAcABabAca.C2ACaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbCaBAb
CaBAbaBabAcABabAcBabAcBabAcBabAcBabAcBabAcBabAcABabAcBabAcBabAcBabAcBabAcBabAcBa
bAcBabAcABabAcBabAcBabAcBabAcBabAcBabAcBabAcABabAcBabAcBabAcBabAcBabAcBabAcBabAc
ABabAcBabAcBabAcBabAcBabAcBabAcBabAcBabAcABabAcBabAcBabAcBabAcBabAcBabAcBabAcABa
bAcBabAcBabAcBabAcBabAcBabAcBabAcBabAcABabAcBabAcBabAcBabAcBabAcBabAcBabAcABabAc
BabAcBabAcBabAcBabAcBabAcBabAcABabAcBabAcBabAcBabAcBabAcBabAcBabAcBabAcABabAcBab
AcBabAcBabAcBabAcBabAcBabAcABabAcBabAcBabAcBabAcBabAcBabAcBabAcBabAcABabAcBabAcB
abAcBabAcBabAcBabAcBabAcABabAcBabAcBabAcBabAcBabAcBabAcBabAcABabAcBabAcBabAcBabA
cBabAcBabAcBabAcBabAcABabAcBabAcBabAcBabAcBabAcBabAcBabAcABabAcBabAcBabAcBabAcBa
bAcBabAcBabAcABabAcBabAcBabAcBabAcBabAcBabAcBabAcBabAcABabAcBabAcBabAcBabAcBabAc
BabAcBabAcABabAcBabAcBabAcBabAcBabAcBabAcBabAcBabAcABabAcBabAcBabAcBabAcBabAcBab
AcBabAcABabAcBabAcBabAcBabAcBabAcBabAcBabAcABabAcBabAcBabAcBabAcBabAcBabAcBabAcB
abAcABabAcBabAcBabAcBabAcBabAcBabAcBabAcABabAcBabAcBabAcBabAcBabAcBabAcBabAcABab
AcBabAcBabAcBabAcBabAcBabAcBabAcABabAca.I3.M23.I3.C3ACaBAbaCaBAbCaBAbCaBAbCaBAbC
aBAbCaBAbCaBAbaBabAcABabAcBabAcBabAcBabAcBabAcBabAcBabAcABabAcBabAcBabAcBabAcBab
AcBabAcBabAcBabAcABabAcBabAcBabAcBabAcBabAcBabAcBabAcABabAcBabAcBabAcBabAcBabAcB
abAcBabAcABabAcBabAcBabAcBabAcBabAcBabAcBabAcBabAcABabAcBabAcBabAcBabAcBabAcBabA
cBabAcABabAcBabAcBabAcBabAcBabAcBabAcBabAcBabAcABabAcBabAcBabAcBabAcBabAcBabAcBa
bAcABabAcBabAcBabAcBabAcBabAcBabAcBabAcABabAcBabAcBabAcBabAcBabAcBabAcBabAcABabA
cBabAcBabAcBabAcBabAcBabAcBabAcABabAca.M23.C3ACaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbCaB
AbCaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAba
CaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbaCaB
AbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbaCaBAbC
aBAbCaBAbCaBAbCaBAbCaBAbCaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbaCaBAbCaBAbCaBA
bCaBAbCaBAbCaBAbCaBAbCaBAbaCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbCaBAbaCaBAbABabAcBabAcB
abAcBabAcBabAcBabAcBabAcABabAca.I2.M32.M32.M32.I2.I3.M32.M32.M32.I2.I3.M23.M32.
M23.M23.M23.I2.M23.I3.M32.M32.M32.M32.I2.I3.M23.I3.M32.I2.I3.M23.M32.M32.I3.M23.
I2.M32.I3.M13.M13.I3.I1.I1.M12.I1.M21.I2.M12.I3.C3aBAba.M31.I2.M32.I2.I1.M31.I1.
M32.M31.
\end{verbatim}
\begin{verbatim}
p1-to-plastic bABAbaa,BBabAba aaabbAAB,aaaabAbAbab
I2.C2bAba.M1.I2.C2b.I1.C1bbAbabbABaB.M2.I2.C2BBBBABaBB.C1BBBB.M2.I1.
C2BBABBBBBBabbbabb.M1.C1Babb.I2.C2abb.M1.I2.I1.C1BBBBABBBBABBBBAbabbbbabbA.M2.
I2.C2Babbbbabbbbabbbb.I1.C1abbbbabbbb.M2.C1BBBBBBBBABBBBABabbbb.I2.
C2BBBBABBBBABBBBABBBBABBBAbabbbbabbbbABBBBA.M1.C1BBBBBBABBBBABabbbbabbbbabbbb.
M2.C1bb.C2BBABBBBABBBAbabbbbabbbbbbabbbbabbbbbb.M1.C1abbbbabbbbabbbbbbabbbbabb.
I2.C2abbbabbbabbbbabb.M1.I1.C1abbbbabbbbabbABBBBABBBABBBA.M1.I2.
C2BBBAbabbbbabbABBBBABBBABBBA.C1aBABBBBABabbbabbbbaBABBBBABaBBABBBABBBA.M2.
C1BBBBABBBBABabbaBA.C2BBABBBBABBBAbabbbbabA.M1.I2.C2abbb.C1BBBBABabbbabbbbabbb.
M2.C2abbbabABBAbabbbb.I1.C1babbbb.M2.I1.C1abbbaBABBBBAB.I2.C2abbbaBBABBBBAB.M1.
C1abbbabbabbabbaBABaBABBBA.I2.C2abbbabbbabbbaBABaBABBBA.M1.I2.
C2abbbabAbabABBBABBBABBBA.C1aBABBBABBBA.M2.I2.C2abbb.C1abbbabbaBABBBA.M2.I2.
C2abbbabbababABAbabAbabABBABBBA.I1.C1abbbabbabbabAbabABBABBBA.M2.I2.
C2abbbabbaBAbabABabaaBABaBABaBABBABBABBBA.M2.C2abbbababaaBABaBABBABBABBBA.I1.
C1abbbabbaBABBABBABBBA.M2.I2.C2abbbabbaBABABAbbabAbabABAbabABBABBBA.
C1abbbabABaBABBBABBBA.M2.I1.C1abbbabbaBABBBA.C2abbbabaBABABAbbabAbabAbaBABBBA.
M1.C1abbbabAbabababABAbabAbabABABBBA.C2abbbabbaBABBBA.M1.M1.I2.M2.
C2abbbabABabababAABBABBBA.I2.C1abbbabbaaBABABAbbabababABAbabAABBABBBA.M1.I2.
C1abbbabAbaBABBBA.I2.C2abbbaabababAABBABBBA.TBAABABABababaab,BAABABAbaababaab,ab
bbabbaBABBBA,abbbabABABBBA.
\end{verbatim}
\begin{verbatim}
ak3-to-gamma aaaBBBB,abaBAB bbaBBAA,abaaBAAAAb
I1.C1BBBB.C2ABA.M1.I1.C1aba.I2.C2ba.M1.C1AbbbAB.C2aBABa.M1.C2Bab.I1.
C1aBBaBAbabA.M2.C2BBaBA.I1.C1BB.M2.C2BAbbbb.I1.C1Abbb.M2.I1.C2AbaBabABa.M1.
C1ABa.I2.C2BBa.M1.I1.C1BaaBAAbb.M1.I2.C2b.I1.C1BaabABaBaBAAbb.M2.C1BaBaBaBAb.I2.
C2BaBaBaBBaBabAbAbaBAAb.M1.C1BaBaBaBAbbAbAbAb.I2.C2BabAbAbAb.M1.I1.
C1BaBaBabAbAbbAbAAb.I2.C2BaBaBaBAb.M1.M1.I2.M2.C2BaBaBaBaBaBBaBaBAbAbbAbAbAb.I2.
C1BaBaBaBBaBabAbAbbAbAbbAbAbbABaBBaBaBAbbAbAbAb.M1.I2.I1.C1AbAb.I2.
C2BaBaBaBaBBaBaBBaBaBBaBaBAbAbbAbAbAb.TbABBBB,bABBB,BaBaBaBAb,Ab.
\end{verbatim}
\begin{verbatim}
c2-to-gamma aaabAAb,abbbABB bbaBBAA,abaBAAAAb
I1.C1AAb.C2BA.M1.I1.C1ABBab.C2B.M1.C1ABaabb.C2B.M1.C2bba.I1.C1abABBABabbb.M2.
C2abbbabbbbaBBBA.C1babb.M2.I2.C2BBABBABBBBABBBABBAbabbaBABBAB.I1.C1BBABBBABBAB.
M2.I2.C2BABabbbabbabbbabb.C1abb.M2.C2BBABBABabbabbabbbabbb.C1BBA.M2.C1babb.I2.
C2BABabbbabbabbbabb.M1.C2abbbaBABBABBA.C1BBAbabbab.M2.C1abbabbbaBABBABBABBABBAB.
I2.C2BABBBABBABABabb.M1.C2BBABBABBABBABBABBABBABBBAbabbabbabbabbabb.
C1BBABBABBABBABBABBBAbab.M2.C2babbabbabbabbabbabbbabbabbabbabbabABabbbabbabbabba
bbabbabb.C1BBAbabbabbabbabbabbabbabbbab.M2.I2.C2abb.I1.C1babbabbabbabbabbabbabb.
M2.I2.C2BBABBABBABBABBABBABBABBBABBABBABBABBABBABBABBBAbabbabbabbabbabbabbbabbab
babbabbabbabbabbbaBABBABBABBABBABBABBBABBABBABBABBABBABBAB.
C1BABBBABBABBABBABBABBABBABBBABBABBABBABBABBAB.M2.I1.
C1babbabbabbabbabbabbabbbab.C2BBAbabbabbabbabbabbabbbabbabbabbabbabbabbabbbabbab
babbabbabbabbabbbab.M1.I2.C2BBABBABBABBABBABBABBABBABBBABBABBABBABBABBABabb.I1.
C1BABBABBBABBABBABBABBABBABabb.M2.I1.C1babbabbabbabbabbabbbabbab.I2.
C2BBAbabbabbabbabbabbabbbabbabbabbabbabbabbbabbabbabbabbabbabbbabbab.
TbbbbbbbAbbbbbbA,aBBBBBB,babbabbabbabbabbabb,abb.
\end{verbatim}
\begin{verbatim}
dual-01 ABaaBBB,ABaaBB a,b
I1.M2.I1.C2a.C2b.C2A.C2A.C1a.M1.C1b.C1A.M1.M1.M1.
\end{verbatim}
\begin{verbatim}
dual-02 ABaaBBB,ABaBaB a,b
I1.M2.I1.C2a.C2b.C2A.I2.C2A.M1.C2a.I2.C1a.C1b.C1A.M1.C1A.C1b.C1b.C1bbbb.M2.
C1BBBB.I2.C2BB.M1.C2bb.I2.I1.M2.I1.I1.M2.I1.I1.M2.I1.C2b.I1.M1.I2.M2.C2a.I2.M1.
C1B.I2.
\end{verbatim}
\begin{verbatim}
dual-03 ABaaBBB,ABBaaB a,b
I1.C1BB.M2.C1bb.I1.C1Aba.C2a.M1.C2A.C1A.C1b.C1b.C1b.I2.M1.I2.C1a.C1b.C1A.C1Ab.
M2.C1Ba.C2a.I2.M1.I2.C1b.C1A.I1.M2.I1.I1.M2.I1.I1.M2.I1.C2b.I1.M1.I2.M2.C2a.I2.
M1.C1B.I2.
\end{verbatim}
\begin{verbatim}
dual-04 ABaBaBB,ABaaBB a,b
I1.M2.I1.C2a.C2b.C2A.C1a.M1.C1b.C1A.M1.M1.M1.C1b.
\end{verbatim}
\begin{verbatim}
dual-05 ABaBaBB,ABaBaB a,b
I1.M2.I1.C2a.C2b.C2A.C2b.C2A.C1Aba.M1.C1b.C1abbA.M1.C1b.C1A.M1.M1.
\end{verbatim}
\begin{verbatim}
dual-06 ABaBaBB,ABBaaB a,b
I1.M2.I1.C2a.C2b.I1.C1BaBaBB.M2.C1bbAbAb.I1.C2b.C2A.C1a.M2.C1A.C2A.C2B.I2.M1.I2.
C1a.C1bAb.I2.C2aB.M1.C2bA.I2.C1A.C1b.C1a.C1b.C2BBa.M1.C2Abb.C1b.C1b.C1A.C1bb.
C2BBa.M1.C2Abb.C1b.C1b.C1A.C1Abbb.M2.C1BBBa.C2a.C2B.C2B.I2.C2BB.M1.C2bb.I2.I1.
M2.I1.I1.M2.I1.I1.M2.I1.I1.M1.I2.M2.C2a.I2.M1.C1B.I2.
\end{verbatim}
\begin{verbatim}
dual-07 ABaBBaB,ABaaBB a,b
I1.M2.I1.C2a.C2b.C2A.I2.C2Abb.M1.C2BBa.I2.C1a.C2BabA.M1.C2aBAb.C1b.C1A.C1b.M2.
C1B.I2.C2BB.M1.C2bb.I2.I1.M2.I1.I1.M2.I1.I1.M2.I1.I1.M1.I2.M2.C2a.I2.M1.C1B.I2.
\end{verbatim}
\begin{verbatim}
dual-08 ABaBBaB,ABaBaB a,b
I1.M2.I1.C2a.C2b.C2A.M1.C1a.M1.M1.M1.C1b.
\end{verbatim}
\begin{verbatim}
dual-09 ABaBBaB,ABBaaB a,b
I1.M2.I1.C2a.C2b.I2.C2A.M1.C2a.I2.C1a.C1b.C1A.C1bb.M1.C1A.C1b.C1b.C1bbbb.M2.
C1BBBB.I2.C2BB.M1.C2bb.I2.I1.M2.I1.I1.M2.I1.I1.M2.I1.C2b.I1.M1.I2.M2.C2a.I2.M1.
C1B.I2.
\end{verbatim}
\begin{verbatim}
dual-10 ABBaaBB,ABaaBB a,b
I1.M2.I1.C2a.M1.C1a.M1.C1b.M1.C1b.C1A.M1.
\end{verbatim}
\begin{verbatim}
dual-11 ABBaaBB,ABaBaB a,b
I2.M1.I2.C1a.C1b.I2.C2BaBaB.M1.C2bAbAb.I2.C1b.C1A.C1A.M2.C1a.C2a.C2b.C2A.C2b.I1.
M2.I1.C2A.C2b.C1BBabA.M2.C1aBAbb.C2b.C2b.C2A.C1abA.M1.C1B.C1aB.M1.C1B.C1A.C1b.
I1.I2.
\end{verbatim}
\begin{verbatim}
dual-12 ABBaaBB,ABBaaB a,b
I1.M2.I1.C2a.C2b.C2b.C2A.C2A.C1a.M1.C1b.C1AAb.M1.C1b.M1.C1b.C1a.M1.C1b.
\end{verbatim}
\begin{verbatim}
dual-13 ABBaBaB,ABaaBB a,b
I1.M2.I1.C2a.C2b.C1a.M2.C1A.C2A.I1.C1aB.M2.C1bA.I1.C2A.C2b.C2a.M1.I2.C2ABab.M1.
C2BAba.I2.C1a.C1b.I2.C2Bab.M1.C2BAb.I2.C1b.C1A.C1bb.C2aB.M1.C2bA.C1A.C1b.C1b.
C1b.M2.C1B.C2B.C2a.I2.C2BB.M1.C2bb.I2.I1.M2.I1.I1.M2.I1.I1.M2.I1.C2b.I1.M1.I2.
M2.C2a.I2.M1.C1B.I2.
\end{verbatim}
\begin{verbatim}
dual-14 ABBaBaB,ABaBaB a,b
I1.M2.I1.C2a.C1Abba.M1.C1b.C1abA.M1.C1b.M1.C1b.C1A.M1.
\end{verbatim}
\begin{verbatim}
dual-15 ABBaBaB,ABBaaB a,b
I1.M2.I1.C2a.C2b.C2b.C2A.C1a.M1.C1b.C1Ab.M1.C1b.C1A.M1.C1b.C1a.M1.C1b.
\end{verbatim}
\begin{verbatim}
dual-16 ABBBaaB,ABaaBB a,b
C2a.I1.C1BaaB.M2.C1bAAb.I1.C2b.C2A.C2A.C2b.C1ba.C2BBab.M1.C2BAbb.C1b.C1b.C1A.I2.
C2a.M1.C2A.I2.C1A.C1b.C1a.C2b.C1Ab.M2.C1Ba.C2a.C2B.C2B.I2.M1.I2.I1.M2.I1.I1.M2.
I1.I1.M2.I1.I1.M1.I2.M2.C2a.I2.M1.C1B.I2.
\end{verbatim}
\begin{verbatim}
dual-17 ABBBaaB,ABaBaB a,b
I1.M2.I1.C2a.C2b.I2.C2Abb.M1.C2BBa.I2.C1a.C1b.M1.C1b.C1b.C1A.C1b.M2.C1B.I2.C2BB.
M1.C2bb.I2.I1.M2.I1.I1.M2.I1.I1.M2.I1.I1.M1.I2.M2.C2a.I2.M1.C1B.I2.
\end{verbatim}
\begin{verbatim}
dual-18 ABBBaaB,ABBaaB a,b
I1.M2.I1.C2a.M1.C1a.M1.C1b.M1.C1b.M1.C1b.
\end{verbatim}
\begin{verbatim}
link AABabaB,ABaBAbb AABaB,ABBBBBAbb
C2bAAba.M2.C2bABABabaB.M2.C2bABAbaBabaB.I1.M2.I1.C2AAbaB.I2.C2b.I1.M2.I1.
C2AAABaaB.I2.M2.C1A.I2.M1.I2.C1a.I1.C1ABAbaa.C2a.I1.M2.I1.I2.C2ABaBBAba.M2.
C2AAba.C1Aba.M1.C1Babb.C2Abb.I2.C2BBa.M2.C2Abb.M1.I1.M2.I1.M1.C1BBabbbbba.I2.
\end{verbatim}
\begin{verbatim}
swap AABaB,ABBBBBAbb BBAbA,BAAAAABaa
I2.C1ABBBBBAbb.I2.M1.I2.M2.I2.M1.I2.C2BBa.I1.M2.I1.C2Abb.I2.C2ABaBBa.I2.M2.C1b.
I2.M1.I2.C1B.C2BA.I1.M2.I1.C2b.C1A.I2.M1.I2.C1ABAbaa.C2BABa.M2.C2BAABABBAbabab.
I1.M2.I1.C2b.C1Ab.M1.C1bABB.I2.M1.I2.C1B.C2ABabaB.M2.C2AA.C1AAb.M1.C2AA.M2.C1b.
M1.C1bABBAAAAABaaB.I2.M1.I2.C1aB.C2AAbaaaaa.
\end{verbatim}
\begin{verbatim}
invert AABaB,ABBBBBAbb aaBAB,aBBBBBabb
I2.C1ABBBBBAbb.I2.M1.I2.M2.I2.M1.I2.C2BBa.I1.M2.I1.C2Abb.I2.C2BBa.C1BBAb.I2.M1.
I2.C1ABa.C2ABaa.I1.M2.I1.C2ABabbAba.I2.M2.C2A.C1AABaba.I1.C1A.M1.C1a.I1.M2.I1.
I2.C2bAAbaaa.M2.C2B.I2.C2bABaa.M2.C2AAABabaB.I2.M1.I2.I1.C1AAbaa.C2bABaaB.I2.
C2AA.M2.C2AAbaaa.C1AAbabABaBa.M1.C1BABaa.C2ABa.M2.C2ABa.M2.C1ABAba.I2.M1.I2.
C1ba.I1.C1BaBABab.C2Aba.I1.M2.I1.C2BaBABaba.I2.M1.I2.C1ABaBaBAbabAbAba.M1.
C1AAba.I2.M1.I2.C1AbAba.C2AAba.M2.C1ABa.M1.C2BB.M2.C2ABAbabb.C1A.M1.C1b.I2.M1.
I2.C1AAba.I1.C1bab.I2.C2BBAbbbbb.
\end{verbatim}
\begin{verbatim}
shear AABaB,ABBBBBAbb AABBA,ABABABABABAbab
I2.C1ABBBBBAbb.I2.M1.I2.M2.I2.M1.I2.C2BBa.I1.M2.I1.C2Abb.I2.C2ABaBBa.I2.M2.C1b.
I2.M1.I2.C1B.C2BA.I1.M2.I1.C2b.C1bbba.I2.M1.I2.C1B.I1.C1ABab.I1.M2.I1.
C2ABababAbaa.M2.C2babAbaB.C1ABababaB.I1.C1A.M1.C1Aba.I2.M1.I2.C1baa.M1.C1bbaBAB.
I1.M2.I1.C2ABabaBAABAbaaa.I2.C2AA.M2.C2abbaaa.M2.C2BababaBAbaB.I2.C2AAA.M2.
C2ABabaBAAbaaaa.I2.C2AA.M2.C2ABaa.C1B.M1.C1Ab.I2.C2Ab.M1.C1aaaa.C2BABB.M1.I1.M2.
I1.M1.C1aaabABAb.I2.I1.C1Babbab.M1.C1a.C2BABBAb.I2.M2.C1aBAA.I2.M1.I2.C1bA.I1.
C1BABAbabaa.M1.C1BABA.C2aBAA.M2.C2BABABABAbabaabA.C1BA.I1.M1.C1abb.
C2BABababababab.
\end{verbatim}
\endgroup

\raggedright
\bibliographystyle{amsplain}
\bibliography{references}
\AtEndDocument{\clearpage
\begingroup
\raggedright
\small
\hypertarget{credits}{}
\section*{Certificate sources and adaptations}
\noindent These credits concern the paths printed in Sections~7 and~9. The notices on pp.~52--53 identify the source terms. No endorsement is implied.

\smallskip
\noindent\textbf{The diagram pair (Theorem~1.6(3), pp.~5, 15 and 44).}
Maksym Yaromych~\cite[Theorem~4]{Yaromych2026} read the pair from the Dunfield--Gong diagram and compared it with $\AK(3)$ by paths of lengths 166 and 77 to a common endpoint, allowing basis changes. See also Panteleev and Ushakov~\cite[Corollary~3.8]{PU2016} for the orbit result. The stream \texttt{dunfield-gong-to-ak3} gives a different path in one basis. Its 125 moves end with the braid row first. The eight moves of Lemma~3.2 put the powers first, giving 133 moves in all. This calculation leaves triviality open.

\smallskip
\noindent\textbf{The challenge pair (Section~7.5, p.~38).}
The SAIR challenge~\cite{SAIR2026} credits Caltech and the SAIR Foundation with Lucas Fagan, Sergei Gukov and Terence Tao. We take the two words from \href{https://github.com/SAIRcompetition/Andrews-Curtis/blob/a0fd6e6f52d82c93ccc06ab91d81e8fa3678256e/competition/problems/ac.jsonl\#L742}{\texttt{competition/problems/ac.jsonl}, line 742}, revision
\texttt{a0fd6e6f52d82c93ccc06ab91d81e8fa3678256e} (Apache-2.0).
We write inverses in capitals. \textbf{Pragyaan Gaur}~\cite{Gaur2026} recorded the ten-instruction \texttt{ac-r2-v1} certificate for \texttt{ac-00742} in
\href{https://github.com/pragyaangaur/andrews-curtis-conjecture/blob/0f29f95b4f301776dc56f6e81dc588cad8256555/competition/runs/best.tsv\#L467}{\texttt{competition/runs/best.tsv}, line 467}.
We number rows from one and replace instruction five, an inverse right product, by $I_2,M_1,I_2$. This gives the twelve printed moves. We claim no optimality. All references here to Gaur's repository use revision
\texttt{0f29f95b4f301776dc56f6e81dc588cad8256555} (MIT).

\smallskip
\noindent\textbf{The last four streams (Remark~4.2, pp.~14 and 48).}
The private \texttt{P1Orbit} development adapts mathematical witness data from Nahom Woldegebriel and Bruck Aregai~\cite[Theorem~8]{WA2026}, version~1.0,
\url{https://doi.org/10.5281/zenodo.25593218},
\href{https://zenodo.org/records/25593218/files/andrews-curtis-verification-v1.zip?download=1}{verification archive, \texttt{supplement/links.gz}}.
The archive is listed under Creative Commons Attribution 4.0 International (CC~BY~4.0),
\url{https://creativecommons.org/licenses/by/4.0/}.
The 22 links to $C_3$ include the empty path. Their starts lie among 30 distinct inputs. For \texttt{link}, grouping conjugations in \texttt{link-452-0} turns 103 instructions into 37. Expanding five inverse products gives 47 ordinary moves.

\smallskip
\noindent The project also credits Gaur's \href{https://github.com/pragyaangaur/andrews-curtis-conjecture/blob/0f29f95b4f301776dc56f6e81dc588cad8256555/research/directions/autattack/out-quotient.md\#4-the-four-classes}{automorphism quotient report},
Section~4, and \href{https://github.com/pragyaangaur/andrews-curtis-conjecture/blob/0f29f95b4f301776dc56f6e81dc588cad8256555/research/directions/autattack/merge_certs.txt\#L1-L3}{\texttt{research/directions/autattack/merge\_certs.txt}, lines 1--3}.
Those merges compare endpoints up to row order and signs after basis substitution. The composed paths \texttt{swap}, \texttt{invert} and \texttt{shear} reach the specified images of $C_3$ by ordinary moves. We make no one-to-one identification with the three merges. The adaptations rename $x,y$ to $a,b$, compose paths, share segments and combine successive conjugations on a row with the later conjugator on the left. We use one-based indices and expand each inverse product as above, restoring the donor.
\clearpage
\section*{Repository and supplement notices}
\noindent\textbf{Pragyaan Gaur.} The first notice comes from his repository. It accompanies the direct certificate and merge data credited on p.~51 and records the source of tools used in discovery.
{\fontsize{8.6}{9.8}\selectfont
\begin{verbatim}
MIT License

Copyright (c) 2026 Pragyaan Gaur

Permission is hereby granted, free of charge, to any person obtaining a copy
of this software and associated documentation files (the "Software"), to deal
in the Software without restriction, including without limitation the rights
to use, copy, modify, merge, publish, distribute, sublicense, and/or sell
copies of the Software, and to permit persons to whom the Software is
furnished to do so, subject to the following conditions:

The above copyright notice and this permission notice shall be included in all
copies or substantial portions of the Software.

THE SOFTWARE IS PROVIDED "AS IS", WITHOUT WARRANTY OF ANY KIND, EXPRESS OR
IMPLIED, INCLUDING BUT NOT LIMITED TO THE WARRANTIES OF MERCHANTABILITY,
FITNESS FOR A PARTICULAR PURPOSE AND NONINFRINGEMENT. IN NO EVENT SHALL THE
AUTHORS OR COPYRIGHT HOLDERS BE LIABLE FOR ANY CLAIM, DAMAGES OR OTHER
LIABILITY, WHETHER IN AN ACTION OF CONTRACT, TORT OR OTHERWISE, ARISING FROM,
OUT OF OR IN CONNECTION WITH THE SOFTWARE OR THE USE OR OTHER DEALINGS IN THE
SOFTWARE.
\end{verbatim}
}
\noindent\textbf{Supplement archive.} The second notice is \texttt{supplement/LICENSE-Carreras} in the Woldegebriel--Aregai archive. It names Joe Carr. The archive credits earlier work by Josep Carreras, Joseph Lewkovich and the \href{https://doi.org/10.5281/zenodo.23196601}{MS14 project}. The notice alone does not identify the source of \texttt{link-452-0}.
{\fontsize{8.6}{9.8}\selectfont
\begin{verbatim}
MIT License

Copyright (c) 2026 Joe Carr

Permission is hereby granted, free of charge, to any person obtaining a copy
of this software and associated documentation files (the "Software"), to deal
in the Software without restriction, including without limitation the rights
to use, copy, modify, merge, publish, distribute, sublicense, and/or sell
copies of the Software, and to permit persons to whom the Software is
furnished to do so, subject to the following conditions:

The above copyright notice and this permission notice shall be included in all
copies or substantial portions of the Software.

THE SOFTWARE IS PROVIDED "AS IS", WITHOUT WARRANTY OF ANY KIND, EXPRESS OR
IMPLIED, INCLUDING BUT NOT LIMITED TO THE WARRANTIES OF MERCHANTABILITY,
FITNESS FOR A PARTICULAR PURPOSE AND NONINFRINGEMENT. IN NO EVENT SHALL THE
AUTHORS OR COPYRIGHT HOLDERS BE LIABLE FOR ANY CLAIM, DAMAGES OR OTHER
LIABILITY, WHETHER IN AN ACTION OF CONTRACT, TORT OR OTHERWISE, ARISING FROM,
OUT OF OR IN CONNECTION WITH THE SOFTWARE OR THE USE OR OTHER DEALINGS IN THE
SOFTWARE.
\end{verbatim}
}
\clearpage
\section*{Benchmark and software history}
\noindent\textbf{The $C(5)$ benchmark (pp.~5, 13--14 and 43).}
Aquarius Lab and Merlin Numa~\cite{Aquarius2026} give the input in \emph{softspace-math} v1.0.1, Paper~A, Section~5, and the open-frontier list, item~1. The private \texttt{C5} notice records the locally archived version as revision
\texttt{82a44722b4614f8274f1bbbed2cdb9c5227758ce}.
The DOI in the bibliography identifies v1.0.0. The separate calculation
\emph{A rank-two solution of $C(5)$} (24 December 2026, Section~6 and \texttt{C5.json}) supplies the signed path. The private \texttt{C5} project notice credits Gaur's
\href{https://github.com/pragyaangaur/andrews-curtis-conjecture/blob/0f29f95b4f301776dc56f6e81dc588cad8256555/research/directions/autattack/qs6.cpp}{\texttt{research/directions/autattack/qs6.cpp}} in discovery, followed by lifting, shortening and checking. Expanding the 20 inverse products in 499 instructions gives 539 ordinary moves at the same peak of 201. An earlier check adapted the \emph{softspace-math} evaluator for $D(4)$. The later Lean check uses Mathlib normal forms.

\smallskip
\noindent\textbf{Companion software.} The collection credits the \texttt{Toolkit} and certificate files to Fereydoun Memarzanjany, copyright 2026, under Apache-2.0. The related Lean projects use Mathlib and adapt PalomarRegistry's \texttt{PalomarTemplate} (both Apache-2.0), revision of the template
\texttt{40509cb5b9a2721d6b662ad4f44dcb59e1b7d3b6},
with project-specific examples, configuration and metadata. The manuscript includes the printed data. It does not bundle the Lean projects, challenge database, search software or verifiers.

\smallskip
\noindent\textbf{Original \texttt{softspace-math} notice.}
{\fontsize{8.6}{9.8}\selectfont
\begin{verbatim}
softspace-math
Copyright 2026 aquarius lab / merlin numa

Licensed under the Apache License, Version 2.0 (the "License");
you may not use this file except in compliance with the License.
You may obtain a copy of the License at

    http://www.apache.org/licenses/LICENSE-2.0

Unless required by applicable law or agreed to in writing, software
distributed under the License is distributed on an "AS IS" BASIS,
WITHOUT WARRANTIES OR CONDITIONS OF ANY KIND, either express or implied.
See the License for the specific language governing permissions and
limitations under the License.

Companion repositories and citations:
- https://github.com/libdense/hyperfactored-ipr (v1.0.1)
- https://github.com/libdense/softspace-local-ai (v1.0.0)
- https://aquariuslab.org/
- Merlin Numa (2026), Dense-Region MMO Server Architecture (2nd ed.),
  aquarius lab, https://www.amazon.com/dp/B0H86L5Y1B
- Foundational Andrews-Curtis and Toffoli work in softspace-ipr-math
  co-authored with lmtlssss and greebledMind (aquarius lab).
\end{verbatim}
}
\noindent The notices above reproduce third-party source terms for reference and do not assign a license to this article. The full text of the Apache License, Version~2.0 (January 2004), referenced by the SAIR, \emph{softspace-math}, Mathlib, and \texttt{PalomarTemplate} projects above, is published at \url{https://www.apache.org/licenses/LICENSE-2.0}.
\endgroup

}
\end{document}